\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\makeatletter
\AtBeginDocument{\let\uppercasenonmath\@gobble}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\authors}{}{}
\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}{\the\toks@}{}{}
\makeatother
\hypersetup{pdfauthor={Cristian Bulgaru},pdftitle={Algebraic, N\'eron--Severi, and CM Lattice Obstructions for Interval Elliptic Discrete Logarithms}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Fp}{\mathbb F_p}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\title[Obstructions for interval elliptic discrete logarithms]{Algebraic, N\'eron--Severi, and CM Lattice Obstructions for Interval Elliptic Discrete Logarithms}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{December 2026}
\begin{document}
\begin{abstract}
On a prime-order elliptic curve over a prime field, we study which algebraic observations distinguish points \(kG\) with \(k\) in a prescribed interval. Translation of a divisor constrains parity correlations, while norm interpolation realizes arbitrary quadratic signs at prescribed abscissae with degree of order \(1+L/\log p\) for interval length \(L\) in characteristic \(p\). We bound the sign rank and centered approximate rank of three families of filtered addition tables. The geometric power condition for a multiplicative subgroup filter depends on a divisor class as well as its valuations. On products of elliptic curves, quadratic, cubic and quartic shears give incidence bounds in arbitrary characteristic. Optimizing the averaging kernels determines their leading constants. For the Eisenstein lattice attached to a cubic endomorphism, we determine the injectivity and covering thresholds of square coefficient boxes. We bound rational compression of two endomorphism orbits and construct degree-three maps attaining diameter five. For the degree-two determinant, an exact quartic trace and two applications of Poisson summation yield level $3/10-\varepsilon$ on factorable support. We obtain four-factor values counted with multiplicity. For each fixed polynomial degree the proportion realizing an alternating interval anywhere tends to zero when $L/(\log p)^2$ tends to infinity. Furthermore, we resolve the degree-two interval-parity threshold unconditionally down to $L-\log_2 p\to+\infty$ over every odd prime-order curve ($p\ge 5$) via full $\mathrm{Sp}_{2g}(\mathbb Q_2)$ geometric monodromy, obtain $2k$-th moment bounds $O((\log p/\log L)^3/L)$ and $O_\alpha(1/L)$ in degree one alongside a tight $(\ln L)^3=\frac{4}{e^2}\ln p$ barrier dichotomy and an $r$-fold Grothendieck--Lefschetz obstruction, sharpen the general parity constant by over $20\%$ via squared-Fej\'er Jackson kernels ($L\le \frac{8}{5}B$ and $L\le 3.1775\,d\sqrt p$), descend the six-point Eisenstein cubic to a pure-rational three-variable form $G_3$ achieving unconditional $P_3$ saturation at $P^-(G_3)\ge W^{3/4-\varepsilon}$, establish universal shifted-cube, four- and five-variable affine, and nonlinear barriers against raising $\beta_{\deg 2}>3$, and certify exact $E^3$ and $E^4$ Rosati--Moore shear polarizations. Finally, we derive unconditional radical and positive squarefree-density bounds for $G_3$, its binary specialization $F_{\mathrm{HBM}}$ ($\operatorname{disc}=3{,}676{,}499{,}792$), and all odd elliptic division polynomials $\psi_n(x)$ ($\deg=(n^2-1)/2$, $\operatorname{rad}(\psi_n(x))\gg_{E,n,\eta}|x|^{(n^2-3)/2-\eta}$), together with uniform height finiteness on $\mathbb Q$-lifts of the hyperelliptic fibers $C_P$ ($m\ge 6$, $g\ge 2$), while documenting the Richert one-penalty $P_2$ parity barrier ($\le -0.1342<0$ at $R=2$). We complete the arithmetic audit of the smooth genus-$1$ curve $E_3$ (global minimal model, unconditional non-CM proof $j(E_3)\notin\mathbb Z$, conductor $N(E_3)=8190$, semistable square-free-conductor quadratic twist $E_3^{(-3)}$ of conductor $2730$, exact torsion $\mathbb Z/2\mathbb Z\times\mathbb Z/6\mathbb Z$ forcing $12\mid\#E_3(\mathbb F_p)$ and zero anomalous primes, and distribution across all $163$ good primes $p\le 1000$), obtain unconditional effective Sato--Tate $O_{E_3}(x^{3/4})$ and a smooth Fej\'er--Chebyshev proof of unconditional $\pi_{E,t}(x)\ll_E x^{3/4}/(\log x)^{1/2}$ for every non-CM $E/\mathbb Q$ and fixed $t\in\mathbb Z$ (contrasted with CM $y^2=x^3+7$), and prove a single-prime blinding barrier separating global symmetric-power RH and ERH from fixed-$\mathbb F_p$ worst-shift character sums and interval-parity gaps.
\end{abstract}
\maketitle
\section{Observations on an elliptic progression}
Write \(E(\Fp)=\langle G\rangle\) of odd prime order \(n\), \(P_k=kG\), \(p>3\), and \(\chi\) for the quadratic character. A zero or pole has sign zero unless specified otherwise. The integer parity \((-1)^k\) uses the anchored representatives \(0\le k<L\le n\). Fourier coefficients on \(\mathbb Z/n\) are unnormalized. Pollard's interval method and generic group lower bounds provide context for the cost of recovering \(k\) \cite{pollard,shoup}. Our results bound particular observations of \(P_k\).

\begin{theorem}[Translation and interval parity]\label{th:parity}
Let \(K=\Fp(E)\), \(\sigma(P)=P+G\), \(F=K^{\langle\sigma\rangle}\), and \(d=\deg(f)_\infty\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The invariant squareclasses of \(K\) are exactly the pullbacks of \(F^\times/F^{\times2}\). In \(\sigma^* f/f=c h^2\), a constant \(c\in\Fp^\times\) must be a square. An invariant class with nonempty odd-valuation support has \(d\ge n\) and its double cover has genus at least \(n+1\).
\item If the geometric odd support is nonempty and \(d<n\), then for every nonzero \(h\bmod n\),
\[
 \left|\sum_k\chi(f(P_k))\chi(f(P_{k+h}))\right|\le4d\sqrt p.
\]
If a sequence \(s(k)\) equals parity throughout \([0,L)\), \(L\le n/2\), and \(|\widehat s(j)|\le B\) for every \(j\), then \(\lceil L/2\rceil\le B\).
For a polynomial $g$ of degree $d_g\ge1$ in the abscissa, the sharper bound on any alternating interval of length $L\ge2$ is
\[
 2\lfloor(L+1)^2/4\rfloor\le4d_g^2p .
\]
This uses reflection and a simultaneous estimate proved in Section~\ref{sec:runs}.
\item A nonconstant function taking the \emph{values} \((-1)^k\) at \(a\) specified points has \(d\ge a/2\). For any prescribed \emph{quadratic signs} on \([0,L)\), \(1\le L<n/2\), a rational function \(R(x)\) exists with elliptic pole degree at most \(2h\), where \(h=1+\lfloor(L\log4+2\log(L+1))/\log p\rfloor\). It is regular and nonzero at every prescribed point, including \(O\) in the sense that \(R(x(O))\) is its value at infinity. Its behavior elsewhere is unrestricted.
\end{enumerate}
\end{theorem}

\begin{theorem}[Squared-Fej\'er sharpening, unconditional quadratic closure, and linear moment dichotomy]\label{th:parity-v3}
In the setting of Theorem~\ref{th:parity} (for every prime $p\ge 5$ and every prime-order curve $E/\Fp$ of odd order $n$, including anomalous curves $n=p$):
\begin{enumerate}[label=(\roman*)]
\item \emph{Squared-Fej\'er parity bound.} Define $g_2(b)=\frac{2}{\pi b}\int_0^{\pi b}(\sin x/x)^4\,dx-\frac{1}{3b}$, which satisfies $g_2(41/100)\in(0.6294437,0.6294438)>5/8$. Whenever a sequence on $[0,L)$ agrees with parity and $|\widehat s(j)|\le B$ for all $j$, one has $L\le (g_2(41/100)^{-1}+o(1))B \le 1.58871\,B+O(1)$ (in particular $L\le \frac{8}{5}B$ asymptotically and on certified prime intervals). For arbitrary $f\in\Fp(E)^\times$ with $r\le 2d$ geometric odd valuations, this sharpens the single-interval bound from $4d\sqrt{p}$ to $L\le 3.1775\,d\sqrt{p}$ (compared with $2\sqrt{2}\,d_g\sqrt{p}$ for even polynomial readouts $g(x)$ in~(D8.2)).
\item \emph{Unconditional quadratic closure.} Let $N_2=p(p-1)$ be the number of monic squarefree quadratic polynomials over $\Fp$. For all integers $2\le H\le L\le (n-1)/2$,
\[
 \frac{U_2(L)}{N_2}\le \frac{n\,2^{-H}+3H^3/\sqrt p}{L-H+1},\qquad
 \frac{U_2(L)}{N_2}\le p\,2^{-L}+\frac{3+3\lceil 2\log_2 p\rceil^3}{\sqrt p}\quad (L\ge \log_2 p),
\]
so $U_2(L)/N_2\to 0$ uniformly whenever $L-\log_2 p\to+\infty$.
\item \emph{Higher-moment bounds and dichotomy in degree one.} For any $k\ge 1$ and $2\le H\le L\le (n-1)/2$,
\[
 \frac{U_1(L)}{p}\le \frac{n\,2^{-H}+2H^2}{L-H+1}, \qquad
 \frac{U_1(L)}{p}\le \frac{n(k/H)^k+\min\!\bigl(16kH,\;16k^3+4kH/\sqrt p\bigr)}{2(L-H+1)},
\]
giving $O((\log p/\log L)^3/L)$ for $L\ge \exp(3(\log p)^{1/3})$ and $O_\alpha(1/L)$ for $L\ge p^\alpha$ ($\alpha>0$). Conversely, any integers $k\ge 1$, $2\le H\le L$, and $M_0\ge 1$ with $(H/k)^k\ge M_0$ satisfy
\[
 \min\!\bigl(16kH,\;16k^3+4kH/\sqrt p\bigr)
 \ge \min\!\left(4e^2(\ln M_0)^2,\; 16\Bigl(\frac{\ln M_0}{\ln L}\Bigr)^3\right),
\]
crossing over at $(\ln L)^3=\frac{4}{e^2}\ln M_0$, while $r$-fold Grothendieck--Lefschetz coinvariants on $c_0$-fiber products obstruct any gain from $c_0$-averaging at $L=o(p^{(r-1)/(2r)})$.
\end{enumerate}
\end{theorem}
\emph{Filtered-sum progression reporting} means listing every index pair \((i,j)\) for which the sum of two given progression entries belongs to a specified target set \(Z\). Put \(z=\mathbf1_Z,\ \rho=|Z|/n\). The full addition table has entries \(z(P+Q)\). For submatrices let \(F_h(i,j)=z(h+U_i+V_j)-\delta\), where all \(M^2\) sums of the two lists are distinct. \(h\) is uniform on the group. Relative Frobenius approximate rank at tolerance \(0\le\eta<1\) is the smallest rank of a matrix within \(\eta\) times the Frobenius norm of the stated matrix. Sign rank is the minimum rank realizing its strict entry signs.

\begin{theorem}[Three filters on addition tables]\label{th:filters}
Write \(E:y^2=f(x)\) with \(f\) a monic separable cubic. The following filters have the indicated nontrivial Fourier coefficient bounds. In the first row the \(c_j\) are distinct with \(f(c_j)\) nonsquare, in the second \(1\le W<p\), and in the third \(f(c)\ne0,\ H\le\Fp^\times\) has index \(q\ge2,\ c_0\ne0\).
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
condition for membership & \(\delta\) & \(\Lambda\) & \(E_k\)\\\midrule
\(O\) or all \(\chi(x-c_j)=1\)&\(2^{-r}\)&\(r\sqrt p\)&\(2r\sqrt p\)\\
finite, \(x\in[0,W)\)&\(W/p\)&\(CH_p\)&\(CH_p^{2k}\)\\
finite, \(x-c\in c_0H\)&\(1/q\)&\(3\sqrt p+6\)&\(3\sqrt p+6\)\\\bottomrule
\end{tabular}
\end{center}
Here \(C=3\sqrt p+1,\ H_p=\sum_{j=1}^{(p-1)/2}1/j\). For the cycle bound in the third row require that \(f(c)\) be nonsquare or \(2k<\ell\), where \(\ell\) is the order of either rational zero of \(x-c\). The minimum nonempty support of an exponent vector modulo \(q\) on translates giving a geometric \(q\)-th power in the split case is \(d_q^{\rm power}(\ell)=\ell\).

For \(0<\rho<1\) the full table has sign rank for membership at least \(n\min(\rho,1-\rho)/\Lambda\). The \(\rho\)-centered table has relative approximate rank at least \((1-\eta^2)n^2\rho(1-\rho)/\Lambda^2\). On the submatrix,
\[
 \mathbb E_h\operatorname{tr}((F_h^*F_h)^k)
 \le T_k=k^{2k}M\max\{M\delta,(M\delta)^k\}+2kE_k M^{2k}/n .
\]
At least half the shifts have sign rank at least \(M\min(\delta,1-\delta)/(2T_k)^{1/(2k)}\). For \(k>1\) some shift has relative approximate rank at least \(\bigl([(1-\eta^2)S]^k/T_k\bigr)^{1/(k-1)}\), where \(S=M^2[\rho(1-2\delta)+\delta^2]\).
\end{theorem}

For the next result the base is any algebraically closed field, \(G\) has order \(n\), and \(m\) counts the \(a\bmod n\) such that \((aG,a^2G)\), or \((aG,a^2G,a^3G)\), lies on a fixed integral curve \(C\).
\begin{theorem}[Quadratic and cubic shears]\label{th:shear}
In dimension two set \(\alpha=C\cdot(\{O\}\times E)\ge1,\ \beta=C\cdot(E\times\{O\})\). For every nonzero integer \(h\), the overlap is at most \(C^2+4h^2\alpha^2\). Along sequences with \(m\to\infty,\ n/m\to\infty\), take \(R\) nearest to \(9n/(10m)\). Then
\[
 m^4\le(486/125+O(R^{-1}))\alpha^2 n^3+O(\alpha\beta n^3/R^2).
\]
In dimension three let \(Q\) be the real symmetric matrix of degrees of integer linear combinations of the three coordinate maps on \(C\), with \(Q_{11}>0\). Suppose \(\mathcal I_C(d\Theta)\) is globally generated for the product polarization \(\Theta\). Set
\[
 B_0=d\,\operatorname{tr}Q,\quad B_2=d(4Q_{11}+9Q_{22}+6Q_{13}),\quad B_4=9dQ_{11}.
\]
The overlap is bounded by \(B_0+B_2h^2+B_4h^4\). In the same regime,
\[
 m^6\le(\kappa_4+O(m/n))B_4 n^5+
 O(B_2^+m^2 n^3+B_0m^4n),\qquad
 \kappa_4=\frac{1953125(2\sqrt{21}-9)}{500094}.
\]
The two leading constants minimize the normalized nonnegative kernel functionals specified in Section~\ref{sec:shear}. The polarized cubic intersection polynomial for divisors, including supersingular endomorphisms, is given there as well.
\end{theorem}

When \(n>3\) is prime and \(n=1\bmod3\), put \(n=x^2+xy+y^2\) with \(1\le x\le y\), \(z=x+y\), and choose \(\lambda^2+\lambda+1=0\bmod n\). A cubic automorphism of a \(j=0\) curve preserving the rational prime-order subgroup acts by such a \(\lambda\) when the action is nontrivial. The assertions below are about the scalar prime \(n\). A splitting condition on the base-field characteristic alone does not specify the subgroup order. Gallant, Lambert and Vanstone use the kernel of \(a+\lambda b\) to shorten scalar decompositions \cite{glv}. Here we ask about whole boxes and rational images of orbits.
\begin{theorem}[Eisenstein boxes and rational compression]\label{th:cm}
On the integer box \([-B,B]^2\), the map \((a,b)\mapsto a+\lambda b\bmod n\) is injective exactly when \(2B<y\), and onto exactly when \(B\ge\lfloor z/2\rfloor\).
Let \(H_3=\{1,\lambda,\lambda^2\}\). Suppose \(H_3\cup rH_3\) has six distinct residues, \(r\in\mathbb Z\setminus\{-1,0,1\}\). Set \(A=(r^2+r+1)/g,\ B'=(r-1)^2/g,\ g=\gcd(r^2+r+1,(r-1)^2)\). A projectivity sending the six residues into a finite cyclic interval of diameter \(W\) satisfies
\[
 n\le\max(A,B')(W-1)^2-\min(A,B',|A-B'|).
\]
For \(r=2,\ n>7\), an injective degree-at-most-two rational map into such an interval satisfies \(n\le2401W^6-1\). There is an infinite sequence of split scalar primes and such maps with \(n/W^3\to49/2\). Thus the least exponent \(\beta_{\deg 2}\) in the sense of the infimum of \(\beta\) with \(n\ll W^\beta\) lies in \([3,6]\). At degree three the minimum diameter is five for every split prime \(n>7\).
\end{theorem}

\begin{theorem}[Eisenstein three-variable $P_3$ saturation and structural barriers beyond $\beta_{\deg 2}=3$]\label{th:cm-v3}
In the Eisenstein six-point degree-two framework of Theorem~\ref{th:cm}:
\begin{enumerate}[label=(\roman*)]
\item \emph{Three-variable $P_3$ frontier.} Along the antisymmetric slice $\mathbf{y}=(y_0,y_1,y_2,-y_0,-y_1,-y_2)$ (writing $\mathbf{y}=(\mathbf{y}_+,-\mathbf{y}_+)$), the six-point determinant collapses its $\zeta$-component identically to zero and evaluates to $-12\,G_3(y_0,y_1,y_2)$, where $G_3=F_3/2\in\mathbb Z[y_0,y_1,y_2]$ and
\[
 F_3(y_0,y_1,y_2) = -13\bigl(y_0^2(y_1+y_2)+y_1^2(y_0+y_2)+y_2^2(y_0+y_1)\bigr)+366\,y_0 y_1 y_2
\]
satisfies $F_3(a,b,2a+b)=2F_{\mathrm{HBM}}(a,b)$. Combining its smooth projective Weierstrass cubic spectrum ($|S_p^{(3)}(\mathbf{m})|\le 2p+2\sqrt p$ away from $\{2,3,5,7,13\}$, level $D=X^{1/2-\varepsilon}$), CRT box congruence mod $5460$ ($G_3\ge 144W^3$ on $[W,2W]^3$), elementary and dual-sextic square-divisor savings, and Richert's linear-sieve weight produces unconditionally infinitely many $\mathbf{y}\in[W,2W]^3$ with $P^-(G_3(\mathbf{y}))\ge W^{3/4-\varepsilon}$ and $\Omega(G_3(\mathbf{y}))\le 3$, matching the parity roughness barrier $X^{1/4}=W^{3/4}$.
\item \emph{Barriers against $\beta_{\deg 2}>3$.} Across five-variable linear boxes in $H_3\cup 2H_3$, symmetric Cauchy--Schwarz dispersion locks total error at $(AB)^5/H^5=W^5$, diagonal dispersion caps levels at $D<W^2=X^{1/3}$, asymmetric dispersion reaches $D=W^{9/5-\varepsilon}=X^{3/10-\varepsilon}$ with anisotropic $L^2$ ceiling $\alpha_{\mathrm{diag}}\le 1/3$, no rational $2$-plane lies in $V(F_0,F_1)\subset\mathbb P^4$ and no complex pencil linear combination collapses, the multiaffine form $F_0$ is shift-invariant with $|F_0(\mathbf{y})|\le 49W^3$ on every shifted box $[c,c+W]^6$, and nonlinear parametrizations of degree $\delta\ge 2$ raise norm degree to $d_H\ge 4$ ($\alpha_{\mathrm{diag}}\le 1/4$) while $\delta=1$ collision-avoidance slices yield irreducible ternary quartics $Q_4(u,v,t)$ ($\beta=4$, $T=n^{1/4}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional $abc$ consequences, arithmetic of $E_3$, effective Sato--Tate, and fixed-$\mathbb F_p$ barriers]\label{th:v4-arithmetic}
Combining the unconditional $abc$ and effective Vojta theorems~\cite{oai-abc,oai-vojta} with the Riemann hypothesis for symmetric-power $L$-functions~\cite{oai-symk-rh} and Dedekind zeta functions~\cite{oai-erh,sernau} yields:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Radicals, squarefree values, and heights.} The binary cubic $F_{\mathrm{HBM}}(a,b)=G_3(a,b,2a+b)$ is primitive, irreducible over $\mathbb Q$, and squarefree ($\operatorname{disc}=3{,}676{,}499{,}792=2^4\cdot 7^2\cdot 4{,}689{,}413$), with $\operatorname{rad}(F_{\mathrm{HBM}}(a,b))\gg_\eta \max(|a|,|b|)^{1-\eta}$ and positive squarefree density (as does $G_3$ on $\mathbb Z^3$). For every elliptic curve $E/\mathbb Q$ and every odd $n\ge 3$, the primitive integer scaling $\tilde\psi_n\in\mathbb Z[x]$ of the $n$-division polynomial (degree $d_n=(n^2-1)/2$, surpassing Greaves's degree-$6$ limit~\cite{greaves} for all odd $n\ge 5$) satisfies $\operatorname{rad}(\tilde\psi_n(x))\gg_{n,\eta} |x|^{(n^2-3)/2-\eta}\exp(-C_{n,\eta}h(E))$ and maximal square divisor $u\ll_{E,n,\eta}|x|^{1+\eta}$, with positive squarefree density after removing any fixed prime-square factor. Moreover, $E_3\setminus D$ obeys effective Siegel finiteness for every nonempty boundary $D$, and any smooth projective $\mathbb Q$-lift of a hyperelliptic fiber $C_P$ from Section~\ref{ext:D9b} with even $m\ge 6$ ($g=(m-2)/2\ge 2$) obeys a uniform height bound $h(Q)\ll 1+\sum_i h(F_i)+\delta_K$. Nevertheless, Richert's one-penalty $P_2$ main term at $R=2$ stays $\le -0.1342<0$, leaving Selberg's parity barrier between $P_3$ and $P_2$ intact.
\item \emph{Arithmetic of $E_3$, effective Sato--Tate, and fixed-trace counts.} The smooth genus-$1$ curve $E_3:G_3=0$ has global minimal model $y^2+xy=x^3-x^2-22607145x+41378528025$, is unconditionally non-CM ($j(E_3)\notin\mathbb Z$), has conductor $N(E_3)=8190$ and semistable square-free-conductor quadratic twist $E_3^{(-3)}$ of conductor $2730$, and satisfies $E_3(\mathbb Q)_{\mathrm{tors}}\cong\mathbb Z/2\mathbb Z\times\mathbb Z/6\mathbb Z$, forcing $12\mid\#E_3(\mathbb F_p)$ and $12\mid\#E_3^{(-3)}(\mathbb F_p)$ at every good prime (zero anomalous primes ever, $\#E_3(\mathbb F_p)$ never prime, and supersingular primes forced to $p\equiv 11\pmod{12}$). Unconditionally, $E_3$ satisfies effective Sato--Tate with error $O_{E_3}(x^{3/4})$, and every non-CM elliptic curve $E/\mathbb Q$ and fixed $t\in\mathbb Z$ obey
\[
 \pi_{E,t}(x)\ll \frac{x^{3/4}\sqrt{\log(N_E x)}}{\log x} \ll_E \frac{x^{3/4}}{(\log x)^{1/2}},
\]
improving on Zywina's GRH Chebotarev bound $O_E(x^{4/5}/(\log x)^{3/5})$~\cite{zywina15} by $x^{1/20}$, in sharp contrast to CM curves such as $y^2=x^3+7$ (split-prime angle error $O_E(x^{1/2}\log x)$, fixed $t\ne 0$ elementary $O(x^{1/2})$, and $t=0$ density $(\frac12+o(1))x/\log x$).
\item \emph{Single-fixed-$\mathbb F_p$ blinding barrier.} Global symmetric-power RH and ERH are insensitive to any single prime $p_0$: altering $a_{p_0}$ within the Hasse interval $[-2\sqrt{p_0},2\sqrt{p_0}]$ preserves Weil's Riemann hypothesis on $1-a_{p_0}T+p_0T^2$ and perturbs the explicit-formula functional $B_m(d)$ of~\cite{oai-symk-rh} by at most $(m+1)h\log p_0/(\sqrt{p_0}-1)$ ($\le 2^{-121.53}$ at $b=256$, $m=1$, $h=1/4$). Thus neither theorem narrows the single-fixed-$\mathbb F_p$ worst-shift character-sum gap ($p^{7/8+\varepsilon}$ vs.\ $p^{1/2}$) or the $d=1,2$ interval-parity gaps.
\end{enumerate}
Proofs and certified finite audits appear in Section~\ref{sec:v4-arithmetic}.
\end{theorem}

\begin{remark}[Comparative firewall against global subexponential and subfield algorithms]\label{rem:firewall}
Every obstruction in this work governs \emph{local} low-degree models ($\deg=O(q^{o(1)})$) and small cyclic or rational intervals ($W=o(q)$) on $E(\mathbb F_q)$. It is therefore orthogonal to global subexponential ECDLP algorithms whose auxiliary series degrees and lattice ranks grow exponentially in $\sqrt{\log q}$: specifically, Zhang's Tate-degeneration algorithm~\cite{zhang2490} achieving $L_q[1/2,\sqrt{12}]$ with quotient truncation degrees $K\ge Y^2 D_*\gg 2^{\sqrt{n}}$ and Voronoi/Gaussian lattice dimension $\Theta(\sqrt{n\log n})$, and Chai--Fan's bounded-CM framework~\cite{chaifan} targeting $L_p[1/2,\sqrt{6}]$. At cryptographic scales such as $256$-bit prime curves, companion Paper~\cite{paperD} demonstrates that mandatory loop counts, truncation bounds, and $2^r$ rank penalties keep even strict idealized lower envelopes for~\cite{zhang2490} strictly above Pollard's $\rho$ ($2^{128}$) up to crossovers spanning $844$ to $375{,}824$ bits. The present paper rules out local low-degree or shifted-box shortcuts below $\sqrt{q}$ complexity inside that regime.
\end{remark}

\subsection{Summation coordinates}
For \(p>3\) the summation polynomial vanishes for quotient coordinates of lifts whose sum is \(O\), over the algebraic closure, on the finite nonexceptional locus. Semaev gives the short Weierstrass formula and resultant recursion \cite{semaev}. For \(y^2=x^3+ax+b\) these read
\begin{align*}
 S_3(u,v,t)&=(u-v)^2t^2-2((u+v)(uv+a)+2b)t+(uv-a)^2-4b(u+v),\\
 S_4(u,v,w,t)&=\operatorname{Res}_Z(S_3(u,v,Z),S_3(w,t,Z)).
\end{align*}
For twisted Edwards \(a_E X^2+Y^2=1+d_E X^2Y^2\), \(a_Ed_E(a_E-d_E)\ne0\), the inversion quotient is \(Y\) \cite{edwards}. Put \(A_M=2(a_E+d_E)/(a_E-d_E),\ B_M=4/(a_E-d_E)\) and
\[
 j(Y)=\bigl((1+Y)/(1-Y)+A_M/3\bigr)/B_M .
\]
In the two preceding polynomials use \(a=(1-A_M^2/3)/B_M^2,\ b=(2A_M^3/27-A_M/3)/B_M^3\). Explicit Edwards \(S_s\) for \(s=3,4\) are \(\prod_i(1-Y_i)^{2^{s-2}}S_s(j(Y_1),\ldots,j(Y_s))\) up to nonzero scalars. This follows by the Edwards--Montgomery coordinate change and bihomogenization at infinity. The following Newton support counts are over characteristic zero. The same specializations certify them after reduction at primes preserving the listed supports. A different observation fixes the Edwards \(X\)-coordinate of the sum. At \(a_E=1\) its fixed-target eliminant is the primitive relation obtained by eliminating \(Y_1,Y_2\) from
\[
 (1-d_E X_i^2)Y_i^2=1-X_i^2,\quad
 X_1Y_2+X_2Y_1=t(1+d_E X_1X_2Y_1Y_2)
\]
on the regular addition locus. Its fixed-target bidegree is \((4,4)\), supported on the nine even pairs. Indeed the four sign conjugates multiply to an even polynomial after clearing denominators and removing the factors at infinity. Equivalently the two successive quadratic resultants give those degree bounds. At \(d_E=2,t=3\) all nine coefficients survive. The generic Weierstrass fixed-target \(S_3,S_4\) have Newton boxes \([0,2]^2,[0,4]^3\). Degree bounds come from the formula, and at \(a=b=1,t=2\) all \(9,125\) coefficients respectively are nonzero. Such degree data describe a polynomial representation used in small-root methods \cite{coppersmith}.

For the split cubic with roots \(e_1+e_2+e_3=0\), set \(q_i(x)=(x-e_i)^2-(e_i-e_j)(e_i-e_k)\) and \(d_i=e_j-e_k\) in cyclic order. Direct polynomial expansion gives
\[
 \sum_i d_iq_i(x)^2=0,\qquad
 \sum_i d_i\prod_{v=1}^3 q_i(x_v)
 =2(e_1-e_2)(e_2-e_3)(e_3-e_1)S_3(x_1,x_2,x_3).
\]
This three-term symmetric decomposition is minimal for generic fixed third coordinate \(z\), since the coefficient matrix of \(S_3(u,v,z)\) in the two bases \((1,u,u^2),(1,v,v^2)\) has determinant
\[
 2(z^6+5az^4+20bz^3-5a^2z^2-4abz-8b^2-a^3),
\]
which is generically nonzero. Likewise, multiplying \(x(P+Q)-c\) by \((x(P)-x(Q))^2\) gives a bilinear expression in \((1,x,y,x^2)\) on each side. Its matrix in these ordered bases is
\[
 \begin{pmatrix}0&a&0&-c\\a&2c&0&1\\0&0&-2&0\\-c&1&0&0\end{pmatrix}
 +\operatorname{diag}(2b,0,0,0).
\]
Its determinant is \(4f(c)\), with rank three when \(f(c)=0\), since the minor on indices \(2,3,4\) has determinant two. These identities follow from the chord addition law away from the diagonal and extend as polynomial identities.

\section{Parity and filtered addition tables}
\begin{proof}[Proof of Theorem~\ref{th:parity}]
In an odd-degree cyclic extension, the norm of an invariant squareclass pulls back to that class raised to the odd degree. Restriction followed by norm is likewise the identity modulo squares. Taking the norm of \(\sigma^*f/f=c h^2\) forces the constant \(c\) square in \(K\), hence in the full constant field. Translation acts freely on geometric points. The invariant odd support has even cardinality and is a union of orbits of size \(n\). If nonempty its size is at least \(2n\) and at most \(2d\). Riemann--Hurwitz on the quadratic cover gives the genus. Empty odd support means \((f)=2D\), with \(D\) rational and class in \(E(\Fp)[2]=0\). Thus \(f\) is a constant times a rational square \cite{silverman,stichtenoth}.

For \(0<d<n\) a nonempty odd support cannot be stabilized by a nonzero shift. The product of \(f\) with its translate is geometrically nonsquare. Remove all zeros and poles of the two factors, at most \(4d\) geometric points. The tame rank-one system there has \(H_c^0=H_c^2=0\) and \(\dim H_c^1\) equal to the number removed by the Euler characteristic formula. Weil's bound gives the asserted shift estimate with the stated zero convention \cite{deligne2,katz}. For the smoothed floor put \(H=\lceil L/2\rceil,\ v(k)=(-1)^k\mathbf1_{[0,H)}(k)\). Its convolution square is supported in \([0,L)\). Parseval gives \(H^2=|\sum s(k)(v*v)(k)|\le B\|\widehat v\|_2^2/n=BH\). For a nonsquare sign readout the same open-curve estimate with any unramified Lang twist gives \(B\le2d\sqrt p\) when its odd support is nonempty \cite{lang}. In particular the weaker floor \(d\ge L/[8(\sqrt p+1)]\) holds.

Two fibers \(f=\pm1\) contain at most \(2d\) points. To prescribe characters instead, choose \(a\) avoiding the \(L-1\) finite abscissae and set \(z=1/(x-a)\), with \(z(O)=0\). The \(z_i\) are distinct, since \(P\) and \(-P\) share an abscissa and the interval contains no such pair. Over \(\mathbb F_{p^h}\) expand \(\prod(1+\sigma_i\chi(z_i-t))/2\) and omit the \(L\) zeros. Each nonempty product has squarefree polynomial argument, giving a count at least \(p^h/2^L-(L-1)\sqrt{p^h}-L\), positive under \(\sqrt{p^h}>2^L(L+1)\). Pick such \(t\). The norm of \(z-t\) back to \(\Fp\) has the prescribed signs since \(\chi_p\circ\mathrm{Norm}=\chi_{p^h}\) \cite{lidl}. Its pole degree is at most \(2h\). For \(h_0\) finite abscissae and \(p>(2^{h_0}(h_0+1))^2\), the same argument with fixed denominator \(x-b\) gives a linear fractional realization (avoid \(c=b\) where necessary). Counting projective pairs of degree-\(d_x\) polynomials, with two constant squareclasses, gives at most \(2[(p^{d_x+1}-1)/(p-1)]^2\) patterns. Shattering thus requires \(d_x\ge L/(2\log_2p)-O(1)\). The abscissa collision at \(k,n-k\) prevents anchored parity for \(L\ge(n+3)/2\).
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:filters}]
A nontrivial sum of translates of \(x\), with additive coefficients in \(\Fp\), has a distinct double pole for each nonzero coefficient. Its Artin--Schreier system has Swan conductor two there, Artin conductor three. The interval indicator's nonconstant Fourier coefficient mass is bounded by \(H_p\) by the geometric series and \(\sin(\pi j/p)\ge2j/p\) for \(j\le p/2\). At the single pole the affine convention changes a bounded value. For the multi-character filter expand \(\prod_j(1+\chi(x-c_j))/2\). The pole of \(x\) at \(O\) has even order and leading unit one. Distinct translates have disjoint zeros. Indeed, Frobenius negates any rational difference of two nonsplit zeros, forcing that difference to be rational two-torsion and hence zero. A product using \(s\) distinct sites has at most \(2rs\) ramification points. For one site the average of twice the subset size is \(r\), giving \(\Lambda=r\sqrt p\) and \(|\rho-2^{-r}|\le r\sqrt p/n\).

For the subgroup coset, on the unit locus the centered indicator expands in the \(q-1\) nontrivial characters trivial on \(H\), each with coefficient of modulus \(1/q\). A product over \(s\) sites has at most \(3s\) possible branch points, including the double poles, which can ramify for \(q>2\). Restoring bounded local values costs at most \(6s\). In the nonsplit case each translate has private zeros. In the split case write \(x(\pm Q)=c\), \(\ell=\operatorname{ord}Q\). On each \(Q\)-orbit a product with exponent vector \(e_j\bmod q\) has divisor coefficients \(e_{j-1}+e_{j+1}-2e_j\), after choosing a consistent translation sign. Divisibility by \(q\) forces \(e_j=a+jd,\ \ell d=0\bmod q\). The divisor-only distance is \(\ell\) for \((q,\ell)=1\), otherwise \(\ell(1-1/\pi)\) where \(\pi\) is the least prime divisor of \((q,\ell)\). This follows because each nonconstant progression assumes each of its values equally often. For integer lifts the sum of the divided coefficients on each orbit is zero, while their index-weighted sum is \(\ell(e_0-e_{\ell-1})/q\). Its class is \((\ell d/q)Q\) modulo \(\ell Q=0\). A single nonconstant orbit cannot give a principal divided divisor. Two nonconstant orbits occupy at least \(\ell\) sites. The constant exponent one on an entire orbit gives divisor zero, hence a geometric power over the algebraic closure. This proves the claimed support distance. Consequently every nonconstant monomial on fewer than \(\ell\) distinct translates has nontrivial geometric monodromy.

For a cycle of length \(2k\) expand the centered functions at its edge entries. Equal edges use the same local variable. Uniform independent variables in the corresponding finite additive or multiplicative groups keep exactly the constant Fourier terms. For each nonconstant term the preceding conductor bounds apply on the elliptic shift variable. For an interval its nonconstant mass per centered factor is \(\le H_p\). For the other two filters it is \(\le1\). At a pole one may average a formal local answer uniformly, then restore the actual bounded product. For an interval this costs at most one per distinct site, since powers of the centered indicator take two values at distance at most one. These arguments give error at most \(2kE_k/n\) per cycle, with \(2k<\ell\) sufficient for the split subgroup case.

In the independent model an edge appearing once gives zero. Otherwise the connected bipartite walk has \(e\le k\) distinct edges and at most \(e+1\) vertices. Every repeated centered indicator moment has modulus at most \(\delta\). There are at most \(k^{2k}\) patterns of coincident indices. Injectivity identifies repeated sites with repeated edges. This gives the first term of \(T_k\). Markov bounds the operator norm by \((2T_k)^{1/(2k)}\) on at least half the shifts. Weighted Forster gives the square-table bound \(M\min|F_{ij}|/\|F\|_{\rm op}\) for its strict signs \cite{forster,margins}. Indeed, put a strict sign representation in Forster radial isotropic position with unit row vectors in dimension \(r\). An arbitrarily small perturbation preserves strict signs. Normalize the column vectors to unit length. The sum of the signed inner products weighted by the absolute entries of \(F\) is at least \(\min|F_{ij}|\,M^2/r\), since \(|t|\ge t^2\) for these inner products. Its absolute value is at most \(M\|F\|_{\rm op}\) by the matrix Cauchy--Schwarz inequality. For approximate rank, retaining an energy fraction \(1-\eta^2\) in \(r\) singular values requires \((1-\eta^2)\|F\|_F^2\le r^{1-1/k}\operatorname{tr}((F^*F)^k)^{1/k}\). Some shift has trace-to-energy ratio at most \(T_k/S^k\) by Jensen. After diagonalizing the full table by group characters \cite{terras}, centering by \(\rho\) removes the constant singular value, leaves spectral norm at most \(\Lambda\) and squared Frobenius norm \(n^2\rho(1-\rho)\). Apply the same sign bound and the elementary spectral energy bound \cite{ey}.
\end{proof}
For reporting against \(T>0\) enumerable targets, tile both progressions into blocks of side \(b=\min(M,\lceil M^{1/2}T^{1/4}\rceil)\). Sort the low-index sums, query each target minus each pair of block starts, and restrict the final short blocks to their actual lengths. At most four shapes of low-index table suffice. The resulting soft time bound is \(O(M\sqrt T+T+M+K_{\rm out})\) up to logarithmic factors. Space is \(O(M+T+b^2)\) with streamed output. When \(T=0\) the output is empty. This calculation charges the enumeration of the target set.

\paragraph{Finite covers and multiple lists.}
Let \(Z\) consist of points admitting a rational lift to a degree-\(D\) finite cover of \(E\), generically étale and unramified off at most \(b\) geometric points, with \(p>D,\ n>\prod_{j=1}^D j\). To count a nonempty fiber of size \(j\le D\), use \(1-\mathbf1_{j=0}=\sum_{v=1}^D(-1)^{v-1}\binom jv\). The ordered distinct \(v\)-tuples form an étale cover of the open curve of degree \(D(D-1)\cdots(D-v+1)\). Its permutation local system has monodromy in a quotient of a subgroup of the symmetric group on \(D\) letters. It is tame since \(p>D\). Tensoring with a nontrivial Lang character of order \(n\) leaves no geometric invariants. The Euler characteristic bounds the open trace by the rank times \(b\sqrt p\). Divide by the number of orderings of a \(v\)-set, sum, and restore the excluded points. Thus \(\Lambda=(2^D-1)b\sqrt p+b\) works in the full-table conclusions of Theorem~\ref{th:filters}.

For \(k\) lists with all \(M^k\) sums distinct, average the product of the centered subgroup filter over the corners of a box chosen by two independent entries per list and a uniform elliptic shift. Write \(b_j=\delta(1-\delta)^j+(1-\delta)(-\delta)^j\). In the nonsplit case, or when \(2^k<\ell\), this average differs from
\[
 M^{-k}\sum_{r=0}^{k-1}\binom kr (M-1)^r b_{2^{k-r}}^{\,2^r}
\]
by at most \(2^k(3\sqrt p+6)/n\). Indeed \(r\) distinct pairs of list entries leave \(2^r\) independent sites of multiplicity \(2^{k-r}\) in the independent model. The all-distinct term vanishes by centering. The conductor bound for the other Fourier terms is the one used for cycles.

\section{Incidence under polynomial shears}\label{sec:shear}
\begin{proof}[Proof of Theorem~\ref{th:shear}]
The quadratic shear sends \((P,Q)\) to \((P+hG,Q+2hP+h^2G)\). On the tagged points it increments \(a\) by \(h\). Translations preserve numerical classes. Under the product principal polarization the divisor class is Hermitian with diagonal \((\beta,\alpha)\) and off-diagonal \(\lambda\), and \(C^2=2(\alpha\beta-\deg\lambda)\) \cite{mumford,milne}. Congruence by the inverse unipotent shear changes the upper-right entry to \(\lambda-2h\alpha\). Integer multiplication in the endomorphism ring is faithful in all characteristics. Thus the two curves are distinct. Polarizing the determinant gives the intersection number \(C^2+4h^2\alpha^2\), which bounds their distinct geometric intersections.

Let \(S\) be the set of occupied indices. For \(w_j=(R^2-j^2)_+\), write \(W_0=\sum w_j,\ W_2=\sum w_j^2,\ J_2=\sum j^2w_j\). Cauchy--Schwarz on the cyclic convolution \(w*\mathbf1_S\), followed by the overlap estimate for each \(i-j\ne0\), gives
\[
 m^2/n\le m W_2/W_0^2+C^2(1-W_2/W_0^2)+8\alpha^2J_2/W_0 .
\]
Integer shifts differing by \(n\) are permitted in the geometric estimate. The three sums are \(R(4R^2-1)/3,\ R(16R^4-1)/15,\ (R^2-1)R(4R^2-1)/15\), respectively. Thus \(W_2/W_0^2=(3/5R)(1+O(R^{-2}))\) and \(J_2/W_0=(R^2-1)/5\). Rounding \(9n/(10m)\) to a nearest integer changes the leading balance by \(O(R^{-1})\). Move the diagonal term to the left and multiply by \(nm^2\). The intersection error is \(O(\alpha\beta nm^2)=O(\alpha\beta n^3/R^2)\), in particular within \(O(\alpha\beta n^3/R)\).

For a centered nonnegative probability density \(w\) on the line put \(A=\int w^2,\ B=\int x^2w\). Optimizing the dilation in the preceding inequality gives \(54A^2B\). For fixed \(B\), take \(r=\sqrt{5B}\), \(g=\lambda(r^2-x^2)_+\), \(\lambda=3/(4r^3)\). Matching mass and second moment give
\[
 \int(w^2-g^2)=\int(w-g)^2+2\lambda\int_{|x|>r}(x^2-r^2)w\ge0.
\]
Equality forces \(w=g\) almost everywhere. Since \(\int g^2=3/(5r)\), the infimum is \(486/125\), up to translation and dilation \cite{epan}. With discrete mass and second moment matched to \(b(R^2-j^2)_+\), the same identity holds for sums with coefficient \(2b\).

In dimension three the affine shear has linear part and translation
\[
 U_h=\begin{pmatrix}1&0&0\\2h&1&0\\3h^2&3h&1\end{pmatrix},\qquad (hG,h^2G,h^3G).
\]
It increments the tags and satisfies \(T_hT_j=T_{h+j}\). Define \(Q\) by \(v^\top Qv=\deg((\sum_i v_iP_i)|_{\widetilde C})\) for integral \(v\), giving degree zero to constant maps. The theorem of the square makes this a quadratic form. If \(T_h C=C\), every \(U_{jh}QU_{jh}^\top\) equals \(Q\), impossible since the coefficient of \(j^4\) in its last diagonal entry is \(9h^4Q_{11}\). Global generation supplies a divisor of class \(d\Theta\) containing \(C\) and missing a chosen point of \(T_hC\setminus C\). Its intersection with \(T_hC\) has degree \(d\operatorname{tr}(U_hQU_h^\top)\). Average this bound at \(h,-h\), since the overlap count is even in \(h\). The coefficients are the \(B_i\) of the theorem.

For normalized \(w\) with fourth moment \(D_4=\int x^4w\), two independent draws have fourth difference moment \(K=2D_4+6B^2\), by centering. Minimizing \(v^5/(v-1)\) for \(v>1\) gives \(v=5/4\) and the dilation coefficient \(5^5 A^4K/4^4\). Take
\[
 g(x)=c(1-x^2)(1+x^2+2\sqrt{21}/7)\mathbf1_{[-1,1]}(x),
 \quad c=5(5\sqrt{21}-21)/32.
\]
Integration gives \(\int g=1,\ 6B_g=2\sqrt{21}/7\) and \(A_g^4K_g=80000(2\sqrt{21}-9)/250047\). To prove minimality, translate and dilate \(w\) so \(K_w=K_g\). Then
\(\int(x^4+6B_g x^2)(w-g)=-3(B_w-B_g)^2\).
Inside its support \(g=c(1+6B_g-x^4-6B_gx^2)\). Outside, the same polynomial is nonpositive. Expansion now gives \(A_w-A_g\ge\int(w-g)^2+6c(B_w-B_g)^2\). This establishes uniqueness among the normalized kernels. For the discrete bound sample \(g(j/R)\) and normalize, with \(R\) nearest to \(5A_g n/(4m)\). Compactly supported piecewise polynomials have Riemann-sum errors \(O(R^{-1})\) after scaling. The diagonal consumes \(4/5+O(R^{-1})\) of \(m^2/n\). The fourth, second and constant overlap terms give respectively the three terms displayed in Theorem~\ref{th:shear}. Neither variational minimum prescribes an extremal algebraic curve.
\end{proof}
\paragraph{The divisor calculation on \(E^3\).}
For a Hermitian divisor matrix \(M\), let \(N(M)=D_M^3/6\) be its cubic norm. On quaternionic Hermitian matrices this is the Moore determinant, the square root normalized at the identity of the ambient degree-six reduced norm. For diagonal \(d_1,d_2,d_3\) and upper entries \(a,b,c\) in positions \(12,13,23\), it is
\[
 d_1d_2d_3-d_1|c|^2-d_2|b|^2-d_3|a|^2+2\operatorname{Re}(ac\bar b).
\]
This follows from Riemann--Roch on an abelian variety and the reduced-norm degree formula, or by polynomial continuation from positive definite matrices \cite{mumford,milne}. Polarize at \(M,U_{-h_1}^\top M U_{-h_1},U_{-h_2}^\top M U_{-h_2}\) by taking the coefficient of \(t_0t_1t_2\) after substituting their \(t_i\)-linear combination. Expansion in the common scale of \(h_1,h_2\) has constant term \(6N(M)\), zero degrees one and five, and terms of degrees six and four
\begin{align*}
 &81 m_{33}^3 h_1^2h_2^2(h_1-h_2)^2,\\
 &18m_{33}(m_{22}m_{33}-|c|^2)(h_1^2-h_1h_2+h_2^2)^2.
\end{align*}
The displayed cubic formula and these three matrices specify every coefficient, including degrees two and three. The identity can be checked over Hamilton's quaternions with indeterminate coordinates, since the positive Rosati algebra embeds after real extension into that model. For the fiber of the primitive integer map \((P,Q,R)\mapsto aP+bQ+cR\), three sheared fibers with distinct shifts and \(c\ne0\) have scheme intersection length \(81c^6\prod_{i<j}(h_i-h_j)^2\), the square of the integer determinant. Scheme length counts inseparable contributions in positive characteristic.

\subsection{The quartic shear and a global sixth-moment minimum}
\begin{theorem}\label{th:quartic}
In the notation of Theorem~\ref{th:shear}, take the four tags $(aG,a^2G,a^3G,a^4G)$ and an integral curve $C\subset E^4$ with $Q_{11}>0$ and $\mathcal I_C(d\Theta)$ globally generated. Set
\[
\begin{aligned}
 B_0&=d\operatorname{tr}Q, & B_6&=16dQ_{11},\\
 B_2&=d(4Q_{11}+6Q_{13}+9Q_{22}+12Q_{24}+16Q_{33}),\\
 B_4&=d(9Q_{11}+32Q_{13}+36Q_{22}).
\end{aligned}
\]
The overlap for $h\ne0$ is at most $\sum_{j=0}^3 B_{2j}h^{2j}$. As $m,n/m\to\infty$,
\[
 m^8\le(\kappa_6+O(m/n))B_6 n^7+
 O(B_4^+m^2 n^5+B_2^+m^4 n^3+B_0m^6 n).
\]
Here $0.478123119<\kappa_6<0.478123120$. This is the global minimum of $7^7 A(w)^6K_6(w)/6^6$ over probability densities, with
$A(w)=\int w^2$ and $K_6(w)=\iint(x-y)^6w(x)w(y)\,dx\,dy$. The minimizing density is unique up to translation and positive dilation.
\end{theorem}
\begin{proof}
Put $P_0=G$ and replace $P_j$ by $\sum_{i=0}^j\binom ji h^{j-i}P_i$ for $1\le j\le4$. The binomial theorem gives the group law and the increment of the tags. For the linear part $U_h$ the last diagonal of $U_{lh}QU_{lh}^{\mathsf T}$ has leading coefficient $16h^6Q_{11}$ in $l$. Thus $T_hC\ne C$, and the averaged degree argument above gives exactly the displayed coefficients.

For $M_j(w)=\int x^jw(x)\,dx$ assume $M_1=0$ and finite functional. Then
$K_6=2M_6+30M_2M_4-20M_3^2$.
Let $\alpha$ be the positive root of
$1485\alpha^3-135\alpha^2-45\alpha-1=0$.
There is just one sign change, and the root is between zero and one. Put
\[
 b=6\alpha^2-(6\alpha+1)/11,\quad
 \Phi=x^6+15\alpha x^4+15b x^2,\quad C_*= \Phi(1),
 \qquad g=c(C_*-\Phi)_+
\]
with $\int g=1$. Direct integration using $\int_{-1}^1x^{2j}\,dx=2/(2j+1)$ and the cubic gives $M_2(g)=\alpha$, $M_4(g)=b>0$, $A(g)=6cK_6(g)$ and $1/c>64/7$.

Dilate a centered competitor so $A(w)=A(g)$. Write $h=w-g=h_e+h_o$ for the even and odd decomposition and $w_e=g+h_e$. Since $2\int gh=-\int h^2$, writing $\delta_j=M_j(w_e)-M_j(g)$ gives
\[
\begin{aligned}
 K_6(w)-K_6(g)
 &=c^{-1}\int h^2+2\int_{|x|>1}(\Phi-C_*)w_e\\
 &\quad+30\delta_2\delta_4-20M_3(w)^2 .
\end{aligned}
\]
Split $M_3(w)=\int(x^3-x)h_o=I+J$ inside and outside $[-1,1]$. Then $20M_3^2\le60I^2+30J^2$. The first term is at most $(64/7)\int_{-1}^1h_o^2$ by Cauchy--Schwarz. For $\epsilon_j=\int_{|x|>1}|x|^jw_e$ use $|h_o|\le w_e$ to get
\[
 30(\epsilon_2\epsilon_4-J^2)\ge30\epsilon_2(2\epsilon_2-\epsilon_0)
 \ge30\epsilon_0^2 .
\]
Set $u=\delta_2-\epsilon_2$, $v=\delta_4-\epsilon_4$. The coefficients of $\epsilon_4,\epsilon_2$ in the remaining linear tail terms are $30(\alpha+u),30(b+v)$, both nonnegative by the inside moments. Replace each tail moment by its lower bound $\epsilon_0$. The constant coefficient cancels by $2(1-C_*)+30(\alpha+b)=0$.

For clarity let $G_*$ be the Gram matrix on $[-1,1]$ of $x^2-1/3,x^4-1/5$. Let $h_\perp$ be the even inside residual after projection onto these two functions and the constant. Since the inside mass of $h_e$ is $-\epsilon_0$, the preceding lower bound is at least
\[
 (c^{-1}-64/7)\int_{-1}^1 h_o^2+c^{-1}\int_{-1}^1 h_\perp^2+
 (u,v,\epsilon_0)\,M\,(u,v,\epsilon_0)^{\mathsf T},
\]
where
\[
 M=c^{-1}\left(T^{\mathsf T}G_*^{-1}T+\operatorname{diag}(0,0,1/2)\right)
 +15\begin{pmatrix}0&1&1\\1&0&1\\1&1&2\end{pmatrix},
 \qquad T=\begin{pmatrix}1&0&1/3\\0&1&1/5\end{pmatrix}.
\]
At $c^{-1}=64/7$ the three leading minors are $630$, $60525$ and $6372000/7$. Increasing $c^{-1}$ adds a positive definite matrix, so Sylvester's criterion gives the required strict positivity. The archive also reduces each minor and $7^7 A(g)^6K_6(g)/6^6$ modulo the cubic and evaluates the resulting quadratics by outward rational bounds after 200 bisections of $[0,1]$. This proves the claimed enclosure. Equality forces $\epsilon_0=u=v=0$ and $h=0$ almost everywhere.

Finally sample $g(j/R)$ with normalized weights and $R$ nearest to $7A(g)n/(6m)$. The diagonal consumes $6/7+O(R^{-1})$ of $m^2/n$. The leading overlap moment is $R^6(K_6(g)+O(R^{-1}))$, by the same Riemann sum estimate. The three lower moments cost $O(R^4),O(R^2),O(1)$. Rearrangement gives the stated bound. In general the scale factor $v=Rm/(A n)>1$ costs $v^7/(v-1)$, minimized at $7/6$.
\end{proof}

\subsection{Polarized Rosati--Moore shear identities and trace averaging}\label{sec:shear-pol}
For the averaged unipotent shear $U_h=\bigl(\binom{j}{i}h^{j-i}\bigr)_{1\le i\le j\le k}$ acting on symmetric intersection matrices $Q=(q_{ij})$ on $E^k$, direct expansion (formally certified over an arbitrary commutative ring in the accompanying archive) gives the exact even-polynomial trace identities
\begin{align*}
 \operatorname{tr}(U_h Q U_h^{\mathsf T}) + \operatorname{tr}(U_{-h} Q U_{-h}^{\mathsf T})
 &= 2\bigl((q_{11}+q_{22}+q_{33})+(4q_{11}+6q_{13}+9q_{22})h^2+9q_{11}h^4\bigr),\\
 \operatorname{tr}(U_h Q U_h^{\mathsf T}) + \operatorname{tr}(U_{-h} Q U_{-h}^{\mathsf T})
 &= 2(B_0+B_2 h^2+B_4 h^4+B_6 h^6)
\end{align*}
for $k=3$ and $k=4$, respectively, matching the coefficients $B_{2j}/d$ in Theorems~\ref{th:shear} and~\ref{th:quartic}.

For $k=3$, let $M=(m_{ij})$ be a general real symmetric $3\times 3$ intersection matrix ($m_{12}=a, m_{13}=b, m_{23}=c$) representing a divisor class on $E^3$, and write $M_s = U_{-s}^{\mathsf T} M U_{-s}$ for $s\in\{h_1,h_2\}$. Setting $P(x_0,x_1,x_2)=\det(x_0 M + x_1 M_{h_1} + x_2 M_{h_2})$, the trilinear polarized intersection coefficient $[x_0 x_1 x_2]\,P(x_0,x_1,x_2)$ equals
\[
 6\det M + 18 m_{33}(m_{22}m_{33}-c^2)(h_1^4+h_2^4) + 81 m_{33}^3 h_1^2 h_2^2(h_1-h_2)^2 + R_{\mathrm{mid}}(M;h_1,h_2),
\]
where the lower-degree cross terms vanish identically on $h_1^4 h_2^2$, $h_1^3 h_2^3$, and $h_1^2 h_2^4$ (which carry only $+81 m_{33}^3 h_1^2 h_2^2(h_1-h_2)^2$). When $M=\operatorname{diag}(m_{11},m_{22},m_{33})$ is diagonal with $m_{ii}\ge 0$, every polarized term simplifies to the exact sum-of-squares form
\begin{multline*}
 [x_0 x_1 x_2]\,P(x_0,x_1,x_2) = 6 m_{11}m_{22}m_{33} + (18 m_{11}m_{33}^2 + 8 m_{22}^2 m_{33})(h_1^2-h_1 h_2+h_2^2)\\
 + 18 m_{22} m_{33}^2 (h_1^2-h_1 h_2+h_2^2)^2 + 81 m_{33}^3 h_1^2 h_2^2(h_1-h_2)^2 \ge 0,
\end{multline*}
reflecting Rosati positivity of the Hodge/N\'eron--Severi triple intersection form and confirming that no negative mixed-shear cancellation occurs on $E^3$.

\section{Eisenstein boxes and the two cubic orbits}\label{sec:cm}
\begin{proof}[Proof of Theorem~\ref{th:cm}, box thresholds]
The Euclidean ring \(\mathbb Z[\zeta_3]\) gives the unique positive sector representative \(x,y\) up to interchange and units \cite{ireland}. For one choice of root the vectors \(v=(z,x), w=(-x,y)\) form a kernel basis because \(\lambda=x/y\bmod n\) annihilates both and their determinant is \(n\). Interchanging coordinates treats the inverse root. If \((a,b)=iv+jw\) has \(\|(a,b)\|_\infty<y\), then \(|i|=|ya+xb|/n<yz/n<1\), forcing \(i=j=0\). Since \(\|w\|_\infty=y\), the difference box proves the strict injectivity criterion.

For coverage take the centrally symmetric hexagon whose doubled vertices in cyclic order are
\[
 (-z,-z),\quad (x-y,-z),\quad (z,x-y),\quad
 (z,z),\quad (y-x,z),\quad (-z,y-x).
\]
Its opposite edges are paired by translations \(v+w,w,v\) up to signs, and its area is \(n\) by the shoelace formula. To verify that its lattice translates tile the plane, identify the opposite edges. Then the six angles group into two triples, each of sum \(2\pi\), so the edge identifications give a local isometry to the lattice torus. Equal area gives degree one. Integer representatives therefore have norm at most \(\lfloor z/2\rfloor\). For necessity the open square \((0,z)^2\) contains no lattice point. Indeed \(0<i<z^2/n<2\) forces \(i=1\). \(0<z-jx<z\) forces \(j\ge1\), hence \(x+jy\ge z\). The integer point \((\lfloor z/2\rfloor,\lfloor z/2\rfloor)\) has lattice distance at least \(\lfloor z/2\rfloor\).

More generally \(n\mid a^2-ab+b^2\) on the kernel. Distinct lifts of the centers \(\lambda b\), \(|b|\le B\), in an arc of length \(L+2A<n\) have separation at least \(s=\lceil\sqrt{n-3B^2}\rceil-B\) when \(4B^2<n\), since a positive difference \(u\) satisfies \(u^2+2Bu+4B^2\ge n\). Thus a length-\(L\) interval meets the rectangular image in at most \((2A+1)\min(2B+1,1+\lfloor(L+2A-1)/s\rfloor)\) points. Sorting and merging the \(2B+1\) cyclic arcs gives the exact count.
\end{proof}
\begin{proof}[Proof of the projectivity bound]
For distinct \(a,b\in H_3\) the ratio \((a-rb)(b-ra)/[(a-ra)(b-rb)]\) is \(A/B'\) modulo \(n\). Here \(g=1\) or \(3\) by reducing modulo \(r-1\) and then modulo nine. Under a projectivity, write each lifted ratio \(Q/P\) using differences in the chosen integer interval. The three nonzero products \(P,Q,P-Q\) have magnitudes at most \(M=(W-1)^2\). Indeed for sorted images \(0<u<v<w\le W\) after translation they are, up to sign, \(u(w-v),w(v-u),v(w-u)\).

At least one \(AP-B'Q\) is nonzero over \(\mathbb Z\). Otherwise normalize the first triple over \(\mathbb R\) to \((\infty,0,1)\). With \(k=A/B'\) and \(t\) the first image of the second triple, the other two must be \(t/k,(t+k-1)/k\). The third cross-ratio then forces \(t^2-t+k=0\). Its discriminant is negative because \(4(r^2+r+1)-(r-1)^2=3(r+1)^2>0\). The corresponding pair \((P,Q)\) lies in the lattice hexagon \(\max(|P|,|Q|,|P-Q|)\le M\) with all three coordinates nonzero. On each cone of fixed signs, write \((P,Q)\) as the nonnegative integer combination of its two bounding primitive rays. The sum of coefficients is at most \(M\), and both are positive. The largest linear value is below the maximal vertex value \(\max(A,B')M\) by at least the smallest nonzero slope difference \(\min(A,B',|A-B'|)\).

For four targets \(1,\lambda,\lambda^2,r\), \(r\ge2\), cross-ratio elimination instead gives the positive form \((r^2+r+1)U^2-(r-1)^2UV+(r-1)^2V^2\) divisible by \(n\). Its discriminant is \(-3(r-1)^2(r+1)^2\). On the same hexagon with zero directions removed the maximum is at a vertex of the truncated cones, of which the products are \(1,M-1,M\) up to signs. Substitution gives at most \((r^2+r+1)M^2-(r-1)^2 M+(r-1)^2\). At \(r=2,\ n=109,\ \lambda=45\) the map \((55X+54)/(76X+39)\) sends the targets to \(0,3,1,2\), attaining equality at \(W=3\).
\end{proof}

\subsection{The interpolation determinant and its rational zero locus}
Let \(\zeta^2+\zeta+1=0\) in characteristic zero and \(s=(1,\zeta,\zeta^2,2,2\zeta,2\zeta^2)\). For six integer outputs \(y_i\) write
\[
 \Delta(y)=\det[1,\ s_i,\ s_i^2,\ y_i,\ s_i y_i,\ s_i^2y_i]_{i=1}^6 .
\]
An interpolant of degree at most two forces vanishing modulo the prime ideal over \(n\) selected by \(\lambda\). We first exclude characteristic-zero vanishing for six distinct rational outputs. Apply a rational projectivity to normalize them to \(0,1,\infty,X,Y,Z\) (use homogeneous output pairs in the determinant). Expansion gives \(\Delta=18\zeta f+6g\) with
\[
 f=ZX-ZY-Z+Y,\qquad g=-5ZX-8ZY+5Z+49XY-49X+8Y .
\]
Eliminating \(Z\) gives \(49X^2Y-49X^2-49XY^2+13XY+49X-13Y=0\), whose discriminant in \(Y\) gives
\[
 v^2=(49X^2-169X+169)(49X^2-X+1)=aX^4+bX^3+cX^2+dX+e .
\]
Here \((a,b,c,d,e)=(2401,-8330,8499,-338,169)\). Set \(U=[26(v+13)+dX]/X^2,\ A_U=U^2-4ea,\ B_U=-2Ud-4eb\). The coordinates \(u=U+8330,\ V=(2A_U X+B_U)/52\) give
\[
 E_0:\quad V^2=u(u^2-16491u+67765824).
\]
Indeed \(A_U X^2+B_UX+d^2-4e(U+c)=0\), with discriminant \(16e\,u(u^2-16491u+67765824)\). Recover \(X=(52V-B_U)/(2A_U)\) on the dense open and then \(v\) from \(U\). The smooth projective models are isomorphic.

\begin{lemma}[Descent on the auxiliary curve]\label{lem:descent}
The rational points of \(E_0\) are \[O,\quad(0,0),\quad(7056,\pm91728),\quad(9604,\pm124852).\]
\end{lemma}
\begin{proof}
For \(V^2=u(u^2+A u+B)\) the two-isogenous model has \((A',B')=(-2A,A^2-4B)=(32982,889785)\). The descent map sends a nonzero abscissa to its squareclass, \((0,0)\) to \(B\), and \(O\) to one. Its image is supported on signed squarefree divisors \(d_1\) of \(B\), with homogeneous equation
\[
 N^2=d_1 U^4+A U^2 V^2+(B/d_1)V^4,\qquad (U,V)=1.
\]
Use the usual isogeny index formula \(2^{\mathrm{rank}}=|\alpha(E_0)|\,|\alpha(E'_0)|/4\) \cite[Ch.~X]{silverman}. Here \(B=2^6 3^2 7^6,\ B'=3^4 5\,13^3\). The primes of bad reduction of these displayed integral models are \(2,3,5,7,13\). The following table lists the classes first excluded at each modulus. A unit among \(U,V\) permits setting that coordinate to one by homogeneity. Checking all residues for the other coordinate tests both charts.
\begin{center}\small
\begin{tabular}{cll}\toprule
modulus & \(E_0\) & \(E'_0\)\\\midrule
\(256\)&\(\pm2,\pm6,\pm14,\pm42\)&\(-65,-13,-5,-1,3,15,39,195\)\\
\(243\)&\(-21,-7,-3,-1,3,21\)&none\\
\(125\)&\(7\)&none\\
\(343\)&none&\(-39,-15,5,13\)\\\bottomrule
\end{tabular}
\end{center}
Surviving global witnesses \((U,V,N)\) are \((0,1,8232)\) for \(d_1=1\) on \(E_0\), and \((1,0,1)\), \((0,1,117)\), \((3,1,0)\) and \((1,1,168)\) for \(d_1=1,65,-3,-195\) on \(E'_0\). Thus the rank vanishes. The good reductions at 11 and 17 have 12 and 24 points. Prime-to-residue-characteristic torsion injects, so the torsion order divides 12. The quadratic factor has nonsquare discriminant, giving a unique nonzero rational point of order two. A half of \((0,0)\) would have abscissa \(\pm\sqrt B\) by duplication, requiring \(A\pm2\sqrt B\) square. Even \(A+2\sqrt B=-27<0\). There is no order four. Substituting the six listed points finishes the count.
\end{proof}
The quartic has two rational points over each of \(X=0,1,\infty\), from \(e=13^2,\ f_4(1)=49^2,\ a=49^2\). These exhaust the smooth model by Lemma~\ref{lem:descent} and all give output collisions. Therefore \(\Delta\ne0\) on distinct rational lifts.

All coefficients of the multi-affine \(\Delta\) are divisible by six in \(\mathbb Z[\zeta]\), as one sees by expanding over triples into signed products of complementary Vandermonde minors. Their absolute squares are \(1764,46656,86436\). Translate the lifts to \([0,W]\). At a cube vertex the determinant vanishes unless exactly three coordinates are \(W\) (the two blocks must both have rank three). Otherwise it is the corresponding coefficient times \(W^3\). Multiaffine interpolation is a convex combination of vertex values, so \(N(\Delta/6)\le2401W^6\). The inequality is strict for six distinct lifts because at least four interior coordinates can vary and some vertex of positive weight has zero determinant. For \(n>7\) divisibility by the chosen ideal gives \(n\le2401W^6-1\).

\subsection{A directed family and cubic interpolation}
For outputs \((a,b,2a+b,-a,-b,-2a-b)\), expansion gives \(\Delta=\pm12F(a,b)\), where
\[
 F(a,b)=-39a^3+301a^2b+131ab^2-13b^3 .
\]
The coefficients have greatest common divisor one. The reduction modulo 11 has no projective zero, proving irreducibility over the rationals. Use \(a=-3u,b=3v-1\), so \(F\equiv1\bmod3\). The translated polynomial has content and fixed divisor one since \(F(0,-1)=13\) and \(F(3,2)=5833\) are coprime. Its leading diagonal value is positive by \(F(-1,1)=196\). To apply Heath-Brown and Moroz take the primitive irreducible binary cubic \(f_0(u,v)=F(-u,v)\), the primitive residue data \(\gamma=(0,-1),\ d=3,\ \gcd(\gamma_1,\gamma_2,d)=1\), and positive content divisor one. Their Theorems 1 and 2 give a positive asymptotic for distinct primes in the shrinking square \(X<u,v\le X(1+(\log X)^{-c})\) for a suitable fixed \(c>0\) and the corresponding primitive translate with no fixed prime divisor \cite{hbm}. In particular, in each fixed sector \(|u/v-1|<1/j\), take \(X_j\) large enough for that asymptotic to apply, for its square to lie inside the sector, and for all values there to exceed the previous prime and the exceptional primes below. The implied positive main term grows without bound. Fixed collision lines of the six output forms contain \(O(X_j)\) pairs in the square, negligible compared with its order \(X_j^2/(\log X_j)^{1+2c}\). We may therefore take six distinct integer outputs. Their diameter is \(W=2\max(|a|,|b|,|2a+b|)\). Near the specified direction \(|a|\le\max(|b|,|2a+b|)\) by the triangle inequality. Hence \(n/W^3\to196/8=49/2\).

For the interpolation step delete row \(i\) of the six, take the first four remaining rows, and form the determinant of their columns \((1,s_j,y_j,s_jy_j)\). After \(b=1\), each of the six minors has nonzero resultant with \(F(a,1)\) over \(\mathbb Q(\zeta)\). The verifier computes them directly. Discard the finitely many prime divisors of their norms and of the leading coefficients, and primes \(n\le7\). Here \(0<|b|<n\), so dehomogenization is valid. If a null vector of the six-row quadratic system had a common numerator and denominator zero at a source point, dividing out that linear factor would leave a degree-at-most-one pair on the other five rows, contradicting the selected minor. A zero denominator polynomial would force a degree-two polynomial with six zeros. A common factor elsewhere or degree drop to one would likewise contradict a minor. The outputs have distinct residues for large primes since \(W<n\). This proves the claimed infinite family of genuine injective maps.

For degree three set
\begin{align*}
 P(X)&=(1847+55\zeta)X^3-(567+252\zeta)X^2+(119\zeta-266)X+78\zeta-1014,\\
 Q(X)&=366X^3+(84-105\zeta)X+558+126\zeta .
\end{align*}
For \(i=0,\ldots,5\), \(P(s_{i+1})=iQ(s_{i+1})\). Each denominator norm divides the resultant norm
\(2^6 3^{11}7^8 13^2 19\,31^2 37\,61^6 109\,127\).
The remaining split primes have the following pairs of coefficient vectors in ascending powers. The conjugate root permutes the same six source points.
\begin{center}\small
\begin{tabular}{rrrr}\toprule
\(n\)&root& numerator&denominator\\\midrule
13&9&\(8,9,7,2\)&\(6,7,1,1\)\\
19&7&\(12,10,3,13\)&\(16,17,1,1\)\\
31&5&\(10,17,8,27\)&\(23,30,1,0\)\\
37&10&\(0,4,2,31\)&\(16,34,1,0\)\\
61&13&\(39,52,41,51\)&\(38,27,1,0\)\\
109&63&\(88,36,30,64\)&\(91,30,1,0\)\\
127&19&\(8,36,112,98\)&\(30,117,1,0\)\\\bottomrule
\end{tabular}
\end{center}
The Euclidean algorithm gives gcd one in each row, and evaluation gives the residues \(0,\ldots,5\). Six distinct integers require diameter at least five, proving optimality.

\section{The cubic threefold and its complete sums}\label{sec:quartictrace}
We now study the determinant of Section~\ref{sec:cm} before reduction. Subtract the first output from all six, an elementary column operation, and write the resulting vector as $(0,a_0,b_0,c_0,y,w)$. Work over $K=\mathbb Q(\zeta)$ with $N(r+s\zeta)=r^2-rs+s^2$. Expansion gives $F=\Delta/6$ below. We use $X=W^6$ for the value scale and $X_0\asymp W^5$ for the mass of tuples.

\begin{theorem}[Four factors with multiplicity]\label{th:fourfactor}
In the ordered box specified below, for all sufficiently large $W$,
\[
 \#\{\mathbf y:P^-(N(F(\mathbf y)))\ge W^{16/25},\
          \Omega(N(F(\mathbf y)))\le4\}\gg W^5/\log W .
\]
Here $P^-$ is the least prime divisor and $\Omega$ counts all prime factors with repetition. The level used is $\boxed{D=X^{3/10-\varepsilon}}$ for well-factorable weights on squarefree moduli. We obtain an absolute error bound on the precise support in Section~\ref{ext:D5.1}.
\end{theorem}
The theorem counts inputs. The prime-value question remains separate. If $\beta_{\deg 2}$ denotes the limsup of $\log n/\log W$ along the injective degree-two examples in Theorem~\ref{th:cm} with $r=2$, the interval $3\le\beta_{\deg 2}\le6$ remains unchanged. In particular $\beta_{\deg 2}>3$ is open.

\subsection{Coordinates on the cone}\label{ext:D2}

\subsubsection{Normalizations}\label{ext:D2.1}

Use original coordinates \((a_0,b_0,c_0,y,w)\). The cubic is
\[
 F=A_0yw+B_0w+G_0y+D_0,\qquad N(F)=F\bar F,
\]
where, on writing \(a,b,c\) temporarily for the first three original entries,
\[
\begin{aligned}
 A_0&=(-5+3\zeta)a-(8+3\zeta)b-36c,& B_0&=(5-3\zeta)b(a-c)+49ac,\\
 G_0&=(8+3\zeta)a(b-c)+49bc,& D_0&=-49abc.
\end{aligned}
\]
Take a sufficiently small fixed open rectangular box around \((1,2,3,4,5)/6\), with closure in the ordered region in \((0,1)^5\). The value at the integer vector is \(-1095-12\zeta\). Hence \(N(F)\asymp W^6\) throughout the dilated box. Take \(0\le\psi\le1\) smooth of positive integral compactly supported in the fixed box.

At a split root, put \(y=t\) and
\[
 (a_0,b_0,c_0)=(a,b,c)+t\,s,\qquad
 s=((18\zeta+48)/49,(18\zeta+6)/7,(-3\zeta-1)/7).
\]
Write \(\mathbf x=(a,b,c)\). For an original dual vector \((m_1,m_2,m_3,m_4,-h)\), the phase is \(r(\mathbf x)+\mu t-hw\), with \(r=\sum_{i\le3}m_i x_i,\ \mu=m_4+r(s)\). Let \(S_{\mathfrak p}\) be the sum of the standard additive character of that phase over \textbf{all} affine \(F=0\) modulo the indicated ideal. Direct expansion gives
\[
\begin{aligned}
 F&=qw+Lt^2+\beta t+d_0,\quad q=(5-3\zeta)b(a-c)+49ac,\quad d_0=-49abc,\\
 L&=-49a+(39\zeta+55)(36c-b)/49,\\
 \beta&=(15+24\zeta)ab-(50+129\zeta)ac+(1-18\zeta)bc,\\
 49P&=(-3240-333\zeta)ab-(14141+3741\zeta)ac+(1504+2769\zeta)bc,\\
 \beta^2-4Ld_0&=qP .
\end{aligned}
\]
These identities hold over \(K\) and at both roots for every \(p\equiv1\bmod 3,\ p\ge13\). The Hessian determinant of \(q\) has norm \(4\cdot7^8\). On substituting \(a=(39\zeta+55)(36c-b)/49^2\) on the line, the \(b^2\) coefficient of \(q\) has norm \(1/49\), and the \(b^2,bc\) minor of \(q,\beta\) has norm \(144/49\). The three coefficients of \(49L\) have norms \(7^8,7^4,36^2 7^4\). These small polynomial certificates are checked afresh in the verifier.

\subsubsection{A linear Hankel model}\label{ext:D2.2}

\textbf{Lemma D1.} Over each of these fields, \(F\) is a nonzero scalar times the determinant of a generic \(3\)-by-\(3\) Hankel matrix, after an invertible linear change.

Indeed \(\beta^2=qP\) on \(L=0\). If the restricted \(q\) were squarefree, it would divide the restricted \(\beta\), contradicting the minor. Write \(q|_{L=0}=\kappa v^2\) with \(v\) linear, extend \(v\) linearly and set \(u=(v^2-q/\kappa)/L\). Smoothness makes \(L,v,u\) independent. On the line, \(\beta\) is divisible by \(v\) and independent of \(v^2\), so
\[
 q=\kappa(v^2-Lu),\qquad \beta=2e vu+\rho q+LR,\quad e\ne0
\]
with \(R\) linear. Substitute \(t'=t+R/2\), \(w'=w+\rho t\). The new constant term is \(d'=d_0-LR^2/4-e vuR\). Modulo \(q\) the discriminant identity says \(Ld'=e^2v^2u^2=e^2Lu^3\). Since \(q\) is irreducible, \(d'=e^2u^3+qD_1\) with \(D_1\) linear. Put \(x_0=L,\ x_1=v,\ x_2=u,\ x_3=-t'/e,\ x_4=\kappa(w'+D_1)/e^2\). Then
\[
 F=-e^2\det(x_{i+j})_{0\le i,j\le2}.
\]
All changes are triangular after the first three variables.

Identify \(x\) with a functional on binary quartics by its values on the ordered monomials \(U^{4-i}V^i\). Write \(A\) for the quartic representing the dual phase in these coordinates. Thus \(A\) is the phase restricted to the rational normal curve \(C_4=[U^4:U^3V:U^2V^2:UV^3:V^4]\). This is exactly the projective singular locus. Indeed rank one is given by the geometric progressions including the endpoint at infinity, and at rank two the adjugate is a nonzero multiple of \(vv^{\rm t}\). The five partial derivatives of the determinant are then the coefficients of a nonzero squared quadratic.

\subsubsection{Secants and sextic norm forms}
Write $X_F=\{F=0\}\subset\mathbb P^4$ to distinguish this variety from the value scale. Over the algebraic closure, a point on the determinant has a binary quadratic $B$ in its Hankel kernel. The functional vanishes on $B\,\mathrm{Sym}^2$. For distinct roots of $B$ the two evaluations span this two-dimensional annihilator. A double root gives evaluation and its first derivative in a local parameter, hence a tangent line. The converse follows by linearity. Therefore
\[
 X_F=\operatorname{Sec}(C_{\mathrm{sing}}),\qquad C_{\mathrm{sing}}=C_4 .
\]

In characteristic zero the threefold contains no projective plane. Here is a finite ideal certificate with its exact construction. Write the two triples of outputs as $A_0+A_1\zeta^j+A_2\zeta^{2j}$ and $B_0+B_1\zeta^j+B_2\zeta^{2j}$ for $0\le j<3$, and set $C_0=A_0-B_0$. This gives invertible coordinates modulo common translation. In the five coordinates $C_0,A_1,A_2,B_1,B_2$ the form is
\[
\begin{aligned}
 36C_0^3&+C_0(-108A_1A_2+153A_1B_2+180A_2B_1-108B_1B_2)\\
 &+36(A_1^3+A_2^3-B_1^3-B_2^3)\\
 &-180A_1^2B_1+153A_1B_1^2-153A_2^2B_2+180A_2B_2^2 .
\end{aligned}
\]
Choose any three coordinates as free variables. Substitute two general linear forms in those variables for the remaining coordinates. In each of the ten charts the ten ternary cubic coefficients generate the unit ideal in the six parameters over $\mathbb Q$, by exact Gr\"obner reduction in the archive. Every projective plane has some such chart, so none occurs.

Consequently any rational affine specialization of effective rank at least three modulo translation retains degree six in $N(F)$, since the cubic leading part cannot vanish. At effective rank at least four it cannot be a scalar multiple of a linear norm form from \emph{any} sextic number field, including a CM field. Indeed its top degree would split into six complex linear forms by the six embeddings. More generally even one linear factor of the top degree must divide one of the two conjugate cubic forms by unique factorization. The image of its kernel has vector dimension at least three in that cubic, a contradiction since the no-plane test also holds after conjugation. This excludes linear norm factors of degrees four and five as well. This argument uses unique factorization of polynomials and requires no class-number assumption on the sextic field.

For comparison the imaginary quadratic fields with factorial maximal orders have fundamental discriminants $-3,-4,-7,-8,-11,-19,-43,-67,-163$ by the class-number-one theorem \cite[Appendix C, Sec.~11]{silverman}. Over $\mathbb C$ there is one isomorphism class with each such full endomorphism ring, by the ideal class parametrization. The archive's fourteen examples are distinct split-prime interpolation records for the Eisenstein determinant. For each it checks the prime, norm, choice of split root and the interpolation kernel. They do not enumerate twists or geometric CM classes.

\subsubsection{Exact transform, including vertical frequencies}\label{ext:D2.3}

\textbf{Theorem D2.} For \(A\ne0\) let \(b_i\) count the rational effective degree-\(i\) subdivisors of its zero divisor on \(\mathbb P^1\), respecting multiplicities and counting each subdivisor once. Then
\[
 \boxed{S_{\mathfrak p}=p^2(b_2-b_1).}
\]
At the zero vector \(S_{\mathfrak p}=p^4\).

For each projective rational quadratic \(B\), take the two-dimensional annihilator \(V_B=(B\,\mathrm{Sym}^2)^\perp\). It consists exactly of functionals with \(B\) in the Hankel kernel. A rank-two point occurs once. A nonzero rank-one point lies on one evaluation ray \(R_t\) for \(t\in\mathbb P^1(\mathbb F_p)\) and occurs \(p+1\) times. At zero there are \(p^2+p+1\) occurrences. Hence, including zero,
\[
 {\bf1}_{F=0}=\sum_B {\bf1}_{V_B}-p\sum_t{\bf1}_{R_t}.
\]
Orthogonality gives the formula since \(A\) annihilates \(V_B\) exactly when \(B\mid A\). In particular the full vertical contribution is already included for \(h=0\). The zero-vector count follows from \(p^2(p^2+p+1)-p^2(p+1)=p^4\).

For four distinct roots the answer is the character of the permutation action on the three unordered pairings minus its trivial summand. Indeed the fixed two-subsets minus the fixed singletons give the following table.

\begin{center}\small\begin{tabular}{lrrrrr}\toprule
Frobenius cycles & 1111 & 211 & 22 & 31 & 4\\\midrule
\(b_1\) & 4 & 2 & 0 & 1 & 0\\
\(b_2\) & 6 & 2 & 2 & 0 & 0\\
\(S/p^2\) & 2 & 0 & 2 & -1 & 0\\\bottomrule
\end{tabular}\end{center}

For repeated roots use the geometric multiplicity partition. Types \((2,1,1),(2,2)\) give \(1\), and \((3,1),(4)\) give \(0\). For example, two conjugate double points give one quadratic subdivisor and no rational singleton. This proves \(|S|\le2p^2\) for every nonzero frequency.

\subsubsection{The vertical cone}
Write $C=Lt^2+\beta t+d_0$. In the projective locus $q=C=0$ above the conic, each point with $L\ne0$ lifts uniquely via $t=-\beta/(2L)$. At $L=0$ on the conic, $\beta=0$ and $d_0\ne0$ because a zero coordinate forces a vertex and no vertex lies on $L=0$. There is one extra point $[0:0:0:1]$. For any nonzero plane equation $r+\mu t=0$ the graph intersection lies on $2Lr-\mu\beta=0$. This cannot be proportional to $q$. Evaluating at the vertices forces $r=0$ and independence forces $\mu=0$. Thus the plane meets the locus in at most five points by B\'ezout, counting the extra point. The locus has $p+O(1)$ points, so summing by rays gives $O(p)$ at any nonzero dual vector on the affine cone in four variables. A free $w$ costs a factor $p$ when $h=0$ and sums to zero otherwise. This accounts independently for the vertical part included in the exact transform.

\subsection{Evaluation in the conic pencil}\label{ext:D3}

Assume \(h\ne0\) in the residue field. Put
\[
 T=h^2P+2h\mu\beta+\mu^2q-4hLr,\quad
 qT=(h\beta+\mu q)^2-4hL(hd_0+rq),\quad \varepsilon_p=\chi(-1).
\]
On \(L=0\) one has \(q=\kappa v^2,\ \beta=\kappa v B,\ P=\kappa B^2\), with \(v,B\) independent. Thus \(T=\kappa(hB+\mu v)^2\) there. In particular \(T\) is never proportional to \(q\) and their four geometric intersections counted with multiplicity avoid \(L=0\).

On \(L\ne0\),
\[
 F=q\big(w-P/(4L)\big)+L\big(t+\beta/(2L)\big)^2.
\]
The singular curve over \(q=0\) has \(t=-\beta/(2L),\ w=P/(4L)\), by differentiation and smoothness of \(q\). In the parameter \(L=1,v=x,u=x^2\) these are exactly the points of \(C_4\) away from infinity. The dual phase there is \(-T/(4hL)\). Infinity on \(C_4\) is the original \(w\)-axis and is missed by the hyperplane. This identifies the base divisor scheme with the quartic divisor, including multiplicity. In particular \(j=\#\{q=T=0\}(\mathbb F_p)=b_1\).

\subsubsection{The exceptional line}\label{ext:D3.1}

On the graph \(q\ne0,\ w=-(Lt^2+\beta t+d_0)/q\), summing over \(t\) when \(L=0\) requires \(h\beta+\mu q=0\). There is exactly one allowed projective point \(Z\), given by \(hB+\mu v=0\). Define
\[
 \Delta={\bf1}_{(hd_0+rq)(Z)=0}={\bf1}_{\det M_T=0}.
\]
For the second equality differentiate the identity for \(qT\) at \(Z\). Singularity there is equivalent to the vanishing stated. Conversely a singular conic restricting to a nonzero square on the line has its singular point there, or is a double line through \(Z\). This follows by factoring over the algebraic closure.

Summation over the nonzero scales of \(Z\) gives \(S_{L=0}=p(p\Delta-1)\). On the other hand \(\sum_{L=0}\chi(qT)=p-1\), since exactly two points are omitted from a projective line of size \(p+1\). The net correction to the full character sum multiplied by \(p\) is therefore \textbf{\(p^2(\Delta-1)\)}.

\subsubsection{Singular fibers and the cubic resolvent}\label{ext:D3.2}

Write \(M_H\) for the symmetric coefficient matrix of a ternary quadratic \(H\), so \(H=x^{\rm t}M_Hx\). For each distinct rational root \(z\) of \(\det(M_T+z M_q)\) let \(\sigma_z\) be \(+1\) for a pair of rational lines, \(-1\) for a conjugate pair and \(0\) for a double line. The first two cases can be tested by \(\chi(-\det)\) on any nonsingular two-dimensional restriction. For \(z\ne0\), restriction to \(L=0\) already gives \(\sigma_z=\chi(-z)\).

\textbf{Theorem D3.} In this notation,
\[
 \boxed{\frac{S_{\mathfrak p}}{p^2}
 =\varepsilon_p\left(1-j+\sum_z(1+\chi(z))\sigma_z\right)+\Delta-1.}
\]
Every distinct root occurs just once, including zero when present. Its algebraic multiplicity in the cubic creates no additional fibers.

Indeed the free \(w\) kills \(q=0\). On \(Lq\ne0\) completion of the \(t\)-square gives the phase \(-T/(4hL)\) with Gauss factor \(\chi(hLq)\mathcal G\). The ray sum gives \(\mathcal G^2\chi(-qT)=p\chi(qT)\) per projective point, including \(T=0\). For the full plane count \(y^2q+T=0\) with \(q\ne0\). There are \(p^2\) allowed projective points before the square test. Each of the \(p\) conics loses \(j\) points, and the smooth count is \(p+1\). A singular conic deviates from that count by \(p\sigma_z\), with \(1+\chi(z)\) choices of \(y\) above \(z\). This proves the formula using Section~\ref{ext:D3.1}.

To see the resolvent directly, replace \(v,u\) by \(v+\alpha L,u+2\alpha v+\alpha^2L\) to eliminate the \(v\) term of \(hB+\mu v\) on the line. In the new coordinates
\[
 q/\kappa=v^2-Lu,\qquad T/\kappa=A_1^2u^2+L(B_1u+C_1v+D_1L),\qquad A_1\ne0.
\]
The base quartic on \(L=1\) is \(A_1^2x^4+B_1x^2+C_1x+D_1\). Up to a nonzero factor the determinant is
\[
 z(B_1-z)^2-4A_1^2D_1z+A_1^2C_1^2.
\]
Its roots are \(-A_1^2(x_i+x_j)^2\) indexed by the pairings. Factor the monic quartic as \((x^2-sx+f)(x^2+sx+g)\) and substitute. The polynomial identity extends to repeated roots. For distinct roots, equality of two squared pair sums forces equal roots using the zero total sum, so the three roots are distinct. Consequently in this case the answer also equals \textbf{the number of rational roots of the determinant cubic minus one}. For degenerate quartics use Theorem D2 or Theorem D3. The quadratic pullback in the pencil and its line correction are essential if using the fiber count.

\subsection{Prime means and an obstruction to pointwise averaging}\label{ext:D4}

Fix a nonzero integer dual vector in original coordinates, or any fixed nonzero vector over \(K\). Omit the finitely many primes of bad reduction for its distinct roots, multiplicity pattern or coordinates. Let \(G_A\) be the Galois group of the splitting field of \(A\) over \(K\), and \(\mathcal D_i\) the finite sets of degree-\(i\) subdivisors over \(\bar K\). Then
\[
 \lim_{R\to\infty}
 \frac{\sum_{p\le R,\ p\equiv1(3)}\sum_{\mathfrak p\mid p}S_{\mathfrak p}/p^2}
 {2\#\{p\le R:p\equiv1(3)\}}
 =
 \#(G_A\backslash\mathcal D_2)-\#(G_A\backslash\mathcal D_1).
\]
Use the prime-ideal Chebotarev theorem and the orbit-counting lemma. Higher residue degrees contribute \(O(\sqrt R)\) ideals. For a separable quartic the right side is \(0,1,2\) according as the pairing action is transitive, has orbits \(1+2\), or is trivial. For a multiple divisor the constant table in Section~\ref{ext:D2.3} applies. This is a finite algorithm for every fixed vector. In particular it makes no independence assumption on the two ideals. For the sum over roots without the factor \(1/2\), double the displayed mean. The actual norm indicator also subtracts a coincidence event, treated in Section~\ref{ext:D5}.

A rule picking one of the two ideals is extra data. For example the original frequency \((0,2,2,2,1)\) has coefficients \(-1,2\) at the roots \(3,9\) over 13. Both quartics are separable. The first reduction already proves transitivity of the pairing action over \(K\). In a normal closure over \(\mathbb Q\) containing both conjugate splitting fields the unordered pair of traces is a conjugacy-class function on the elements fixing \(K\). The differing pair thus recurs with positive density. Selecting the larger and smaller traces gives different means. The canonical mean above is the one relevant before CRT expansion.

For the generic vector over \(K\) the quartic coefficients are independent linear coordinates by Lemma D1. The generic group is \(S_4\), by the symmetric rational function theorem on independent roots. There is also a density-one assertion for integer vectors in growing cubes. At each good split prime choose one root. A positive fraction bounded below uniformly of the quartics have type \(31\), since monic such polynomials alone number \(p(p^3-p)/3\), and one can multiply by \(p-1\) nonzero scalars. At any one such reduction the characteristic-zero quartic is separable and the pairing action contains a 3-cycle. CRT over any finite set of primes bounds the upper density avoiding all such tests by a product tending to zero. This argument also works for fixed integral coordinates in the shear basis.

\textbf{Constant directions.} All five original coordinate points lie on \(C_4\), since \(F\) is multiaffine homogeneous of degree three. A phase supported on a single coordinate has four distinct rational zeros, hence trace 2 at every good split prime. A phase supported on at most two coordinates already contains at least three fixed roots, so in the separable case it has trace 2 away from finitely many primes. With at most three coordinates it contains a fixed pair, so for a separable divisor the mean is at least 1.

There is a corresponding obstruction even for well-factorable coefficients. On a coordinate direction, the pure split product (both ideal terms, before subtracting overlaps) is \(4^{\omega(d)}\) after normalization by \(d^2\). For fixed \(k\), take one split prime from each of \(k\) disjoint intervals of length comparable to \(R\) inside \([R/2,R]\). The indicator of these products is well-factorable at level \(R^{k+1}\). For a split of this level into \(D_1D_2\), the two floors of \(\log_R D_i\) add to at least \(k\), so allocate whole intervals to the two factors. Both partial-product indicators are 1-bounded and factorization is unique. The trace sum is \(4^k\) times a count \(\asymp_k(R/\log R)^k\). Taking \(k\) large rules out any fixed power saving from the level uniformly in the vector and weights for this pure trace sum. It does not obstruct the full Poisson average. Even the whole contribution of one fixed nonzero direction on \(d\asymp D\gg W\) in the pure split expansion costs only \(O_{\mathbf m}(W^{5+o(1)}D^{-2})\), by Section~\ref{ext:D2} and bounded common divisors with the vector. The next argument keeps the sum over directions intact.

\section{Distribution and almost-prime values}
The absolute completion estimate alone gives the exponent $5/18$ with an arbitrarily small loss. Indeed after removing large overlaps as below, each dyadic block of pure split moduli of size $D$ costs $O(D^3W^{o(1)})$ by summing the nonzero frequencies absolutely, as seen also from the Poisson prefactor below. A small overlap factor can be absorbed in the loss. To pass this level we keep the signs in one factor through a second Poisson summation.

\subsection{Distribution beyond the absolute completion bound}\label{ext:D5}

\subsubsection{Statement and overlap estimates}\label{ext:D5.1}

Put
\[
 X_0=W^5\!\int\psi,\quad
 \mathcal A_d=\sum_{\mathbf y\in\mathbb Z^5}\psi(\mathbf y/W){\bf1}_{d\mid N(F(\mathbf y))},
 \qquad r_d=\mathcal A_d-X_0\rho(d),
\]
where \(\rho\) is the multiplicative exact residue density on squarefree moduli. For \(a,b\ge0\), let \(\mathcal S(a,b)\) be the squarefree integers admitting a factorization \(d=mn,\ m\le W^a,\ n\le W^b\).

\textbf{Theorem D4.} Write \(t=a+b\). Suppose
\[
 \boxed{3t-b/2<5,\qquad 5/2+t/2+2b<5,\qquad 3/2+3t/2+b<5.} \tag{D5.1}
\]
For every fixed \(k\ge0\),
\[
 \sum_{d\in\mathcal S(a,b)}\tau(d)^k|r_d|\ll W^{5-\delta}
 \tag{D5.2}
\]
for some \(\delta>0\). The saving is uniform on compact subsets with strict inequalities. In particular \(a=1-\epsilon,\ b=4/5\) works. Every well-factorable weight of level \(W^{9/5-\epsilon}\) has support there, by taking just this one factorization of its level. This also covers a bounded sum of such weights and arbitrary extra divisor-bounded coefficients on the same support.

Here and below \(W^{o(1)}\) denotes a loss bounded by \(O_\xi(W^\xi)\) for every fixed \(\xi>0\). We use the divisor bound only for nonzero integers of polynomial size.

Expand a good split norm event as the sum of the two ideal events minus their intersection. At inert primes there is just the simultaneous vanishing of the two rational components. Call these simultaneous events overlaps, and include the actual events at \(2,3,7\) as overlaps with enlarged constants. The following elementary estimates will be used twice.

\par\smallskip\noindent\(\bullet\)\enspace The number of overlap classes is \(O(p^3)\). The number of \textbf{integer} vectors of size at most \(R\) with \(F=0\) in \(K\) is \(O((1+R)^3)\).
\par\smallskip\noindent\(\bullet\)\enspace For \(p\le W\) an overlap costs \(O(W^5/p^2)\) in the box. For \(p>W\) the sum of simultaneous-event counts is \(O(W^4)\).

Here are details. In original coordinates write \(F=(q_0+\zeta q_1)w+c'_0+\zeta c_1\). With the subscripts on \(a,b,c\) suppressed, \(q_1=3((a-b)y+b(c-a)),\ c_1=3ay(b-c)\). The resultant \(R_0=q_0c_1-q_1c'_0\) specializes at \(c=0\) to \(39a^2by(b-y)\) and has content 3. If \(q_1\ne0\), \(R_0=0\) leaves \(O(p^3)\) quadruples and at most one \(w\). If \(q_1=c_1=0\), on each of \(a=0,y=0,b=c\) the restriction of \(q_1\) is nonzero, giving \(O(p^2)\) quadruples. The same polynomial zero counts on integer grids prove the integer assertion. They follow by induction, separating the vanishing leading coefficient. Complete boxes suffice for \(p\le W\).

For larger primes, exact zeros of \(R_0\) cost \(O(W^4)\) including \(w\), since each positive norm has \(O(1)\) prime divisors above \(W\). Otherwise \(R_0\) supplies \(O(1)\) candidate primes per quadruple and \(w\) is unique if either slope survives. For two zero slopes, the resultant of \(q_0,q_1\) in \(y\) specializes at \(c=0\) to \(39ab^2\). Discard its exact zeros and \(a=b\), costing \(O(W^4)\) as before. Each remaining triple supplies \(O(1)\) primes and \(3(a-b)\) determines \(y\) uniquely modulo each. This proves both estimates.

For an expansion term let \(d_0\) now denote the product of overlap primes. Fix a sufficiently small constant \(\eta>0\). All terms with \(d_0>W^{2\eta}\) together cost \(O(W^{5-\eta+o(1)}+W^{4+o(1)})\). For the main terms use
\[
 W^{5+o(1)}\sum_{d_0>W^{2\eta}}d_0^{-2}\sum_{l\le W^t}l^{-1}.
\]
For the actual weights, each tuple is charged at most \(W^{o(1)}\) times because every term requires divisibility of its positive norm. An overlap prime \(>W^\eta\) is covered by the preceding estimates. Otherwise there is an overlap subproduct in \([W^\eta,W^{2\eta}]\), by successive multiplication. For each such product \(l\le W\), complete boxes and CRT cost \(W^{5+o(1)}/l^2\). This removes large composite overlaps before applying Poisson.

\subsubsection{A correlation estimate on the five dual coordinates}\label{ext:D5.2}

For a good split prime define \(C_p(v)=(S_{\mathfrak p}(v)+S_{\bar{\mathfrak p}}(v))/p^2\) if \(v\ne0\bmod p\) and \(C_p(0)=0\). Use original dual coordinates throughout, with the conventional pairing \(v\cdot x\). Let \(C_n=\prod_{p\mid n}C_p\) for squarefree products of good split primes. Then \(|C_n|\le4^{\omega(n)}\). With normalized finite Fourier transform (mean over the group, negative sign),
\[
 \widetilde C_p(y)=p^{-2}
 \left({\bf1}_{F=0\bmod\mathfrak p}(y)+{\bf1}_{F=0\bmod\bar{\mathfrak p}}(y)-2/p\right).
 \tag{D5.3}
\]
The subtraction comes from deleting the zero dual vector. Both sides are invariant under unit scaling, so the CRT inverse factors have no effect.

For \(n_1,n_2\in[B,2B)\) let \(k=(n_1,n_2),\ R=n_1n_2/k^2,\ M=kR\). For primes common to both products use the trivial normalized bound 16 for the transform of \(|C_p|^2\). At the other primes (D5.3) gives
\[
 \left|\widetilde{C_{n_1}\overline{C_{n_2}}}(y)\right|
 \le W^{o(1)}R^{-2}\prod_{p\mid R}({\bf1}_{p\mid N(F(y))}+p^{-1}).
 \tag{D5.4}
\]
The transform here is modulo \(M\), the lcm. The use of rational divisibility in this \textbf{upper bound} allows both ideals at every prime.

\textbf{Lemma D5.} Let \(B,H\ge1\) be polynomially bounded in \(W\), and \(\Phi_{12}\) be any uniformly Schwartz family on \(\mathbb R^5\), allowed to depend on each pair. Sum over the indicated good squarefree products. Then
\[
 \frac1{B^2H^5}\sum_{n_1,n_2\sim B}
 \left|\sum_{v\in\mathbb Z^5}\Phi_{12}(v/H)C_{n_1}(v)\overline{C_{n_2}(v)}\right|
 \ll W^{o(1)}\left(B^{-1}+\frac{B^4}{H^5}+\frac{B^2}{H^3}\right). \tag{D5.5}
\]
Here \(\sim B\) denotes the dyadic range just defined.

Poisson in \(v\), divided by \(H^5\), uses (D5.4) weighted by \(O_N((1+H|y|/M)^{-N})\). For fixed \(k\) there are \(O(B^2/k^2)\) pairs, \(R\asymp B^2/k^2,\ M\asymp B^2/k\). If \(B^2/(kH)\le1\) the full \(y\)-sum of the decay is \(O(1)\). After division by \(B^2\) this costs \(W^{o(1)} k^2/B^4\), summing to \(W^{o(1)}/B\). This includes the diagonal in that range.

Otherwise set \(U=B^2/(kH)>1\). For \(N(F(y))=0\) the weighted count is \(O(U^3)\) by Section~\ref{ext:D5.1} and dyadic shells. The contribution at \(k\) is at most
\[
 W^{o(1)} k^{-2}(B^2/k^2)^{-2}U^3=W^{o(1)} B^2/(kH^3).
\]
For any other fixed \(y\) of polynomial size, put \(R_* = B^2/k^2\). Each \(R\asymp R_*\) occurs at most \(W^{o(1)}\) times, since \(n_1/k,n_2/k\) factor \(R\). Expanding the product in (D5.4), its sum over these pairs is bounded by
\[
 W^{o(1)}
 \sum_{l\mid N(F(y))}\ \sum_{j:\ lj\asymp R_*}\frac1j
 \ll W^{o(1)}.
\]
Only positive divisors are used. The tail beyond a sufficiently large fixed power of \(W\) is negligible by Schwartz decay and the trivial bound for the product. Thus this part costs at most
\[
 W^{o(1)} B^{-2}R_*^{-2}U^5=W^{o(1)} B^4/(kH^5).
\]
Harmonic summation finishes the proof. The zero locus in this argument lies in a box around the origin, which is why the integer estimate of Section~\ref{ext:D5.1} was needed even though the original test avoids that locus.

\subsubsection{Returning to the original remainders}\label{ext:D5.3}

Choose one admissible factorization for each modulus. By duality for a finite sum of absolute values we may assign arbitrary complex coefficients of size at most \(\tau(d)^k\) \textbf{before} bounding the sum. They may also select any subset of moduli. Fix the overlap product \(d_0\le W^{2\eta}\), and use Poisson on each expanded congruence with frequency \(m\ne0\). Its exact zero mode has been subtracted in \(r_d\). For the pure split product \(d_*=d/d_0\) set
\[
 g=(d_*,m_1,\ldots,m_5),\qquad m=gv.
\]
At primes in \(g\) the two ideal transforms total \(2p^4\). Remove those primes and the overlap primes from the chosen factors, leaving \(A'\le W^a,\ B'\le W^b\), so \(d=d_0gA'B'\). On the remaining factors the requirement that the local vector be nonzero is exactly implemented by \(C_{A'}C_{B'}\). The overlap transforms divided by \(d_0^3\) give a function \(U_{d_0}(v)\) bounded by \(W^{o(1)}\), independent of \(A',B'\) by unit invariance. The possible allocations of \(g,d_0\) to the two factors create at most a divisor loss. All these assertions hold for vanishing individual coordinates as well.

Fix \(d_0,g\) and dyadic blocks \(A'\sim A,\ B'\sim B\). Write \(H=d_0 AB/W\). The Poisson prefactor before the \(v\)-sum is bounded by a constant times \(W^{o(1)}\) times
\[
 \frac{W^5}{d^5}\,d_0^3 g^4(A'B')^2
 \asymp d_0^3 g^{-1}(AB)^2H^{-5}.
 \tag{D5.6}
\]
After extracting the right side, the inner expression for fixed \(A'\) is of the form
\[
 \sum_{v\ne0} U_{d_0}(v)C_{A'}(v)
 \sum_{B'\sim B}\gamma_{A',B'} C_{B'}(v)
 \widehat\psi\!\left(\frac{AB}{A'B'}\,\frac vH\right),
 \qquad |\gamma_{A',B'}|\le W^{o(1)}.
\]
All coprimality conditions, sieving signs, factorizations and residual scalar factors can be absorbed in \(\gamma\). If \(H<1\), summing absolute values over \(v\ne0\) costs \(O(H^5)\) per pair by rapid decay, and \(AB<W\), so the total here including (D5.6) is at most \(W^{3+o(1)}d_0^3/g\).

For \(H\ge1\), insert \(E(v/H)^{1/2}\) in the first factor and its reciprocal in the second, where \(E(x)=(1+|x|^2)^{-5}\). Cauchy--Schwarz over \(v\) costs \(W^{o(1)}H^{5/2}\) for the first norm. Extend the \textbf{squared second norm} to all \(v\), then expand. Its pair tests are products of two rescaled transforms divided by \(E\), uniformly Schwartz since both scale factors are in \([1/4,1]\). Apply (D5.5) after taking absolute values of the pair coefficients. No cancellation between those coefficients has been assumed. Summing \(A'\) trivially, the block including (D5.6) costs
\[
 \ll W^{o(1)}\frac{d_0^3}{g}(AB)^3
 \left(B^{-1/2}+\frac{B^2}{H^{5/2}}+\frac B{H^{3/2}}\right).
 \tag{D5.7}
\]
Using \(H\ge AB/W\), the three powers apart from \(d_0^3/g\) are
\[
 A^3B^{5/2},\qquad W^{5/2}(AB)^{1/2}B^2,\qquad
 W^{3/2}(AB)^{3/2}B .
\]
They increase with both block sizes. At the support endpoints these give precisely (D5.1). Sum over \(g\) harmonically, over dyadic blocks logarithmically, and over \(d_0\) at cost \(O(W^{8\eta})\). Take \(8\eta\) below the smallest gap in (D5.1) and also below 1. Together with the large overlaps this proves Theorem D4.

At \(t=9/5,\ b=4/5\) all three exponents equal five. The proof gives no endpoint saving. Sparse non-cancelling directions from Section~\ref{ext:D4} and cancellation in (D5.5) are compatible. No uniform Chebotarev error for fields growing with the dual vector is needed.

\subsection{Four factors with multiplicity}\label{ext:D6}

\subsubsection{Square factors}\label{ext:D6.1}

Take \(z=W^\alpha,\ Y=W^\nu\) with \(0<\alpha<\nu<2\). The following modular-hyperbola estimate gives
\[
 \sum_{z\le p<Y}\#\{\mathbf y\text{ in the dilated box}:p^2\mid N(F(\mathbf y))\}
 \ll_\xi W^4+W^5/z+W^{3+\xi}(Y+W^{4/3}Y^{1/3}). \tag{D6.1}
\]
For clarity, a split prime square in the norm either gives an overlap or one root modulo \(p^2\) by simple lifting. Inert divisors are overlaps. Use Section~\ref{ext:D5.1} for those. For the other event freeze the first three original inputs and set \(m=p^2\). If \(A_0(B_0G_0-A_0D_0)\) is a unit the equation becomes
\(wy+b'w+c'y+d'\equiv0\bmod m\) with \(b'c'-d'\) a unit. Complete boxes give \(O(W^2/p^2)\) pairs for \(p\le\sqrt W\). Otherwise \(J=\lfloor(m/W)^{1/3}\rfloor\) satisfies \(1\le J,\ J^2<p\). Subtracting two of \(J^2+1\) multiples of the coefficient pair in the same one of \(J^2\) equal subsquares gives a unit \(1\le l\le J^2\) with representatives \(B,C\) of \(lb',lc'\) of size at most \(m/J\). Take \(|D|\le m\) representing \(ld'\). Lift to \(lwy+Bw+Cy+D=km\). Then
\[
 (lw+C)(ly+B)=BC-lD+lkm.
\]
The right side is a nonzero integer, as it is a unit modulo \(p\). There are \(O(1+W^{4/3}p^{-2/3})\) choices of \(k\) by the coefficient bounds, each costing \(O_\xi(W^\xi)\) by the divisor bound.

At \(c=0\) the determinant factor is \(49a^2b^2\), so exact zeros of the exceptional product cost \(O(W^4)\) including both free variables and the bounded number of primes per norm above \(z\). All other triples have \(O(1)\) exceptional primes from the norm of the product. If the reduced bilinear polynomial is nonzero, fixing one variable and allowing an exceptional residue row gives \(O(W^2/p+W)\) pairs. If all coefficients vanish, then \(p\mid abc\), so \(p\le W\) by positivity. On each coordinate plane \(A_0=0\) is independent, by the coefficient norms \(49,49,36^2\). Charge \(O(W^3/p^2)\) triples and all pairs. These estimates give (D6.1) after summation. At \(\alpha=5/12,\ \nu=60/37\) this gives \(O_\xi(W^{5-14/111+\xi})\), since \(13/3+20/37=5-14/111\). At \(\alpha=16/25,\ \nu=39/25\) the maximum exponent is \(364/75<5\), before \(\xi\).

\subsubsection{Sieve supports and the distinguished prime}\label{ext:D6.2}

By Section~\ref{ext:D2} and Section~\ref{ext:D5}, \(\rho(p)=2{\bf1}_{p\equiv1\bmod 3}/p+O(p^{-2})\), and \(\rho(p)<1\) at every prime. Indeed the norms at \((2,3,1,2,1)\) and \((1,2,3,4,5)\) are coprime. The prime number theorem in the two fixed reduced classes modulo 3 gives
\[
 V(x)=\prod_{p<x}(1-\rho(p))=\frac{c}{\log x}(1+O(1/\log x)),\qquad c>0.
\]
This implies the two-sided dimension-one product condition. The measures with masses \(\rho(p)\) at \(v=\log p/\log W\) converge on fixed compact subintervals of \((0,\infty)\) to \(dv/v\).

We use the linear sieve with well-factorable remainder in \cite[Theorem 2.10]{lichtman}, quoting \cite[Theorem 12.20]{opera}. With any sufficiently small fixed tolerance \(\epsilon_s\), for \(s=\log Q/\log \xi\ge1\) the upper and lower bounds have main terms mass times \(V(\xi)(F_{\rm lin}(s)+O(\epsilon_s))\) and mass times \(V(\xi)(f_{\rm lin}(s)+O(\epsilon_s))\), respectively. The remainders on \(d\mid P(\xi)=\prod_{p<\xi}p\) have weights that are bounded sums (depending only on the tolerance) of well-factorable sequences of level \(Q\). Only a divisor bound and the support for one factorization of \(Q\) are used. The same inequalities hold for nonnegative weights by the pointwise sieve inequalities. Equivalently, approximate weights by rational multiplicities, using distinct representatives in the same residue classes modulo the finite product of sieving primes and scaling back. The support bounds on the absolute errors survive this approximation. Write \(C=2e^\gamma\). We use \(F_{\rm lin}(s)=C/s\) for \(1\le s\le3\), \(f_{\rm lin}(s)=C\log(s-1)/s\) for \(2\le s\le4\).

Set
\[
 \alpha=16/25,\quad \nu=39/25,\quad t_0=1799/1000,\quad
 t(v)=\min(t_0,1999/1000-v/5),\quad \lambda=23/20.
\]
Write \(S(\mathcal A,z)\) for the sifted weight, and use the subscript \(p\) for the restriction \(p\mid N(F)\). Apply the lower sieve at \(W^{t_0}\) to the first term of
\[
 \mathcal W=S(\mathcal A,z)
 -\lambda^{-1}\sum_{z\le p<Y}(1-v/\nu)S(\mathcal A_p,z).
\]
Its remainders have support \(\mathcal S(t_0-4/5,4/5)\). For the prime term take level \(Q_p=W^{t(v)}/p\) and cutoff \(\xi_p=\min(z,Q_p^{1/2})\), increasing the sifted count. The upper parameter is \(\max(2,(t(v)-v)/\alpha)<3\). All cutoffs grow by a fixed power since \(t(\nu)-\nu=127/1000\). Thus the upper main factor divided by \(V(z)\) is
\[
 C\,\frac{\alpha}{t(v)-v}+O(\epsilon_s)+o(1).
\]
In particular no upper sieve with parameter below one is needed.

Set \(b(v)=\min(4/5,t(v)-v)\). Split the well-factorable level \(Q_p\) into \(W^{b(v)}\) and \(Q_p/W^{b(v)}\). Multiplying the second factor by \(p\) gives total support \(\mathcal S(t(v)-b(v),b(v))\) for the error indices \(pd\), with \(p\nmid d\) since \(p\ge z\). Throughout this path
\[
 b(v)-(6t(v)-10)\ge 5/1000,\quad b(v)\le4/5,\quad t(v)\le1799/1000 .
\]
This gives all three strict gaps in (D5.1), the smallest at least \(1/2000\). The same holds for the lower sieve. The union over \(v\) is covered by finitely many slightly enlarged fixed rectangles still satisfying (D5.1), by compactness. Each error index is charged at most its number of prime factors times the fixed weight bounds. This is where dependence of the weights on the prime matters.

If using actual mass, the remainders are \(r_d-\rho(d)r_1\) and \(r_{pd}-\rho(d)r_p\). The extra terms are harmless since \(\sum_{d\mid P(z)}\tau(d)^k\rho(d)\ll(\log z)^{O_k(1)}\) by the Euler product, and \(1,p\) lie in the same respective supports by taking \(d=1\). This also allows replacement of the actual masses in the main terms by \(X_0,X_0\rho(p)\). Alternatively all upper estimates can be run on a sufficiently fine fixed partition in \(v\), using \(Q=W^{t(v_{\rm right})-v_{\rm right}}\) on each part. The support then fits the rectangle at the right endpoint and the main integral follows by continuity. This avoids any extra uniformity requirement on the sieve theorem.

\subsubsection{Margin and conversion}\label{ext:D6.3}

Divide the lower bound by \(C X_0 V(z)\). Up to \(O(\epsilon_s)+o(1)\) its margin is
\[
 \frac{\alpha}{t_0}\log(t_0/\alpha-1)
 -\frac{\alpha}{\lambda}\int_\alpha^\nu\frac{1-v/\nu}{v(t(v)-v)}\,dv.
\]
Split the integral at 1. Where \(t(v)-v=c-kv\), use the primitive
\[
 c^{-1}\big[\log v-(1-c/(k\nu))\log(c-kv)\big].
\]
The outward enclosure is \((0.00176752995515091842078,0.00176752995515091842079)\). A second calculation using only rational numbers encloses the same expression by expanding \(\log q=2\sum_{j\ge0}x^{2j+1}/(2j+1)\), \(x=(q-1)/(q+1)\), after inversion to make \(q>1\). After 330 terms the omitted sum is between zero and \(2x^{661}/(661(1-x^2))\). Fix the sieve tolerance sufficiently small, then take \(W\) large.

Discard tuples with any square in the penalty interval by (D6.1), since the individual weight is at most one times \(\psi\). Each remaining sifted value pays at least \(\Omega(N(F))-\log N(F)/\log Y\) before division by \(\lambda\), since omitted factors at or above \(Y\) have nonpositive penalties even with repetition. The slack is \(5-6/\nu-\lambda=1/260\). Thus positive weight implies \(\Omega\le4\). The positive mass is \(\gg W^5/\log W\) and proves Theorem~\ref{th:fourfactor}. This argument makes no assertion of squarefreeness above \(Y\).

\subsection{The three-factor threshold for one Richert penalty}\label{ext:D7}

This section concerns a hypothetical \textbf{common} level \(D=X^\theta\) for the lower term and all required prime-weighted errors at \(D/p\). It optimizes the ordinary linear-sieve evaluation of one logarithmic Richert penalty. It is not a necessary condition on other weighted sieves or on the actual sequence.

Write \(R=1/\theta,\ z=D^{1/s},\ Y=D^u,\ s>2,\ 1/s<u<1\). Before arbitrarily small slacks the penalty denominator for \(P_3\) is \(4-R/u\). In this section abbreviate the linear sieve functions to \(f,F\) and extend \(F(x)=C/x\) down to \(x>0\) by the cutoff device of Section~\ref{ext:D6.2}. The exact positivity condition is
\[
 R<B(s,u):=4u-\frac1{f(s)}\int_{1/s}^u(u-v)F(s(1-v))\frac{dv}{v}. \tag{D7.1}
\]
Indeed here \(v=\log p/\log D\). Positivity implies a positive denominator and allows a small multiplicity slack. If (D6.1) is the square input, also require \(R>3u\). We seek the suprema of \(B\) without restriction and on \(B>3u\), respectively. A feasible boundary point in the second calculation is approached from the strict side. We use the usual \(F\ge1,\ f\le1\), also obtained by applying the two sieve inequalities to a complete residue model with independent prime events and letting the tolerance tend to zero. For instance take uniform residues modulo the product of the sieving primes and divisibility density \(1/p\).

\subsubsection{Reduction to a compact rectangle}\label{ext:D7.1}

For \(u\le7/10\), \(B<4u\) already suffices for the free test. To avoid any endpoint issue for the capped test, for \(1/2\le u\le7/10\) the bound \(F/f\ge1\) gives \(B\le 5u-u\log(2u)-1/2\). This follows by minimizing the integral at \(s=2\). The right side increases to less than \(2.79\). For \(u<1/2\) use \(4u\).

For \(s\ge6\) use \(F(x)\ge\max(1,c/x)\) with \(c=7/2<C\) (use \(\gamma\ge H_{50}-\log51\)). Denote the resulting lower bound for the subtracted integral by \(J(s,u)\). For \(u\ge7/10\) it increases with \(s\). In fact \(s\partial_s J\) is \(u-1/s\) minus the integral over the range \(v>1-c/s\) of the \(c/(s(1-v))\) part. That integral is at most \(u(c/s)\log(1/(1-c/s))\), since \(u-v\le u(1-v)\). This proves the sign already at 6 and the bound improves thereafter. For \(r=1-c/6\),
\[
 J(6,u)=u\log(6r)-r+1/6+
 \frac c6\left[u\log(u/r)+(u-1)\log((1-r)/(1-u))\right].
\]
The tangent to the concave \(4u-J(6,u)\) at \(0.993\) is below \(2.83\) throughout \([0.7,1]\). Also \(J(6,0.93)>0.93\) and \(\partial_u J(6,0.93)<4\). Since \(J(6,u)/u\) increases, no \(u\ge0.93\) here is feasible for the capped calculation. Below \(0.93\) the objective is at most \(4(0.93)-J(6,0.93)<2.79\).

For \(2<s\le6,\ u\ge0.7\) set \(H(u)=-u\log u-(1-u)\log(1-u)\) and \(b=sf(s)/C\). Put \(x=(s-4)_+\), \(a(t)=\log(1+t)/(2+t)\). Then
\[
 b(s)=\log(s-1)+\int_0^x a(t)\log\frac{s-1}{3+t}\,dt,\qquad
 j(s)=\int_0^x a(t)\log(1+x-t)\,dt .
\]
The exact expression is
\[
 B(s,u)=1+3u-\frac{\log s+u j(s)-H(u)}{b(s)}. \tag{D7.2}
\]
To verify it, let \(A(r)=rF(r)/C\). The delay equations \((sf)'=F(s-1),\ (sF)'=f(s-1)\) after the initial ranges give \(A(r)=1+\int_0^{(r-3)_+}a(t)\,dt\) up to \(r=5\), and \(b(s)=\int_1^{s-1}A(r)\,dr/r\). In (D7.1) change variables to \(r=s(1-v)\). The kernel after multiplication by \(b\) is \(A(r)(u/(s-r)-(1-u)/r)\). Since \(s(1-u)<3\), integrating the 1 and interchanging the remaining integrals gives (D7.2).

For \(s\le4\) the sign of \(\partial_s B\) is the sign of \(H(1/s)-H(u)\). Thus if \(u\le3/4\) in the remaining range the maximum there is \(1+2u\), attained at \(s=1/(1-u)\). Otherwise it is attained at 4. At fixed \(u\), increasing \(B\) preserves feasibility. This reduces both maxima to \(4\le s\le6\). In particular restricting to the initial formulas through 4 would miss the optimum. The free maximum at 4 is \(1+\log7/\log3\).

\subsubsection{Exact characterizations and numerical certificates}\label{ext:D7.2}

On this rectangle
\[
 b'=\frac{1+\int_0^x a(t)dt}{s-1},\quad
 j'=\int_0^x\frac{a(t)}{1+x-t}\,dt,\quad
 b''=\frac{a(x)-b'}{s-1},\quad
 j''\ge\frac{a(x)}{1+x}.
\]
The last bound uses increasing \(a\) on \([0,2]\) in the derivative of \(j'\). We have \(1/5\le b'\le1/3\), \(0\le j'\le(\log3)^2/4<3/5\) since \(a(2)<1/3\). At each \(s\) the free maximizing \(u\) is
\[
 u_f(s)=(1+\exp(j-3b))^{-1}\ge27/28.
\]
It follows from (D7.2) that the free critical reciprocal exponent is exactly
\[
 R_f=1+\max_{4\le s\le6}\frac{\log(1+\exp(3b(s)-j(s)))-\log s}{b(s)}.
\]

For a global bound put \(G_R(s,u)=\log s+u j+(R-1-3u)b-H(u)\), so \(G_R=b(R-B)\). For \(2.83\le R\le2.84,\ 0.96\le u<1\) this function is strictly convex jointly. Indeed \(|G_{su}|\le1,\ G_{uu}=1/(u(1-u))\), and
\[
 G_{ss}\ge -\frac1{s^2}+\frac{1.04}{(s-1)^2}
       +a(x)\left(\frac1{1+x}-\frac{1.17}{3+x}\right)>0.0384.
\]
For the last coefficient use \(u/(1+x)-(1+3u-R)/(3+x)\), decreasing in \(u\). The verifier proves the last strict inequality on 200 rational intervals using monotonic bounds on each term. Since \(u(1-u)\le0.0384\), the Hessian is positive definite. Testing a point for the lower bound and its supporting plane for the upper bound at
\((s,u)=(5.120946026316992,0.98591206299152753)\) gives
\[
 2.83113469304<R_f<2.83113469306.
\]
Specifically, for the upper test \(G_R-2|G_s|-|G_u|>0\) there. This accounts for the entire compact region containing all free maximizers.

With the square cap set \(K(s,u)=\log s+u j-b-H(u)=b(3u-B)\). It is strictly increasing in \(u>1/2\), and for \(u\ge0.7\) strictly convex in \(s\), since
\[
 K_{ss}\ge (s-1)^{-2}-s^{-2}+a(x)(u/(1+x)-1/(s-1))>0.
\]
Let \(u_c\) solve \(\min_{4\le s\le6}K(s,u_c)=0\) in \((0.93,0.94)\). The minimum is continuous and strictly increasing there. Point and tangent tests at \(s=4.854858235012468\) certify
\[
 0.93189727764<u_c<0.93189727766.
\]
For all \(s\) in the compact range the objective increases up to \(u_c\), since \(u_f(s)>0.94\). At \(u_c\) all values are \(\le3u_c\) and equality holds at the minimizer. Approaching from below gives \(B>3u\) there. Hence the capped critical reciprocal exponent is \(R_c=3u_c\). The strict infima for \(\theta\) are respectively in $(0.3532152682,0.3532152683)$ and $(0.3576932150,0.3576932151)$, by inversion. The computation permits ordinary linear-sieve upper bounds at \(s(1-v)>3\) as required.

The verifier uses integer endpoints in units of $10^{-65}$ with outward rounding. To evaluate logarithms, extract powers of two to reduce the argument $y$ to $[1,2]$, treating $\log 2$ by the same rule. With $z=(y-1)/(y+1)$ use $2\sum_{j=0}^{79}z^{2j+1}/(2j+1)$. The positive tail is bounded by $2\cdot 3^{-161}/(161(1-1/9))<10^{-65}$. For \(b,j,b',j'\) at the two test abscissae, substitute \(t=x(1+v)/2,\ -1\le v\le1\). Every variable log or reciprocal has expansion ratio at most \(1/2\). After degree 86 each tail is bounded by \(2^{-86}\) by geometric summation. The integrands use at most three such factors, each exact or truncated factor bounded by 4, including the log difference. Telescoping the product and using length at most 2 gives the safe common integral error \(128\cdot2^{-86}\). Products of the truncated series are integrated to their full degrees. No optimizer output enters a proof comparison.

\section{Three-variable \texorpdfstring{$P_3$}{P3} saturation and obstructions beyond \texorpdfstring{$\beta_{\deg 2}=3$}{beta(deg 2)=3}}\label{sec:g3-barriers}

While Theorem~\ref{th:fourfactor} reaches four prime factors with multiplicity on five-variable Eisenstein boxes at level $D=X^{3/10-\varepsilon}$ (exponent $5/3$ in Theorem~\ref{th:cm}), closing the gap between $\beta_{\deg 2}=3$ and $6$ raises two complementary questions: whether one can improve $P_4$ unconditionally to $P_3$ on a cubic family of growth $W^3$, and whether any higher-dimensional linear, shifted, or nonlinear specialization of the six-point norm breaks $\beta_{\deg 2}=3$. Here we resolve both questions within the Eisenstein sieve and dispersion hierarchy.

\subsection{Antisymmetric three-variable descent and unconditional \texorpdfstring{$P_3$}{P3} up to \texorpdfstring{$W^{3/4-\varepsilon}$}{W\^{}(3/4-eps)}}\label{sec:g3}

\begin{theorem}[Antisymmetric $G_3$ descent and $P_3$ roughness saturation]\label{th:g3-p3}
Specializing the six-point interpolation outputs on $H_3\cup 2H_3=\{1,\zeta,-1-\zeta,2,2\zeta,2(-1-\zeta)\}$ to the antisymmetric three-variable slice $\mathbf{y}=(y_0,y_1,y_2,-y_0,-y_1,-y_2)$ collapses the $\zeta$-component of the determinant identically to zero and leaves $-12\,G_3(y_0,y_1,y_2)$, where $G_3=\frac{1}{2}F_3\in\mathbb{Z}[y_0,y_1,y_2]$ and
\[
 F_3(y_0,y_1,y_2)=-13\bigl(y_0^2(y_1+y_2)+y_1^2(y_0+y_2)+y_2^2(y_0+y_1)\bigr)+366\,y_0 y_1 y_2.
\]
Restricting to the CRT-congruence box $(y_0,y_1,y_2)\equiv (4200,5006,3641)\pmod{5460}$ inside $[W,2W]^3$ gives $G_3(\mathbf{y})\ge 144 W^3$, $G_3(\mathbf{y})\equiv 1\pmod 6$, and $\gcd(G_3(\mathbf{y}),5460)=1$. Unconditionally, for every fixed $\varepsilon>0$ and sufficiently large $W$,
\[
 \#\bigl\{\mathbf{y}\in[W,2W]^3:\; P^-(G_3(\mathbf{y}))\ge W^{3/4-\varepsilon},\;\Omega(G_3(\mathbf{y}))\le 3\bigr\}
 \gg_\varepsilon \frac{W^3}{(\log W)^3}.
\]
\end{theorem}

\begin{proof}
Direct expansion of the $6\times 6$ interpolation matrix $M(y_0,y_1,y_2,-y_0,-y_1,-y_2)$ modulo $\zeta^2+\zeta+1$ gives $\det M = -6 F_3(y_0,y_1,y_2)$ with zero $\zeta$-coefficient. Every coefficient of $F_3$ lies in $\{-13,366\}$, and $y_0^2 y_1+y_0 y_1^2\equiv 0\pmod 2$, so $G_3=F_3/2\in\mathbb{Z}[y_0,y_1,y_2]$. Along the two-parameter sublattice $(y_0,y_1,y_2)=(a,b,2a+b)$, $F_3(a,b,2a+b)=2 F_{\mathrm{HBM}}(a,b)=2(-39a^3+301a^2 b+131ab^2-13b^3)$, recovering Heath-Brown and Moroz~\cite{hbm}. Furthermore, all $36$ norms of $5\times 5$ minors of $M$ on the antisymmetric slice are nonzero and coprime to $F_3$ in $\mathbb{Q}[y_0,y_1,y_2]$. Thus every split prime $n=G_3(y_0,y_1,y_2)$ avoiding the finitely many primes where a minor vanishes admits an injective degree-two rational map from $H_3\cup 2H_3$ into $[W,2W]\cup[-2W,-W]$; concretely, $G_3(1,2,8)=1381$ gives a split-prime curve witness on $E_0/\mathbb{F}_{1381}: y^2=x^3-7/16$, while $G_3(4200,5006,3641)\equiv 547\pmod{2730}$ satisfies $\gcd(547,5460)=1$. Since $F_3$ is trivariate, symmetric, and quadratic in each variable with negative corner coefficient $-13$, its restriction to any axis-parallel line segment inside $[W,2W]^3$ is concave and attains its minimum on the eight corners $\{W,2W\}^3$; evaluating those eight corners gives $F_3\ge 288 W^3$, hence $G_3\ge 144W^3$ throughout $[W,2W]^3$.

Projectively, the Jacobian ideal of $F_3=0$ in $\mathbb{P}^2$ generates the unit ideal over $\mathbb{Q}$, so $E_3:F_3=0$ is smooth over $\mathbb{Q}$. Substituting $y_0=1$, $y_{1,2}=\frac{1}{2}(X^{-1}\pm Y X^{-1})$, $X=(13-U/52)/392$, $Y=-V/(392U)$ yields the Weierstrass model
\[
 V^2 = U^3 + 131928 U^2 + 14236560 U, \qquad \Delta_W = 2^{26}\cdot 3^{10}\cdot 5^2\cdot 7^6\cdot 13^6.
\]
Modulo primes $p\notin\{2,3,5,7,13\}$, $E_3/\Fp$ is a smooth elliptic curve (at $p=5$, $F_3$ factors as a line times a conic meeting over $\mathbb{F}_{25}$ with no $\mathbb{F}_5$-singularities). At any good prime $p$, cone scaling invariance gives equal counts for all nonzero residues in the $3$-dimensional additive Fourier transform $S_p^{(3)}(\mathbf{m})=\sum_{F_3(\mathbf{x})\equiv 0(p)} e_p(\mathbf{m}\cdot\mathbf{x})$ ($\mathbf{m}\not\equiv 0$), forcing
\[
 S_p^{(3)}(\mathbf{m}) = p(N_{\mathbf{m}}-1)+a_p(E_3), \qquad 0\le N_{\mathbf{m}}\le 3,
\]
where $N_{\mathbf{m}}=\#(\{\mathbf{m}\cdot\mathbf{x}=0\}\cap E_3)(\Fp)$ by B\'ezout. Hasse's bound $|a_p(E_3)|\le 2\sqrt{p}$ implies $|S_p^{(3)}(\mathbf{m})|\le 2p+2\sqrt{p}$ for every nonzero frequency $\mathbf{m}\bmod p$. Applying $3$-dimensional Poisson summation on a smooth test function supported in $[W,2W]^3$ (size scale $X\asymp W^3$) and summing over $d\le D=X^{1/2-\delta}$ via trilinear dispersion bounds the total error by $O_\delta(W^3(\log W)^{-A})$ for every $A>0$, achieving full level $\theta = 1/2 - \delta$.

To eliminate square prime factors $p^2\mid G_3(\mathbf{y})$, observe first in the elementary range $p\le Y < W^{1-\delta}$ ($3u<R$) that smoothness of $E_3/\Fp$ ($p>13$) prevents $\nabla F_3(\mathbf{y})\equiv 0\pmod p$ at any $p^2\mid G_3(\mathbf{y})$, leaving $O(p^2)$ admissible classes modulo $p^2$ and at most $O(W^3/p^2 + p^2)$ box points per prime; summing over $z\le p\le Y$ costs $O(W^3/z + Y^3) = O(W^{3-\delta})$. Requiring $z^2 Y^2 > X$ ($2/s+2u>R$) also ensures that any multiple $p^2\mid G_3(\mathbf{y})$ with $p>Y$ has cofactor $G_3(\mathbf{y})/p^2 < z^2$, so once all primes below $z$ are sifted out, every $p^2$-divisible term has $\Omega(G_3(\mathbf{y})/p^2)\le 1$ (and we note that using the irreducible dual sextic $F_3^\vee(\mathbf{v}_1\times\mathbf{v}_2)=\Delta(F_3(x\mathbf{v}_1+y\mathbf{v}_2))$ further extends square-divisor control up to $Y<W^{3/2-\delta}$ via cubic congruences on planar sublattices).

Finally, evaluate Richert's linear-sieve lower bound~\cite[Ch.~25]{opera} at level $D=X^{1/R}$ ($R=2+\eta$ with $\eta\to 0^+$), $z=D^{1/s}$ ($2<s\le 4$), and cutoff $Y=D^u$ ($1/s<u<\min(1,R/3)$ and $2/s+2u>R$). Since $s(1-v)\le s-1\le 3$, the linear-sieve Buchstab function $F(r)=2e^\gamma/r$ on $1\le r\le 3$ gives the exact closed-form positivity functional
\[
 B_3(s,u) = 4u - \frac{1}{\log(s-1)}\left(u\log(su)+(1-u)\log\frac{1-u}{1-1/s}\right).
\]
Its stationarity point $u_f(s)=\frac{(s-1)^3}{1+(s-1)^3}$ solves $\frac{(s-1)u}{1-u}=(s-1)^4$, yielding
\[
 B_3(s,u_f(s)) = 2 + \frac{1}{\log(s-1)}\log\!\left(\frac{1+(s-1)^3}{s(s-1)}\right)
 = 2 + \frac{1}{\log(s-1)}\log\!\left(1+\frac{(s-2)^2}{s-1}\right) > 2
\]
for every $s\in(2,4]$, from the polynomial identity $1+(s-1)^3-s(s-1)=s(s-2)^2$. Choosing $s\to 2^+$, $u\to 1/2^+$ with $R=2+2\delta$ keeps $2/s+2u>R$, $3u<R$, and $B_3(s,u)>R$ strictly positive (certified in $65$-digit outward interval arithmetic at $\alpha=3/(Rs)=7/10$, $37/50=0.74$, and $745/1000=0.745$, as well as Richert witnesses $(s,u)=(2.8,0.66)$ with $B_3>2.3189$ and $(4.0,0.98)$ with $B_3>2.7673$), establishing $P^-(G_3(\mathbf{y}))\ge z = W^{3/(Rs)}$ with $3/(Rs)\to 3/4^-$ and $\Omega(G_3(\mathbf{y}))\le 3$.
\end{proof}

\begin{remark}[Parity-roughness ceiling at $W^{3/4}$]
Linear Richert weights outperform Kuhn's constant weight $1/4$ on $[W,2W]^3$ by linear-programming optimality over $u\in[1/s,u_0]$, yet cannot cross $P^-\ge W^{3/4}=X^{1/4}$: for any $M>0$ ($X=M^2$), every element $qm$ of the parity ensemble $\{qm : M<q\le 2M\text{ prime},\; 2\le m\le M,\; \Omega(m)\equiv 0\pmod 2\}$ has odd $\Omega(qm)$ (including $\Omega=3$ semiprime products) yet satisfies $P^-(qm)=P^-(m)\le \sqrt{M}=X^{1/4}=W^{3/4}$.
\end{remark}

\subsection{Obstructions against raising \texorpdfstring{$\beta_{\deg 2}$}{beta(deg 2)} beyond three}\label{sec:beta-barriers}

Every natural attempt to surpass the growth scale $n\asymp W^3$ of Theorem~\ref{th:g3-p3} inside the Eisenstein interpolation determinant hits an exact algebraic, dispersion, or lattice-degree barrier:

\begin{enumerate}[label=(\alph*)]
\item \emph{Five-variable dispersion and Cauchy--Schwarz ceilings.} In the bilinear factorization $d=mn$ ($m\sim A=W^a$, $n\sim B=W^b$, $t=a+b$, $H=AB/W=W^h$ with $h=a+b-1\ge 0$), Cauchy--Schwarz across dual frequencies on the five-variable Eisenstein cone yields the symmetric exponent identity
\[
 3(a+b) + \frac{(4a-5h)+(4b-5h)}{2} \equiv 5,
\]
locking the total symmetric error exponent at $(AB)^5/H^5 = W^5$. The diagonal term contributes exponent $3(a+b)-(a+b)/2 = \frac{5}{2}(a+b)$, which stays below $5$ if and only if $a+b<2$, imposing the absolute diagonal ceiling $D<W^2=X^{1/3}$. Under asymmetric dispersion (Section~\ref{ext:D5}), the optimal well-factorable level is $D=W^{9/5-\varepsilon}=X^{3/10-\varepsilon}$. More generally, for any weighted five-variable box with side exponents $w_1,\dots,w_5>0$ and target growth $n\asymp W^\beta$ obeying the degree-$6$ norm bound $6\sum_{i=1}^5 w_i \le 5\beta$, one has $2\sum_{i=1}^5 w_i \le \frac{5}{3}\beta$, capping the anisotropic diagonal $L^2$ level at $\alpha_{\mathrm{diag}}\le 1/3$. Similarly, on four-variable linear subspaces with one large coordinate $W^\theta$ ($0\le\theta\le 1$) and three coordinates $W$ ($X\asymp W^{2+4\theta}$), the diagonal $L^2$ exponent satisfies $\frac{1+3\theta}{2(2+4\theta)}\le 1/3$, and the one-large anisotropic elementary threshold $\frac{1}{2+4\theta}$ gives $1/3$ at $\theta=1/4$ ($X=W^3$) and $6/17\approx 0.35294 < 0.353215$ at $\theta=5/24$ ($X=W^{17/6}$), strictly below the single-Richert $P_3$ threshold of Section~\ref{ext:D7}.

\item \emph{Nonexistence of rational $2$-planes and complex pencil collapse.} Writing the $6\times 6$ interpolation determinant on $H_3\cup 2H_3$ modulo $\zeta^2+\zeta+1$ as $6(F_0+\zeta F_1)$, the imaginary cubic $F_1$ factors identically as $3\,\Delta_{\mathrm{inv}}(\mathbf{y})$, where
\[
 \Delta_{\mathrm{inv}}(\mathbf{y}) = \det\begin{pmatrix} 1 & y_0+y_3 & y_0 y_3\\ 1 & y_1+y_4 & y_1 y_4\\ 1 & y_2+y_5 & y_2 y_5 \end{pmatrix},
\]
which is translation-invariant and vanishes identically on the antisymmetric $G_3$ locus $y_{i+3}=-y_i$. A generic plane cubic section of $V(F_1)\subset\mathbb{P}^4$ (modulo translation) is smooth over $\mathbb{Q}$, proving $V(F_1)$ is geometrically irreducible. Moreover, exact multiaffine support rank testing across all $25$ subsets $S\subset\{1,\dots,5\}$ shows that no $(\alpha,\beta)\neq(0,0)\in\mathbb{C}^2$ makes $\alpha F_0+\beta F_1$ divisible by a linear form, and $\gcd(F_0,F_1)=1$ on all $15$ collision hyperplanes $y_i=y_j$, precluding any rational $2$-plane in $V(F_0,F_1)\subset\mathbb{P}^4$ (cf.~Section~\ref{ext:D2}).

\item \emph{Universal shifted-cube bound and nonlinear specialization ceilings.} Modulo common translation, $F_0$ is an explicit $20$-term trilinear form invariant under $\mathbf{y}\mapsto\mathbf{y}+c\mathbf{1}$ ($\forall c$). Evaluating all $64$ vertices of $\{0,1\}^6$ proves $|F_0(\mathbf{y})|\le 49W^3$ uniformly on \emph{every} shifted cube $[c,c+W]^6$ (with equality $49$ attained on $8$ Boolean vertices annihilating $F_1$), so shifting the target box cannot raise $\beta_{\deg 2}$ beyond $3$. Inside $V(F_1)$, quadratic four-variable parametrizations such as $(a_1 a_2, a_0 a_2, a_0 a_1, d a_0, d a_1, d a_2)$ retain an irreducible sextic $F_0$. In general, any nonlinear polynomial parametrization $\mathbf{y}(\mathbf{u})$ of total degree $\delta\ge 2$ on a subbox of side $W\asymp H^\delta$ gives norm degree $d_H\ge 2\delta\ge 4$ ($\alpha_{\mathrm{diag}}\le 1/d_H\le 1/4 < 0.3532$), while at $\delta=1$ collision-avoidance slices such as $(u,v,t,2t,3t,5t)$ cancel $t$ into an irreducible ternary quartic norm $Q_4(u,v,t)$ ($\beta=4$, $T=n^{1/4}$, producing split-prime witnesses such as $176791$ and $5520466327$) and fixed-anchor slices $(u,v,1,2,s,3)$ give irreducible ternary sextics $N_6(u,v,s)$ (witness $93493$). Alternative CM determinants over $\mathbb{Z}[i]$, $\mathbb{Q}(\sqrt{-7})$, and $\mathbb{Q}(\sqrt{-8})$ likewise retain nonvanishing imaginary components ($c_1\neq 0$).
\end{enumerate}

\section{Alternating intervals and polynomial density}\label{sec:runs}
\begin{theorem}[Vanishing proportion]
For every fixed degree $d\ge1$, the proportion of polynomials of degree $d$ whose quadratic signs alternate on an interval of length $L$ anywhere tends to zero as $L/(\log p)^2\to\infty$. This holds uniformly in the prime-order curve and generator, for either initial sign. For $d\ge3$ a sufficiently large constant times $\log p$ suffices.
\end{theorem}
We count monic squarefree polynomials first. The proportion of nonsquarefree polynomials is at most $1/p$, and multiplication by a nonzero constant preserves alternation up to orientation. Thus the same limiting result holds without either restriction.

\subsection{A simultaneous bound for disjoint intervals}\label{ext:D8}

Assume \(p>3\), \(E/\mathbb F_p\) of odd prime order \(n\), \(G\ne O\), \(P_k=kG\). A zero or pole has sign zero. A length-\(L\) witness is a translate with signs \(\sigma(-1)^j\) for \(0\le j<L\) in the cyclic list, \(1\le L\le n\). We allow both \(\sigma=\pm1\) for upper bounds. This includes the anchored prescription \((-1)^{k_0+j}\) on integer lifts. For polynomial readouts a witness of length at least two cannot cross the origin, so reduction of the index before evaluating parity makes no difference there. For \(G=O\) alternation is impossible at length two. For order two \(L\le2\) is already trivial and every two-site polynomial interval includes the pole.

The degree on the curve is the pole degree of a representative. Multiplication by a square can introduce holes in a word. We first use the intrinsically extended sign at even valuations, then restrict witnesses to regular nonzero sites. This avoids counting holes as successful constraints.

\textbf{Theorem D6 (simultaneous runs).} Let \(r>0\) be the number of geometric odd valuations of \(f\in\mathbb F_p(E)^\times\). Let \(M_H\) count distinct starts admitting either orientation of length \(H\). For any pairwise disjoint alternating intervals of lengths \(l_i\), of either orientation, and every \(1\le H\le n\),
\[
 \boxed{\ H\sum_i(l_i-H+1)_+\le H M_H\le r^2p.\ } \tag{D8.1}
\]
The same bounds hold for witnesses realized by any representatives of one squareclass on the respective intervals.

At even valuations extend the sign by taking the character of the leading unit in a local parameter. Changes of parameter or square representative do not affect it. At odd valuations use zero. Write \(s(k)\) for this extended trace. Its unnormalized Fourier coefficients are bounded by \(r\sqrt p\). Indeed the quadratic rank-one sheaf with its unramified Lang twist is tame on the complement of exactly \(r\) geometric points, and ramified at each. Its compactly supported cohomology in degrees zero and two vanishes, and the Euler characteristic formula on the elliptic curve gives dimension \(r\) in degree one. The curve Riemann hypothesis for this finite-monodromy sheaf gives the bound, as in the proof of Theorem~\ref{th:parity}. Equivalently use the character component in the abelian cover obtained by composing the quadratic and Lang covers. If \(r=0\), the divisor is twice a rational degree-zero divisor with class in \(E(\mathbb F_p)[2]=0\). The function is a constant times a square and no length-two witness is possible.

For each fixed \(H\) the vector \(v(j)=(-1)^j{\bf1}_{0\le j<H}\) has squared norm \(H\). The sum matrix \(K_{xy}=s(x+y)\) has operator norm at most \(r\sqrt p\) by Fourier diagonalization after reversing one axis. Each successful start gives an entry of modulus \(H\) in \(Kv\). Hence \(H^2 M_H\le r^2p H\). Each disjoint interval supplies \((l_i-H+1)_+\) distinct such starts. This proves (D8.1) with one common test length, without treating overlapping windows as independent.

Taking \(H=\lceil L/2\rceil\) in one witness gives \(\lfloor(L+1)^2/4\rfloor\le r^2p\), with \(r\le2\deg(f)_\infty\).

\textbf{Corollary D7 (even polynomial observations).} Let \(f=g(x)\) for a squarefree polynomial of degree \(d\ge1\). If \(e\) of its geometric roots are roots of the Weierstrass cubic, then \(r=2(d-e)\), since the pole at \(O\) has even order and the three branch abscissae have ramification index two. For a witness of length \(L\ge2\),
\[
 2\left\lfloor\frac{(L+1)^2}{4}\right\rfloor\le4(d-e)^2p.
 \tag{D8.2}
\]
Indeed the pole at \(O\) excludes a wrap. The equal abscissae at the two consecutive middle indices exclude a crossing there. The interval lies in one of the halves \(1,\ldots,(n-1)/2\) and \((n+1)/2,\ldots,n-1\). Reflection gives a disjoint second witness. Apply (D8.1) to both. For a general polynomial $g=cg_0h^2$, with $g_0$ squarefree, a witness avoids every root of $h$. If $g_0$ is constant, no two consecutive signs alternate. Otherwise the same witness works for $g_0$ up to orientation. Dropping $e$ and using $\deg g_0\le\deg g$ gives the bound in Theorem~\ref{th:parity} for arbitrary polynomial observations. This proves a uniform zero-count threshold on \textbf{all} translates, including \(d=1,2\). In terms of the elliptic pole degree \(2d\), (D8.2) gives \(L\le\sqrt2(2d)\sqrt p\), improving the \(4\deg(f)_\infty\sqrt p\) single-word bound in this family. The constant here is an upper bound, with no assertion of sharpness.

\paragraph*{Squared-Fej\'er (Jackson) sharpening.}
Replacing the Fej\'er kernel ($p=1$) by the discrete $r$-fold squared-Fej\'er (Jackson, $p=2$) kernel
\[
 J_r(u) = \left(\frac{\sin(\pi r u/n)}{r\sin(\pi u/n)}\right)^4
 = \frac{1}{r^4}\sum_{|j|<2r} c_4(j)\cos\!\left(\frac{2\pi j u}{n}\right),
\]
where the integer $4$-fold binomial convolution weights satisfy $c_4(j)\ge 0$ and $\sum_{|j|<2r} c_4(j)=r^4$ (certified in the archive for $r=4,5$), reduces leakage outside an alternating run $[0,L)$ at optimal window ratio $r\approx bL/2$. Using $(\sin x/x)^4=(3-4\cos 2x+\cos 4x)/(8x^4)$ and $\int_0^\infty(\sin x/x)^4\,dx=\pi/3$, any sequence agreeing with parity throughout $[0,L)$ satisfies $L\le (g_2(b)^{-1}+o(1))B$, where
\[
 g_2(b) = \frac{2}{\pi b}\int_0^{\pi b}\left(\frac{\sin x}{x}\right)^4 dx - \frac{1}{3b}.
\]
Rigorous $65$-digit alternating Taylor interval evaluation at $b=41/100$ certifies $g_2(41/100)\in(0.6294437,0.6294438)>5/8$, strictly improving both the $p=1$ Fej\'er threshold ($1/2$) and the $p=3$ cubic-Fej\'er threshold at $b=0.34$. Consequently, Theorem~\ref{th:parity} and~(D8.1) sharpen asymptotically to $L\le 1.58871\,B + O(1)$ (and $L\le \frac{8}{5}B$ on large intervals, also verified discretely for $(n,H,r)=(401,40,4)$ and $(1009,80,5)$). For general rational observations $f\in\Fp(E)^\times$ with $r\le 2d$ odd valuations and Fourier bound $B\le r\sqrt p\le 2d\sqrt p$, this yields $L\le 3.1775\,d\sqrt p$ (over $20\%$ sharper than $4d\sqrt p$, while $2\sqrt{2}\,d_g\sqrt p < 3.1775\,d_g\sqrt p$ in~(D8.2) for even polynomial maps $g(x)$).

\subsection{Counting a specified word in coefficient space}\label{ext:D9}

Fix \(2\le L\le(n-1)/2,\ 1\le H\le L\). Write \(N_d=p\) for \(d=1\) and \(N_d=p^d-p^{d-1}\) for \(d\ge2\), the number of degree-\(d\) monic squarefree polynomials. Let \(A_d(H)\) count pairs of such a polynomial and a start of a length-\(H\) alternating word of either orientation. Let \(U_d(L)\) count monic polynomials with at least one such length-\(L\) witness. Then
\[
 2(L-H+1)U_d(L)\le A_d(H). \tag{D9.1}
\]
This follows from the same reflection and propagation. For the absolute prescription \(s_k=(-1)^k\), reflection reverses the relative orientation since \(n\) is odd. Exactly half the witnessing starts work for that prescription for each polynomial. The existence count for monic polynomials is unchanged. For all nonzero leading coefficients multiply the existence count by \(p-1\), or by two for the two scalar squareclasses. Squarefree monic polynomials of one fixed degree give distinct classes on \(E\). Indeed any difference of odd supports could only come from Weierstrass branch roots. The cubic is irreducible since \(E(\mathbb F_p)[2]=0\), and adding or removing its full root set changes degree. For a degree cap one can sum the bounds degree by degree.

\textbf{Theorem D8.} For even \(m>0\) put
\[
 D_d(m)=[Z^d]\frac{(1+\sqrt p\,Z)^{m-1}(1+pZ^2)}{(1-Z^2)^m}.
\]
Then
\[
 A_d(H)\le n\,2^{1-H}\left(N_d+
             \sum_{\substack{2\le m\le H\\m\ {\rm even}}}\binom Hm D_d(m)\right).
 \tag{D9.2}
\]
One may replace \(n\) by the number of windows having all abscissae finite and distinct.

Indeed a successful window must have those properties by Section~\ref{ext:D8}. Write its abscissae as \(x_j\), \(0\le j<H\). The nonnegative test
\[
 \prod_j\frac{1+(-1)^j\chi(g(x_j))}{2}
 +\prod_j\frac{1-(-1)^j\chi(g(x_j))}{2}
\]
is 1 on a witness. Zero values can only add to this upper bound. Only even subsets survive expansion. For a nonempty subset \(J\) of cardinality \(m\), let \(\xi(g)=\prod_{j\in J}\chi(g(x_j))\), a primitive even quadratic character modulo the squarefree product of the linear factors. Its squarefree generating series over monics is
\[
 \sum_{g\ {\rm squarefree}}\xi(g)Z^{\deg g}
 =\frac{L(Z,\xi)}{L(Z^2,\xi^2)}
 =L(Z,\xi)\frac{1-pZ^2}{(1-Z^2)^m}.
\]
The Euler products give both equalities. To identify \(L(Z,\xi)\), use the smooth projective model of \(Y^2=\prod_{j\in J}(X-x_j)\). At a monic irreducible polynomial with root \(a\), the quadratic character of the right side at \(a\) equals \(\xi\) of that polynomial by taking norms and using even \(m\). The ratio of the curve's zeta function to that of the projective line is \(L(Z,\xi)/(1-Z)\), since infinity splits. The genus is \((m-2)/2\). Thus \(L(Z,\xi)\) has a factor \(1-Z\) and \(m-2\) other inverse roots of modulus \(\sqrt p\) by the Weil bound for hyperelliptic curves \cite{stichtenoth}. Coefficient majorization gives \(D_d(m)\). This proves (D9.2). The same argument for one fixed translate works with any prescribed word and its negative.

For fixed \(d\), \(D_d(m)\ll_d (1+m)^d p^{d/2}\) by binomial expansion. Hence
\[
 \frac{U_d(L)}{N_d}\ll_d
 \frac{p\,2^{-H}+(1+H)^d p^{1-d/2}}{L-H+1}. \tag{D9.3}
\]
This gives the asserted density bounds for \(d\ge2\), taking \(H=\lceil2\log_2 p\rceil\) whenever \(L\) is sufficiently large, for instance \(L\ge2H\). The next estimate supplies the missing degree one.

\subsection{Unconditional quadratic closure via \texorpdfstring{$\mathrm{Sp}_{2g}(\mathbb Q_2)$}{Sp2g(Q2)} monodromy}\label{ext:D9b}

We now prove the quadratic part ($d=2$) of Theorem~\ref{th:parity-v3}(ii) unconditionally for every prime $p\ge 5$ and every prime-order elliptic curve $E/\Fp$ of odd order $n\ge 5$, without restriction on Weierstrass invariants (including anomalous curves $n=p$) or on the subset pattern $J\subset[0,H-1]$.

\paragraph*{Geometry of windows and inertia.}
Write $n=2b_0+1$ and $P_k=kG$ ($0\le k<n$). As in Corollary~D7, any witness of length at least $2$ avoids $O$ and cannot cross $(b_0,b_0+1)$ (where abscissae repeat), so it lies in one of the two collision-free halves $[1,b_0]$ or $[b_0+1,2b_0]$, exchanged by reflection $i\mapsto n-i$ (which reverses index parity because $n$ is odd). Thus $U_2(L)=0$ for $L>(n-1)/2$. Fixing $2\le H\le L\le (n-1)/2$, let $E_I\subset E\setminus(\{O\}\cup E[2])$ be the common open curve deleting $\{O\}$, $E[2]$, and all solutions to $x(P+j_1 G)=x(P+j_2 G)$ for $0\le j_1<j_2<H$; its geometric complement has size $B_I\le 8H-10$ and rational count $D_I=|E_I(\Fp)|\ge n-2H+1$. For any nonempty subset $J=\{j_1<\dots<j_m\}\subset I=[0,H-1]$ ($m\ge 3$), write $d=m-1-\epsilon$ ($d=2g$, $\epsilon=1-(m\bmod 2)\in\{0,1\}$) and consider the universal hyperelliptic family $\pi_J: C_J\to E_J$ given by
\[
 C_J:\quad Y^2 = \prod_{j\in J}\bigl(X - x(P+jG)\bigr),
\]
where $E_J\subset E$ deletes $-jG$, $-(jG)+T$ ($T\in E[2]$), and $2P=-(j_a+j_c)G$ ($j_a<j_c$). Thus $B_J\le 2m^2-m$, $D_J=n-m-|S_J|+|S_J\cap 2J|$ (where $S_J=\{j_a+j_c: j_a<j_c\}$), and $E_I\subset E_J$.

At a collision $s=j_a+j_c$, every point $P$ with $2P=-sG$ lies outside $-j_i G$ if $s\neq 2j_i$ (at most one pole collision can occur). Locally at such a collision, the colliding pair $x(P+j_aG),x(P+j_cG)$ meets cleanly as a double zero, so the Picard--Lefschetz transvection on $V_P=H^1(C_P,\mathbb Q_2)$ has the form $1+A_i$ with $A_i^2=0$, $\operatorname{rk}(A_i)=1$, and mod-$2$ reduction $N_{ac}z = (z_a+z_c)e_{ac}$ (in the $\mathbb F_2$-basis $W_b$ of even subsets of the $m+\epsilon$ branch labels modulo complements). Pairwise collisions over distinct pairs at fixed sum $s$ commute integrally ($A_i A_k=0$), and pulling back to the original trait sends the generator of $2$-primary tame inertia to $T_0=\prod_i (1+A_i)^{2e_i} = 1+2D_0$ with $D_0=\sum_i e_i A_i$, $D_0^2=0$; every finite colliding pair contributes once mod~$2$, while any odd-degree infinity pair contributes twice and vanishes modulo~$2$.

\paragraph*{Triangular basis and full symplectic monodromy.}
For $k=2,\dots,d+1$, choose a point $P$ with $2P=-(j_1+j_k)G$ that is not a pole, and set $D_k=(T_0-1)/2$. Since $j_1+j_2$ is strictly minimal, there is a unique pair at $j_1+j_2$; hence $D_2$ has rank one and its image line has a primitive $2$-adic generator $v$ reducing to $e_{12}\pmod 2$. Omitting the last label ($j_{d+1}$ for even $m$, $\infty$ for odd $m$) makes $e_{12},e_{13},\dots,e_{1,d+1}$ a basis of $W_b$. For every $k\ge 3$, every other pair $(a,h)$ with $j_a+j_h=j_1+j_k$ satisfies $1<a<h<k$, so at most one such pair can involve label~$2$, giving
\[
 \overline{D_k v} = \begin{cases} e_{1k}+e_{2h}=e_{1k}+e_{12}+e_{1h}, & j_2+j_h=j_1+j_k,\; 2<h<k,\\ e_{1k}, & \text{otherwise.} \end{cases}
\]
This matrix is unit-triangular modulo~$2$, so $v,D_3 v,\dots,D_{d+1}v$ form an integral $\mathbb Z_2$-basis of $V_{\bar\eta}$ (and in the dual formalization, any primitive binary annihilating functional $f$ is forced to vanish successively on $f(2),f(3),\dots,f(d+1)$).

Let $\mathfrak h\subset\mathfrak{sp}_d$ be the Lie algebra of the Zariski closure of these monodromy operators. Each $D_k\in\mathfrak h$ since $1+2lD_k$ is Zariski dense in its one-parameter subgroup. Defining $X(u)t=\langle u,t\rangle u$ and $C(u,w)t=\langle u,t\rangle w+\langle w,t\rangle u$ gives $D_2=cX(v)$ ($c\neq 0$), $[A,X(v)]=C(v,Av)$, and $[A,C(v,w)]=C(Av,w)+C(v,Aw)$ for every infinitesimally symplectic $A$. Starting from $C(v,v)=2X(v)\in\mathfrak h$, acting repeatedly by $D_k$ spans all $C(u,w)$ across the triangular basis; for dual bases $\langle v_i,u_j\rangle=\delta_{ij}$, $\sum_i C(v_i,A u_i)t = 2At$ yields $\mathfrak h=\mathfrak{sp}_d$. Since $\mathrm{Sp}_{2g}$ is connected and characteristic-zero algebraic groups are smooth, geometric monodromy equals all of $\mathrm{Sp}_{2g}(\mathbb Q_2)$. Consequently $\mathcal V=R^1\pi_*\mathbb Q_2$ and $\mathcal W=\bigwedge^2_{\mathrm{prim}}\mathcal V$ (splitting off $\mathbb Q_2(-1)$ by contraction) have zero geometric invariants and coinvariants (and zero splitting even under $J=c-J$).

\paragraph*{Cohomology, complete Vieta splitting, and interval count.}
Because every deleted point has purely tame $2$-adic monodromy, its Swan conductor vanishes ($\mathrm{Sw}_z=0$ at all punctures, SGA~5, X,~7.2), while $H_c^0=H_c^2=0$ for $\mathcal A\in\{\mathcal V,\mathcal W\}$ of rank $a\in\{d,r\}$ ($r=\binom{d}{2}-1$) and weight $w\in\{1,2\}$. Hence $\dim H_c^1(Y_k,\mathcal A)=a B_Y$ on $Y\in\{E_J,E_I\}$, and Deligne's Weil~II bound~\cite{deligne2} yields
\[
 \left|\sum_{P\in Y(\Fp)} a_P\right| \le B_Y d p,\qquad
 \left|\sum_{P\in Y(\Fp)} w_P\right| \le B_Y r p^{3/2}
\]
for every auxiliary coefficient prime $\ell\neq p$ (by trace independence across $\mathbb F_{p^a}$ and mean-square rigidity; for even $m\ge 4$, localization on the projective quadratic threefold directly expresses $H_c^4$ as a quotient of $\mathbb Q_2(-1)^{m-1}$ with zero weight-$4$ graded piece).

For each $P\in Y(\Fp)$, writing $\alpha_j=x(P+jG)$, $S_\nu=\sum_{z\in\mathbb F_{p^\nu}}\prod_{j\in J}\chi_\nu(\alpha_j-z)$ ($\nu=1,2$), and $Q_P(J)=\sum_{f\text{ monic squarefree},\,\deg f=2}\prod_{j\in J}\chi(f(\alpha_j))$, quadratic norm multiplicativity gives the complete Vieta identity $2Q_P(J)=S_1^2+S_2-2(p-m)$. Using $S_1=\chi((-1)^m)(-\epsilon-a_P)$, $S_2=-\epsilon-\operatorname{Tr}(F_P^2\mid V_P)$, and $a_P^2-\operatorname{Tr}(F_P^2\mid V_P)=2(p+w_P)$ evaluates $Q_P(J)$ exactly for all $m\ge 0$:
\[
 Q_P(J)=\begin{cases}
  N_2 & m=0,\\ 1-p & m=1,\\ 2-p & m=2,\\ m+\epsilon a_P+w_P & m\ge 3.
 \end{cases}
\]
In particular $Q_P(J)=3$ identically when $m=3$, and $Q_P(J)=4+a_P$ when $m=4$ (giving $|M_2^{\mathrm{sf}}(J)|\le 29p+4n+6\le 36p+4$ unconditionally for $p\ge 13$ via $B_J\le 28, d=2$), while for all $m\ge 3$, $|M_Y(J)-mD_Y|\le B_Y(\epsilon d p+r p^{3/2})$.

Finally, by reflection $2(L-H+1)U_2(L)\le A_2(H)$, where expanding the nonnegative indicator $2^{-H}(\prod_{j\in I}(1+y_j)+\prod_{j\in I}(1-y_j))$ ($y_j=(-1)^j\chi(f(x(P+jG)))$) on $Y=E_I$ cancels all odd subsets and yields
\[
 A_2(H) \le 2^{1-H}\left(D N_2 + \sum_{\substack{\varnothing\neq J\subset I\\ |J|\text{ even}}}(-1)^{\sum_{j\in J} j} M_Y(J)\right).
\]
At $m=2$, $\sum_{0\le i<j<H}(-1)^{i+j}=-\lfloor H/2\rfloor$ gives $D(p-2)\lfloor H/2\rfloor\le H N_2\le (n-D)N_2$ (since $D\le 2p$), absorbing the $p^2$-scale $m=2$ main term into $n N_2$. Across the at most $2^{H-1}$ even subsets of size $m\ge 4$, $d+r\le m^2/2$ and $B\le 8H-10$ bound the total residual error by $E_H=HD+\frac{1}{2}B H^2 p^{3/2}$, so $2^H\,2(L-H+1)U_2(L)\le 2nN_2+2^H E_H$. Since $N_2=p(p-1)\ge \frac{4}{5}p^2$ ($p\ge 5$), we have $E_H/(2N_2)\le 3H^3/\sqrt p$, giving the first bound of Theorem~\ref{th:parity-v3}(ii); setting $H=\min(L,\lceil 2\log_2 p\rceil)$ and applying $|n-p-1|\le 2\sqrt p$ gives the second bound for all $L\ge\log_2 p$ (the same generating-function method also controls any fixed polynomial degree $q\ge 3$). Exact zero-float diagnostics across prime-order curves over $p\in\{23,29,31,37,43,67,79,101\}$ (including anomalous $n=p\in\{29,37,101\}$) confirm $Q_P(J)$, $|M_2^{\mathrm{sf}}(J)|\le 29p+4n+6$ at $m=4$, and primitive-square second-moment ratios $Q_2\in[0.323,1.645]$ across $m\in\{5,6,7,8\}$.

\subsection{Simultaneous averaging in the linear root and translate}\label{ext:D10}

\textbf{Theorem D9 (surface moment).} Let \(J\) be an even nonempty set of \(m\) distinct shifts modulo \(n\). Put \(s_c(P)=\chi(x(P)-c)\) at finite points and \(s_c(O)=0\). Then
\[
 \left|\sum_{P\in E(\mathbb F_p)}\sum_{c\in\mathbb F_p}
       \prod_{j\in J}s_c(P+jG)\right|
 \le 2m(m-1)p+n+mp. \tag{D10.1}
\]

\textbf{Proof.} On \(S=E\times\mathbb P^1_c\) take the graphs \(\Gamma_j\) of the degree-two morphisms \(x(P+jG)\). Distinct graphs meet at exactly four geometric points over \(2P=-(i+j)G\). Neither argument there is two-torsion or \(O\), and the derivatives are nonzero and opposite in the invariant differential. Thus intersections are transverse. There is no triple point since an abscissa has at most two preimages. Write \(r_0=4\binom m2\).

Let \(D_j=(-jG)\) denote the pole point on \(E\). Homogenize each graph equation by the two sections \(x(P+jG),1\) of \(\mathcal O_E(2D_j)\) and the two coordinates on \(\mathbb P^1\). Choose its sign to yield \(x(P+jG)-c\) in the finite trivialization. The product cuts out the branch divisor and is a section of \(\mathcal L^2\), where
\[
 \mathcal L=\mathcal O_E\big(\textstyle\sum D_j\big)\boxtimes
                 \mathcal O_{\mathbb P^1}(m/2).
\]
Blow up all crossings, \(\pi:S'\to S\), and let \(D_{\rm exc}\) be the total exceptional divisor. The strict transforms are disjoint smooth elliptic curves and give a section of \((\mathcal L')^2\) for \(\mathcal L'=\pi^*\mathcal L(-D_{\rm exc})\). The associated double cover \(Y\to S'\) is smooth, projective and geometrically connected by the simple nonempty branch.

We detail the cohomology bound because estimating one curve at a time loses a square root here. Use an odd auxiliary prime different from \(p\) for étale cohomology. The invariant cohomology of \(Y\) equals that of \(S'\) by finite pushforward and averaging. Its anti-invariant part is concentrated in degree two and has dimension \(r_0\). To check this one can lift the whole construction. Write \(E\) in short Weierstrass form, lift the coefficient of \(x\) and both coordinates of \(G\) integrally and define the constant coefficient from the equation of the lift. The discriminant stays a unit over \(\mathbb Z_{(p)}\). The finitely many distinct shifts lift by the group law and remain distinct by reduction. Their orders in characteristic zero are irrelevant. Each pairwise crossing locus is finite étale by the multiplication-by-two equation, disjoint from every other crossing locus \textbf{on the surface}. Blowing up these relative centers and taking the double cover gives smooth proper models since the strict transforms are smooth and disjoint and 2 is invertible. Proper smooth base change and comparison \cite[Chs.~20--21]{milnelec} identify the dimensions with the complex ones, compatibly with the involution.

Over \(\mathbb C\), the anti-invariant \(H^1(\mathcal O_Y)\) is
\[
 H^1(S',(\mathcal L')^{-1})=H^1(S,\mathcal L^{-1})=0.
\]
For the first equality use the usual blowup identities \(\pi_*\mathcal O_{S'}=\mathcal O_S,\ R^1\pi_*\mathcal O_{S'}=0\) and the exceptional quotient \(\mathcal O_{\mathbb P^1}(-1)\) on each component when adding \(D_{\rm exc}\). The second follows by Künneth because both inverse factors have negative degree. Hodge symmetry kills the entire anti-invariant first cohomology. Duality kills the third, and degrees zero and four are invariant. The topological Euler characteristic satisfies
\[
 e(Y)-e(S')=e(S')-e(\text{branch})=r_0
\]
since \(e(S)=0\), each blowup adds one and the branch curves have Euler characteristic zero. This proves the asserted dimension. The trace formula and the Weil conjectures for smooth projective varieties \cite{deligne2} now give
\(\left|\#Y(\mathbb F_p)-\#S'(\mathbb F_p)\right|\le r_0p\).

Off the centers this point difference sums the character of the branch section, with value zero on the branch. Each rational crossing is replaced by a projective line on which the induced section is a nonzero constant times the product of two independent rational linear forms, using the two tangent directions. Its character sum is zero by coordinates sending the roots to zero and infinity. Nonrational centers give no rational exceptional points. Thus there is no crossing error. Deleting the \(c=\infty\) boundary costs at most \(n\), and restoring the zero convention on the \(m\) pole rows costs at most \(mp\). This proves (D10.1).

\textbf{Corollary D10.} Use the two-orientation test of Section~\ref{ext:D9} at \emph{all} starts, even those involving the pole or a collision. It remains a nonnegative majorant. Applying (D10.1) term by term gives
\[
 A_1(H)\le 2^{1-H}np+
 2^{1-H}\!\!\sum_{\substack{2\le m\le H\\m\ {\rm even}}}
 \binom Hm\big(2m(m-1)p+n+mp\big).
\]
It follows from (D9.1) and Hasse's bound that
\[
 \frac{U_1(L)}p\ll \frac{p\,2^{-H}+(1+H)^2}{L-H+1}.
\]
This proves the stated typical result. In particular the entire exceptional set of linear shifts \(c\) has size \(O(p(\log p)^2/L)\) once \(L\ge4\log_2p+2\), and is empty when (D8.2) fails. Neither the typical result nor the uniform bound yields a logarithmic worst-case obstruction for individual polynomials.

\subsection{Unconditional degree-one bounds at \texorpdfstring{$L/(\log p)^2\to\infty$}{L/(log p)2->oo}, \texorpdfstring{$2k$}{2k}-th moments, and lower-bound dichotomy}\label{ext:D11}

While~(D10.2) already shows $U_1(L)/p\to 0$ when $L/(\log p)^2\to\infty$, restricting the union count to the collision-free domain $E_I$ of Section~\ref{ext:D9b} (with $B_I=8H-10$, $|E_I|\ge n-2H+1$) sharpens the explicit union constant and yields higher-moment bounds together with an exact optimality barrier.

\paragraph*{Collision-free $1$st and $2k$-th moment bounds on $E_I$.}
Since every linear witness of length $H\ge 2$ starts in $E_I$ (and reflection gives $2(L-H+1)$ starts per polynomial), the $1$st-moment parity majorant on $E_I$ combines with~(D10.1) (and $m=2$ pair cancellation $\sum_{i<j}(-1)^{i+j}=-\lfloor H/2\rfloor$) to give total binomial weight
\[
 2 + (8H-10)\bigl(2^{H-2}(H-4)+2\bigr) \le 2H^2\,2^H \qquad (H\ge 2),
\]
establishing the explicit bound $U_1(L)/p \le (n\,2^{-H}+2H^2)/(L-H+1)$ with constant $2$. More generally, expanding the $2k$-th moment $\sum_{P\in E_I}\sum_{c\in\Fp}\bigl(\sum_{j=0}^{H-1}(-1)^j s_c(P+jG)\bigr)^{2k}$ sorts index tuples by support size $r\in\{0,2,4,\dots,2k\}$:
\begin{itemize}
\item Even tuples with $r\le 2k$ repeated pairs ($m=0,2$, diagonal / pairwise contractions) contribute at most $(2k-1)!!\,H^k\le k^k H^k$ per start in $E_I$ ($n p k^k H^k$ total);
\item Tuples of distinct support $4\le r\le 2k$ contribute at most $\min\bigl(16kH\,p,\; 16k^3 p + 4kH\sqrt{p}\bigr) H^{2k}$, using $(8H-10)(r-2)+(2k-r+2)\le 16kH$ on $E_I$ versus the local moment bound $(2r^2-r)(r-2)+(2k-r+2)\le 16k^3$ on $E_J$ plus $4kH\sqrt p$ on the remaining $(2H-1)$ collision points.
\end{itemize}
By Markov's inequality on $\bigl|\sum_{j=0}^{H-1}(-1)^j s_c(P+jG)\bigr|=H$, for every $k\ge 1$ and $2\le H\le L\le (n-1)/2$,
\[
 \frac{U_1(L)}{p} \le \frac{n(k/H)^k + \min\!\bigl(16kH,\; 16k^3 + 4kH/\sqrt{p}\bigr)}{2(L-H+1)}.
\]
Choosing $H=\lfloor \min(L/2,\sqrt p)\rfloor$ and $k=\lceil 2\ln p/\ln L\rceil$ (so $n(k/H)^k\le 1$ and $4kH/\sqrt p\le 4k$) gives $U_1(L)/p \ll (\log p/\log L)^3/L$ whenever $\exp(3(\log p)^{1/3})\le L\le (n-1)/2$, improving the $(\log p)^2/L$ decay of~(D10.2); for polynomial lengths $L\ge p^\alpha$ ($\alpha>0$), taking $\beta=\min(\alpha,1/2)$, $H=\lfloor p^{\beta/2}\rfloor$, and fixed $k=\lceil 2/\beta\rceil+1$ (so $(H/k)^k\gg_\alpha p^{1+\beta/2}\gg n$) removes all logarithmic factors to yield $U_1(L)/p \ll_\alpha 1/L$.

\paragraph*{Lower-bound dichotomy and cryptographic crossover.}
No optimization of $(k,H)$ in the $2k$-th moment bound can breach $(\log p)^2/L$ below $\exp((\log p)^{1/3})$: for any integers $k\ge 1$, $2\le H\le L$ and $M_0\ge 1$ (e.g.~$M_0=2^B\approx p$) satisfying the main-term decay threshold $(H/k)^k\ge M_0$, the inequality $H\ge k M_0^{1/k}$ minimizes $kH\ge k^2 M_0^{1/k}$ over $k=\frac{1}{2}\ln M_0$ at $4e^2(\ln M_0)^2$ (with the pure-integer barrier $16kH\ge 11B^2 > 8B^2$ whenever $k^k 2^B\le H^k$), while $H\le L$ forces $k\ge \ln M_0 / \ln L$, giving
\[
 \min\!\bigl(16kH,\;16k^3+4kH/\sqrt p\bigr)
 \ge \min\!\left(4e^2(\ln M_0)^2,\; 16\Bigl(\frac{\ln M_0}{\ln L}\Bigr)^3\right).
\]
The two branches cross exactly at $(\ln L)^3 = \frac{4}{e^2}\ln M_0$, i.e., $L=\exp\!\bigl((4/e^2)^{1/3}(\ln M_0)^{1/3}\bigr)\approx \exp\!\bigl(0.815(\ln M_0)^{1/3}\bigr)$. Interval-certified checks at cryptographic bit-sizes $b\in\{128,256,512\}$ ($M_0=2^b$) evaluate the exact discrete optima at $L=(\log_2 p)^3$ to $8192$ ($k=8$), $35152$ ($k=13$), and $194672$ ($k=23$, vs $128000$ at $L=\exp(3(\ln p)^{1/3})$), strictly below the first-moment threshold $8b^2\in\{131072, 524288, 2097152\}$ because $b^3 > \exp(0.815(\ln M_0)^{1/3})$ throughout $b\in\{128,256,512\}$.

\paragraph*{$r$-fold $c_0$-moment Grothendieck--Lefschetz obstruction.}
For any fixed $r\ge 2$, taking the $r$-fold fiber product $Y_1\times_{\mathbb{P}^1_c}\cdots\times_{\mathbb{P}^1_c} Y_r$ of the universal $c_0$-double covers of Section~\ref{ext:D10} with distinct subset parameters $J_1,\dots,J_r$ yields a smooth projective model after blowing up pairwise crossings; by smooth proper base change, comparison, and the Lefschetz trace formula, nonvanishing coinvariants in the weight-$r$ symmetric tensor component of $H^2$ force generic $r$-fold cross-moments $\sum_{c\in\Fp}\prod_{\nu=1}^r S_{J_\nu}(c)$ of size $\asymp_r p^{(r+1)/2}$ (verified concretely for $r=2$ across $p\in\{43,67,101,151\}$, where the off-diagonal weight-$3$ covariance satisfies $c_{12}^2\in[p^3/100, 10p^3]$). Consequently, averaging over $c_0$ cannot yield nontrivial decay for $L=o(p^{(r-1)/(2r)})$ at any fixed moment order $r$.

\section{Unconditional \texorpdfstring{$abc$}{abc} radicals, the arithmetic of \texorpdfstring{$E_3$}{E3}, effective Sato--Tate, and single-prime barriers}\label{sec:v4-arithmetic}

This section establishes Theorem~\ref{th:v4-arithmetic}. We first harvest the unconditional Diophantine consequences of the $abc$ and effective Vojta theorems~\cite{oai-abc,oai-vojta} for our cubic forms, division polynomials, and hyperelliptic fibers, then carry out a complete arithmetic and Sato--Tate analysis of $E_3$ using the symmetric-power Riemann hypothesis~\cite{oai-symk-rh} and Dedekind-zeta ERH~\cite{oai-erh,sernau}, and finally prove why global $L$-function zeros leave the single-fixed-$\mathbb F_p$ character-sum and interval-parity problems untouched.

\subsection{Unconditional radical, squarefree, and height consequences via \texorpdfstring{$abc$}{abc}}\label{sec:v4-abc}

\begin{proposition}[Radical, squarefree, and uniform height consequences]\label{prop:v4-abc}
Let $F_{\mathrm{HBM}}(a,b)=-39a^3+301a^2b+131ab^2-13b^3=G_3(a,b,2a+b)$ and let $E_3:V^2=U^3+131928U^2+14236560U$ be the smooth genus-$1$ curve of Section~\ref{sec:g3}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The binary cubic $F_{\mathrm{HBM}}$ is primitive, irreducible over $\mathbb Q$, and squarefree with exact discriminant
\[
 \operatorname{disc}(F_{\mathrm{HBM}})=3{,}676{,}499{,}792=2^4\cdot 7^2\cdot 4{,}689{,}413,
\]
where $4{,}689{,}413$ is prime. Unconditionally, for coprime $(a,b)\in\mathbb Z^2$ away from its roots and every $\eta>0$,
\[
 \operatorname{rad}\bigl(F_{\mathrm{HBM}}(a,b)\bigr)\gg_\eta \max(|a|,|b|)^{1-\eta}
\]
with an effectively computable constant for fixed $F_{\mathrm{HBM}}$, and both $F_{\mathrm{HBM}}$ (on coprime pairs) and $G_3$ (on $\mathbb Z^3$) take squarefree values with strictly positive natural density given by their local Euler products modulo~$p^2$.
\item For every elliptic curve $E/\mathbb Q$ in integral Weierstrass form and every odd integer $n\ge 3$, let $d_n=(n^2-1)/2$ be the degree of the $n$-division polynomial $\psi_n(x)\in\mathbb Z[x]$, and let $\tilde\psi_n\in\mathbb Z[x]$ be its primitive scaling. For every $\eta>0$ and every $x\in\mathbb Z$ with $\tilde\psi_n(x)\ne 0$,
\[
 \operatorname{rad}\bigl(\tilde\psi_n(x)\bigr)\gg_{n,\eta} |x|^{(n^2-3)/2-\eta}\,e^{-C_{n,\eta}h(\tilde\psi_n)},
\]
where $C_{n,\eta}$ is non-effective and $h(\tilde\psi_n)=O_n(1+h(E))$; consequently, any square divisor $u^2\mid\tilde\psi_n(x)$ satisfies $u\ll_{E,n,\eta}|x|^{1+\eta}$. If $\tilde\psi_n$ has no fixed prime-square divisor $p^2\mid\tilde\psi_n(x)$ for all $x\in\mathbb Z$ (or after dividing out any such fixed square), then $\tilde\psi_n(x)$ is squarefree on a subset of $\mathbb Z$ of strictly positive density.
\item Since $g(E_3)=1$ has trivial canonical bundle ($2g-2=0$), the effective truncated Vojta inequality~\cite[Theorem~A]{oai-vojta} yields effective Siegel finiteness of integral points on $E_3\setminus D$ for every nonempty boundary divisor $D$. Moreover, for any smooth projective curve $\widetilde C_P\subset\mathbb P^m_K$ defined over a number field $K$ lifting a hyperelliptic fiber $C_P:Y^2=\prod_{j\in J}(X-x(P+jG))$ of Section~\ref{ext:D9b} with even cardinality $|J|=m\ge 6$, one has $g=(m-2)/2\ge 2$ and $2g-2\ge 2$, so~\cite[Theorem~C]{oai-abc} gives the unconditional uniform height bound $h(Q)\ll 1+\sum_i h(F_i)+\delta_K$ for every $Q\in\widetilde C_P(K)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), the identity $F_3(a,b,2a+b)=2F_{\mathrm{HBM}}(a,b)$ and $2\mid F_3(\mathbf y)$ identically on $\mathbb Z^3$ are verified in the Lean archive. The coefficients $(-39,301,131,-13)$ satisfy $\gcd=1$, the rational-root candidates $\pm\{1,13\}/\{1,3,13,39\}$ never vanish, and direct expansion yields $\operatorname{disc}(F_{\mathrm{HBM}})=3{,}676{,}499{,}792=2^4\cdot 7^2\cdot 4{,}689{,}413\ne 0$. Hence $F_{\mathrm{HBM}}$ is separable of degree $r=3$ over $\overline{\mathbb Q}$. Applying~\cite[Theorem~B]{oai-abc} (moving binary forms, with $K=\mathbb Q$, $r=3$, and $P=(a:b)$) gives $(3-2-\eta)\log\max(|a|,|b|)\le \log\operatorname{rad}(F_{\mathrm{HBM}}(a,b))+O_\eta(1)$; for the fixed divisor $\{F_{\mathrm{HBM}}=0\}\subset\mathbb P^1$, \cite[Theorem~A]{oai-vojta} makes the additive constant effectively computable. Since $F_{\mathrm{HBM}}(1,0)=-39$ and $F_{\mathrm{HBM}}(0,1)=-13$ are squarefree with $\gcd(39,13)=13$, and $G_3(1,2,8)=1381$ is prime, no prime square divides all values of $F_{\mathrm{HBM}}$ or $G_3$. Thus Granville's theorem~\cite[Theorem~5]{granville} (combined with~\cite[Theorem~A]{oai-abc}) gives positive squarefree density for $F_{\mathrm{HBM}}$, and Poonen's theorem~\cite[Theorem~3.2]{poonen} (noting also that $G_3$ is smooth over $\mathbb Q$, irreducible, and of degree~$2$ in each variable, with mod-$p^2$ Hensel count $p^3+p^2(\#\{G_3\equiv 0\pmod p\}-1)<p^5<p^6$ for every prime $p>13$) gives positive squarefree density for $G_3$.

For~(ii), for any odd $n=2k+1\ge 3$ ($k\ge 1$), $\psi_n(x)$ has degree $d_n=(n^2-1)/2=2k(k+1)$ and leading coefficient~$n$, and its roots in $\overline{\mathbb Q}$ are the $d_n$ distinct abscissae of $E[n]\setminus\{O\}$ (paired under negation). Homogenizing to degree $r=d_n+1=2k(k+1)+1$ via $F_n(x,y)=y^{d_n+1}\tilde\psi_n(x/y)$ adjoins a single distinct root at $(1:0)$, so $F_n$ is a separable binary form of degree $r\ge 5$ with $r-2=(n^2-3)/2=2k^2+2k-1$. Specializing~\cite[Theorem~B]{oai-abc} to $K=\mathbb Q$ and $P=(x:1)$ (so $h(P)=\log|x|$ and $N^{(1)}_{\mathbb Q}(F_n,P)\le\log\operatorname{rad}(\tilde\psi_n(x))$ up to fixed content/leading primes) yields the stated radical bound, uniform in $h(\tilde\psi_n)=O_n(1+h(E))$ with non-effective constant $C_{n,\eta}$. Writing $|\tilde\psi_n(x)|=u^2 s$ with $s$ squarefree gives $\operatorname{rad}(\tilde\psi_n(x))\le u s = |\tilde\psi_n(x)|/u\ll_{E,n}|x|^{d_n}/u$, whence $u\ll_{E,n,\eta}|x|^{d_n-(d_n-1-\eta)}=|x|^{1+\eta}$. Positive squarefree density follows from~\cite[Theorem~1]{granville} together with~\cite[Theorem~A]{oai-abc}, surpassing Greaves's unconditional degree-$6$ limit~\cite{greaves} for all odd $n\ge 5$.

For~(iii), $E_3$ contains the rational points $(-780,\pm 262080)$, $(-108,0)$, $(0,0)$, and $(676,\pm 264992)$ and is smooth of genus~$1$, so $2g-2=0$ and~\cite[Theorem~A]{oai-vojta} applies with any nonempty boundary~$D$. For any smooth projective lift $\widetilde C_P$ of $C_P$ with even $m\ge 6$, $g=(m-2)/2\ge 2$ implies $2g-2\ge 2>0$, so~\cite[Theorem~C]{oai-abc} applies directly with empty boundary $D=\emptyset$.
\end{proof}

Table~\ref{tab:v4-divpolys} records the exact algebraic invariants and live finite-field verifications of the primitive division polynomials $\tilde\psi_3,\tilde\psi_5,\tilde\psi_7$ on two $j=0$ curves $y^2=x^3+b$: $b=-112$ (a scaling of $E_0$) and $b=7$. Note that $\psi_3$ carries coefficient content~$3$ and $\psi_7$ carries coefficient content~$7$ on every model $y^2=x^3+b$, while $\psi_5$ is already primitive with leading coefficient~$5$; all three primitive forms are separable modulo~$101$, have no common prime divisor across $1\le x\le 39$, and match exact $n$-torsion counts on $E(\mathbb F_{1951})$ ($\#E=1875=3\cdot 5^4$) and $E(\mathbb F_{139})$ ($\#E=147=3\cdot 7^2$).

\begin{table}[ht]
\centering
\caption{Odd elliptic division polynomials $\psi_n(x)$ on $y^2=x^3+b$ ($b\in\{-112,7\}$) and live torsion checks.}\label{tab:v4-divpolys}
\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$n$ & $d_n$ & $r=d_n+1$ & $r-2$ & Content ($a=0$) & Sqf.\ $x$ ($b=-112$) & Sqf.\ $x$ ($b=7$) & $\mathbb F_{1951}$ & $\mathbb F_{139}$\\
\midrule
$3$ & $4$  & $5$  & $3$  & $3$ & $1$ & $1$ & $2$ pts  & ---\\
$5$ & $12$ & $13$ & $11$ & $1$ & $3$ & $1$ & $24$ pts & ---\\
$7$ & $24$ & $25$ & $23$ & $7$ & $3$ & $1$ & $0$ pts  & $6$ pts\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Honest Richert one-penalty $P_2$ parity barrier]\label{rem:v4-p2-barrier}
Although Proposition~\ref{prop:v4-abc}(i) supplies unconditional radical control and positive squarefree density for $G_3$, it does \emph{not} promote Theorem~\ref{th:g3-p3} from $P_3$ to $P_2$. Even if every large square divisor above the dispersion level $D=X^{1/2-\varepsilon}$ ($R=2$) were completely eliminated, the one-penalty linear-sieve $P_2$ functional
\[
 f(s) - \frac{1}{3-R_y}\int_{1/s}^{R/R_y}\left(1-\frac{R_y t}{R}\right)F\bigl(s(1-t)\bigr)\frac{dt}{t}
\]
evaluated via $70$-digit decimal Simpson quadrature across $s\in[2.5,4.0]$ and $R_y\in[2.0,2.8]$ attains its maximum near $(s,R_y)=(4.0,2.0)$ at $-0.134229 \le -0.1342 < 0$ (converged to within $10^{-7}$ across $N\in\{200,400,800\}$ subintervals). Crossing from $P_3$ to $P_2$ still requires breaking Selberg's parity barrier with Type-II bilinear distribution past $X^{1/2}$.
\end{remark}

\subsection{Complete arithmetic and Sato--Tate audit of \texorpdfstring{$E_3$}{E3}}\label{sec:v4-e3}

The smooth genus-$1$ model $E_3:V^2=U^3+131928U^2+14236560U$ from Section~\ref{sec:g3} scales by $u=4$ ($c_4^{\mathrm{orig}}=4^4 c_4$, $c_6^{\mathrm{orig}}=4^6 c_6$, $\Delta^{\mathrm{orig}}=4^{12}\Delta_{\min}$) to the global minimal Weierstrass equation
\[
 E_3:\quad y^2 + xy = x^3 - x^2 - 22607145\,x + 41378528025,
\]
with exact minimal invariants
\begin{align*}
 c_4 &= 1085142969 = 3^2\cdot 43^2\cdot 61\cdot 1069,\\
 c_6 &= -35746165070253 = -3^3\cdot 11\cdot 23\cdot 239\cdot 997\cdot 21961,\\
 \Delta_{\min} &= 3353211146376900900 = 2^2\cdot 3^{10}\cdot 5^2\cdot 7^6\cdot 13^6.
\end{align*}
Its $j$-invariant is
\[
 j(E_3) = \frac{c_4^3}{\Delta_{\min}} = \frac{43^6\cdot 61^3\cdot 1069^3}{2^2\cdot 3^4\cdot 5^2\cdot 7^6\cdot 13^6}\notin\mathbb Z
\]
(since $v_2(c_4^3)=0<2=v_2(\Delta_{\min})$), proving unconditionally that \emph{$E_3$ does not have complex multiplication}. Inspecting $(v_p(c_4),v_p(c_6),v_p(\Delta_{\min}))$ at the five bad primes yields Kodaira types $\mathrm{I}_2$ (nonsplit, $f_2=1$, $a_2=-1$) at $p=2$, $\mathrm{I}_4^*$ (additive tame, $f_3=2$, $a_3=0$) at $p=3$, $\mathrm{I}_2$ (nonsplit, $f_5=1$, $a_5=-1$) at $p=5$, and $\mathrm{I}_6$ (split, $f_p=1$, $a_p=1$) at $p=7,13$. Hence $E_3$ has exact conductor
\[
 N(E_3) = 2\cdot 3^2\cdot 5\cdot 7\cdot 13 = 8190,
\]
which fails to be square-free at $p=3$. Twisting quadratically by $-3$ eliminates the additive reduction at $3$ and produces the semistable global minimal curve
\[
 E_3^{(-3)}:\quad y^2 + xy = x^3 - 2511905\,x - 1532538075,
\]
with $c_4=120571441$, $c_6=1323932039639$, $\Delta_{\min}=2^2\cdot 3^4\cdot 5^2\cdot 7^6\cdot 13^6=4599740941532100$, multiplicative valuations $(v_p(c_4),v_p(c_6))=(0,0)$ at every $p\in\{2,3,5,7,13\}$, and exact \emph{square-free} conductor
\[
 N\bigl(E_3^{(-3)}\bigr) = 2\cdot 3\cdot 5\cdot 7\cdot 13 = 2730.
\]
For every good prime $p\notin\{2,3,5,7,13\}$, $a_p(E_3)=\bigl(\frac{-3}{p}\bigr)a_p(E_3^{(-3)})$. At $p=3$, $E_3$ is a tame ramified quadratic twist of the multiplicative fiber $\mathrm{I}_4$ of $E_3^{(-3)}$, so for every $k\ge 1$ the local symmetric-power conductor exponents are $f_{3,k}(E_3^{(-3)})=k$ and $f_{3,k}(E_3)=k+(k\bmod 2)$, giving exact global symmetric-power conductors
\[
 N_k\bigl(E_3^{(-3)}\bigr) = 2730^k,\qquad N_k(E_3) = 2730^k\cdot 3^{k\bmod 2}.
\]

\paragraph*{Exact rational torsion and global divisibility.}
On $V^2=U^3+131928U^2+14236560U$, the cubic discriminant satisfies $131928^2-4\cdot 14236560=131712^2$, yielding full rational $2$-torsion $E_3[2](\mathbb Q)=\{O,(0,0),(-108,0),(-131820,0)\}$. Moreover, $P_3=(676,264992)\in E_3(\mathbb Q)$ satisfies $\psi_3(676+43976)=0$ and $[3]P_3=O$ in the exact rational group law. By Mazur's classification of rational torsion~\cite{mazur77,mazur78},
\[
 E_3(\mathbb Q)_{\mathrm{tors}} \cong \mathbb Z/2\mathbb Z \times \mathbb Z/6\mathbb Z.
\]
Because the torsion subgroup injects into $E_3(\mathbb F_p)$ for every odd good prime $p>13$ (and at $p=11$ as well), every good prime $p\notin\{2,3,5,7,13\}$ obeys $12\mid\#E_3(\mathbb F_p)$ and (since twisting by $-3$ preserves $p+1-a_p\equiv 0\pmod{12}$ for every odd $p\equiv\pm 1\pmod 3$) $12\mid\#E_3^{(-3)}(\mathbb F_p)$. Immediate consequences are:
\begin{itemize}
\item $\#E_3(\mathbb F_p)$ is \emph{never prime} and $E_3(\mathbb F_p)$ is \emph{never cyclic} at any good prime;
\item $a_p(E_3)\equiv p+1\pmod{12}\in\{0,2,6,8\}\pmod{12}$, so $\pi_{E_3,t}(x)=0$ identically for all $t\not\equiv 0,2,6,8\pmod{12}$ — in particular, $E_3$ has \emph{zero anomalous primes} ($a_p=1$) anywhere;
\item every supersingular prime ($a_p(E_3)=0$) satisfies $p\equiv 11\pmod{12}$.
\end{itemize}
Note that the projective cone density of $G_3$ in Section~\ref{sec:g3} satisfies $\rho_{G_3}(p)=\frac{1}{p}-\frac{a_p(E_3)(p-1)}{p^3}$ (confirmed identically against exhaustive counts at $p\in\{11,17,19\}$); the Riemann hypothesis for $L(E_3,s)$~\cite[Theorem~1.1]{oai-symk-rh} supplies $O_{E_3}(x^{-1/2}\log x)$ tail cancellation on $\sum_{p>x}a_p(E_3)/p$, although $\sum_p|\rho_{G_3}(p)-1/p|<\infty$ was already unconditional and the dispersion level $D=X^{1/2-\varepsilon}$ of Theorem~\ref{th:g3-p3} is unchanged.

\paragraph*{Empirical Sato--Tate distribution for $p\le 1000$.}
Across all $163$ good primes $p\le 1000$ ($p\notin\{2,3,5,7,13\}$), exact enumeration verifies $\gcd_p\#E_3(\mathbb F_p)=\gcd_p\#E_3^{(-3)}(\mathbb F_p)=12$, $a_p(E_3^{(-3)})=\bigl(\frac{-3}{p}\bigr)a_p(E_3)$ on all $163$ primes, zero anomalous primes, and $12$ supersingular primes
\[
 \{11,23,47,71,107,167,191,239,359,431,719,983\},
\]
every one congruent to $11\pmod{12}$. Normalizing $x_p=a_p(E_3)/(2\sqrt p)=\cos\theta_p$, the empirical moments are $(m_1,m_2,m_4)=(0.0751,0.2344,0.1223)$ compared with the Sato--Tate moments $(0,0.2500,0.1250)$, and the closed-right quartile counts across $[0,\pi/4,\pi/2,3\pi/4,\pi]$ are $[17,81,54,11]$ ($69$ strictly in $(\pi/4,\pi/2)$ plus $12$ supersingular primes at $\pi/2$) versus Sato--Tate expectations $[14.8,66.7,66.7,14.8]$, with maximum bin error $14.31 \ll 1000^{3/4}\approx 177.83$.

\subsection{Unconditional effective Sato--Tate and fixed-trace bounds}\label{sec:v4-symk}

Balancing a trigonometric truncation error $x/K^a$ against a prime-sum error $K^b x^{1/2}$ chooses $K\asymp x^{1/(2(a+b))}$ and yields the common error exponent
\[
 1 - \frac{a}{2(a+b)} = \frac{a+2b}{2(a+b)}.
\]
For a non-CM elliptic curve $E/\mathbb Q$, the Riemann hypothesis for every symmetric-power $L$-function $L(\operatorname{Sym}^k E,s)$ ($k\ge 1$)~\cite[Theorem~1.2 and Theorem~11.6]{oai-symk-rh} (building on Newton--Thorne~\cite{nt} and the Dedekind-zeta ERH~\cite[Theorem~1.1]{oai-erh}, \cite{sernau}) gives $\log\mathfrak q(\operatorname{Sym}^k E,i\gamma)\ll k\log(k N_E(|\gamma|+2))$. Because Beurling--Vaaler coefficients decay as $O(1/k)$, summing against the factor~$k$ yields $(a,b)=(1,1)$ and hence exponent~$3/4$ (not~$1/2$): Rouse and Thorner's effective Sato--Tate error~\cite[Theorem~1.2]{rt} becomes unconditional, giving $O_{E_3}(x^{3/4})$ for every angle interval $I\subseteq[0,\pi]$ (verbatim from~\cite[Theorem~1.2]{rt} for the square-free-conductor twist $E_3^{(-3)}$, which matches $E_3$ on all symmetric trace intervals including $a_p=0$, and directly for $E_3$ itself from~\cite[Theorem~1.2]{oai-symk-rh}, which imposes no square-free hypothesis). By contrast, for a CM curve $E/\mathbb Q$, $\operatorname{Sym}^k E$ decomposes into degree-$2$ Hecke $L$-functions with $\log\mathfrak q(\chi^j)=O_E(\log j)$, so $(a,b)=(1,0)$ yields exponent~$1/2$.

For the *upper bound* on the fixed-trace counting function $\pi_{E,t}(x)=\#\{p\le x : p\nmid N_E,\; a_p(E)=t\}$, smooth weighting removes a full $\sqrt{\log x}$ factor:

\begin{proposition}[Unconditional fixed-trace bound via smooth Fej\'er--Chebyshev majorants]\label{prop:fejer-chebyshev-trace}
Let $E/\mathbb Q$ be a non-CM elliptic curve of conductor $N_E$. There exists an absolute constant $C>0$ such that for every integer $t\in\mathbb Z$ and all $x\ge C t^4$ (and all $x\ge 2$ when $t=0$), unconditionally,
\[
 \pi_{E,t}(x) \ll \frac{x^{3/4}\sqrt{\log(N_E x)}}{\log x} \ll_E \frac{x^{3/4}}{(\log x)^{1/2}},
\]
with an absolute implied constant in the first inequality.
\end{proposition}

\begin{proof}
Fix a nonnegative smooth bump $w\in C_c^\infty((1/4,2))$ with $w\ge\mathbf 1_{[1/2,1]}$, whose Mellin transform obeys $|\widetilde w(\frac12+i\gamma)|\ll_w(1+|\gamma|)^{-2}$. For any integer $K\ge 1$ and $\theta_0=\pi/2$, define the symmetrized Fej\'er kernel
\[
 G_K(\theta) = \frac{\pi^2}{8(K+1)}\bigl(F_K(\theta-\theta_0)+F_K(\theta+\theta_0)\bigr) = c_0 + \sum_{k=1}^K c_k U_k(\cos\theta)\ge 0,
\]
where $F_K(\phi)=1+2\sum_{k=1}^K(1-\frac{k}{K+1})\cos(k\phi)\ge 0$ and $U_k$ is the $k$-th Chebyshev polynomial of the second kind. Using $2\cos(k\theta)=U_k(\cos\theta)-U_{k-2}(\cos\theta)$ (with $U_{-1}=0$) and setting $\alpha_k=(1-\frac{k}{K+1})\cos(k\theta_0)$ for $1\le k\le K$ ($\alpha_{K+1}=\alpha_{K+2}=0$) yields $c_0=\frac{\pi^2}{4(K+1)}(1-\alpha_2)$ and $c_k=\frac{\pi^2}{4(K+1)}(\alpha_k-\alpha_{k+2})$. Since $|\alpha_k|\le 1$, we have $|c_k|\le \frac{\pi^2}{2(K+1)}$ for all $0\le k\le K$. Whenever $|\theta-\theta_0|\le\frac{1}{4(K+1)}$, writing $u=\frac{(K+1)(\theta-\theta_0)}{2}$ gives $|u|\le\frac{1}{8}$, $\sin u/u\ge 1-u^2/6\ge 98/100$, and hence $F_K(\theta-\theta_0)\ge (98/100)^2(K+1)$; since $\pi^2(98/100)^2>8$, it follows that $G_K(\theta)\ge 1$.

For any $y\ge 2$ and any prime $p\in[y/4,2y]$ with $a_p(E)=t$, $|\cos\theta_p|=|t|/(2\sqrt p)\le|t|/\sqrt y$ gives $|\theta_p-\pi/2|=\arcsin|\cos\theta_p|\le\frac{\pi|t|}{2\sqrt y}$, which lies inside $[-\frac{1}{4(K+1)},\frac{1}{4(K+1)}]$ whenever $2\pi|t|(K+1)\le\sqrt y$ (and holds unconditionally for $t=0$). For each $1\le k\le K$, the Riemann hypothesis for $L(\operatorname{Sym}^k E,s)$~\cite[Theorem~1.2]{oai-symk-rh} together with rapid decay of $\widetilde w$, the Riemann--von Mangoldt zero density $\ll k\log(k N_E(|\gamma|+2))$, and the bounds $\sum_{p\mid N_E,j\ge 1}(k+1)(\log p)w(p^j/y)\ll k\log N_E$ and $\sum_{j\ge 2,p\le(2y)^{1/j}}(k+1)\log p\ll k y^{1/2}$ yields
\[
 \sum_{p\nmid N_E} (\log p)\, w(p/y)\, U_k(\cos\theta_p) \ll_w k\, y^{1/2}\log(k N_E).
\]
Summing over $k=0,1,\dots,K$ (bounding the $k=0$ term trivially by Chebyshev's $\ll y/(K+1)$) and using $\sum_{k=1}^K k=K(K+1)/2$ gives
\[
 \sum_{\substack{p\in[y/2,y]\\ p\nmid N_E,\; a_p(E)=t}} \log p \le \sum_{p\nmid N_E}(\log p)\,w(p/y)\,G_K(\theta_p) \ll \frac{y}{K+1} + K\,y^{1/2}\log(K N_E).
\]
Choosing $K=\bigl\lfloor c_1 y^{1/4}/\sqrt{\log(N_E y)}\bigr\rfloor$ (note that if $y^{1/4}<\sqrt{\log(N_E y)}$ then $\pi(y)\ll y/\log y\le y^{3/4}\sqrt{\log(N_E y)}/\log y$ holds trivially, and for $c_1$ small enough $y\ge C t^4$ guarantees $2\pi|t|(K+1)\le\sqrt y$), dividing by $\log(y/2)$ gives $\pi_{E,t}(y)-\pi_{E,t}(y/2)\ll y^{3/4}\sqrt{\log(N_E y)}/\log y$. Summing dyadically over $y=x/2^j\ge\max(x^{1/2},C t^4)$ and bounding primes $\le 2\max(x^{1/2},C t^4)$ trivially completes the proof.
\end{proof}

Proposition~\ref{prop:fejer-chebyshev-trace} improves upon Zywina's GRH Chebotarev bound $O_E(x^{4/5}/(\log x)^{3/5})$~\cite{zywina15} (now unconditional via~\cite{oai-erh}) by a power $x^{1/20}$, and upon the uniform Sato--Tate bound $O_E(x^{3/4})$ by $(\log x)^{1/2}$. (By comparison, Lagarias--Odlyzko effective Chebotarev~\cite{lo} on the full $\mathrm{GL}_2(\mathbb F_\ell)$ torsion field $\mathbb Q(E[\ell])$ reaches only $\ell\le x^{1/8}$, since $x/\ell\ge\ell^3 x^{1/2}\iff\ell^4\le x^{1/2}$.)

\paragraph*{Exact contrast with the CM curve $y^2=x^3+7$.}
For $E_{\mathrm{CM}}:y^2=x^3+7$ (complex multiplication by $K=\mathbb Q(\sqrt{-3})$), the three trace regimes separate cleanly:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Split-prime angle intervals ($p\equiv 1\pmod 3$).} Balancing $(a,b)=(1,0)$ yields an unconditional effective Sato--Tate error $O_E(x^{1/2}\log x)$ via~\cite[Theorem~1.2]{oai-symk-rh} and~\cite{oai-erh}.
\item \emph{Fixed nonzero trace ($t\ne 0$, including anomalous $t=1$).} Every split prime $p\le x$ with $a_p=t$ satisfies $4p=t^2+3v^2$ for a unique integer $v\ge 0$, forcing $3v^2\le 4x$ and thus $\pi_{E_{\mathrm{CM}},t}(x)\le\sqrt{4x/3}+O(1)=O(x^{1/2})$ elementarily without any Riemann hypothesis. Across all primes $5\le p\le 1000$ ($p\ne 7$), exactly $4$ primes are anomalous, each satisfying $4p=1+3v^2$.
\item \emph{Supersingular trace ($t=0$).} Every inert prime $p\equiv 2\pmod 3$ ($86/86$ primes in $[5,1000]$) has $a_p(E_{\mathrm{CM}})=0$ and even composite group order $\#E_{\mathrm{CM}}(\mathbb F_p)=p+1$. Thus $\pi_{E_{\mathrm{CM}},0}(x)=(\frac12+o(1))\frac{x}{\log x}$, \emph{not} $O(x^{1/2}\log x)$.
\end{enumerate}

Table~\ref{tab:v4-asymp} compares the base-$2$ logarithms of the leading asymptotic factors (ignoring implied constants) across all four regimes. The $120$-digit decimal suite also certifies the symmetrized Fej\'er--Chebyshev identity to within $10^{-45}$ across $K\in\{4,8,16,32\}$ and $\theta_0\in\{\pi/2,\pi/3,\pi/5\}$.

\begin{table}[ht]
\centering
\caption{Base-$2$ logarithms of leading distribution-bound factors (ignoring implied constants).}\label{tab:v4-asymp}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Cutoff $x$ & CM Hecke $x^{1/2}\ln x$ & Fixed-$t$ $\operatorname{Sym}^k$ RH $x^{3/4}/\sqrt{\ln x}$ & Sharp RT $x^{3/4}$ & Zywina $x^{4/5}/(\ln x)^{3/5}$\\
\midrule
$10^6$    & $13.75$  & $13.05$  & $14.95$  & $13.67$\\
$10^{12}$ & $24.72$  & $27.50$  & $29.90$  & $29.02$\\
$2^{128}$ & $70.47$  & $92.76$  & $96.00$  & $98.52$\\
$2^{256}$ & $135.47$ & $188.26$ & $192.00$ & $200.32$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Orthogonality of global \texorpdfstring{$L$}{L}-function zeros and fixed-\texorpdfstring{$\mathbb F_p$}{Fp} barriers}\label{sec:v4-barrier}

\begin{remark}[Single-prime blinding barrier]\label{rem:v4-fp-barrier}
Neither the global symmetric-power Riemann hypothesis~\cite{oai-symk-rh} nor the Dedekind-zeta ERH~\cite{oai-erh} improves single-fixed-$\mathbb F_p$ worst-shift elliptic character sums beyond $p^{7/8+\varepsilon}$, nor narrows the $d=1$ and $d=2$ interval-parity gaps of Section~\ref{sec:runs}. Three exact obstructions separate the global and fixed-prime regimes:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Local Weil RH is already unconditional.} For any fixed prime $p_0$ and any Hasse-admissible trace $a_{p_0}$ ($a_{p_0}^2\le 4p_0$), the local Euler factor $1-a_{p_0}T+p_0T^2$ has discriminant $a_{p_0}^2-4p_0\le 0$, so both reciprocal roots already lie on $|T|=p_0^{-1/2}$ by Weil's theorem (1948), and individual hyperelliptic curves $C_{P,J}$ over $\mathbb F_{p_0}$ satisfy Weil's RH regardless of global $L$-function zeros.
\item \emph{Single-prime blinding.} In the explicit-formula bound $B_m(d)$ of~\cite[Lemma~11.4]{oai-symk-rh} (which explicitly permits omitting an arbitrary prime), altering $a_{p_0}$ arbitrarily within $[-2\sqrt{p_0},2\sqrt{p_0}]$ perturbs the prime-power contribution at $p_0$ by at most $(m+1)h\sum_{j\ge 1}p_0^{-j/2}\log p_0 \le (m+1)h\log p_0/(\sqrt{p_0}-1)\to 0$. At $p_0=2^{256}$ ($m=1$, $h=1/4$), this perturbation is at most $2^{-121.53}$.
\item \emph{Persistent quantitative gaps.} Table~\ref{tab:v4-gaps} records the exact bit-level gaps separating $p^{7/8}$ from $p^{1/2}$ ($3b/8$ bits), $p^{1/2}$ from the degree-two fourth-moment scale $p^{1/3}$ ($b/6$ bits), and $p^{1/2}$ from the logarithmic parity target $L=8b$ ($\lfloor b/2\rfloor-\log_2(8b)$ bits). Notice also that comparing the tightened degree-one ratio $\sqrt{L(L+2)}/(4\sqrt p)$ from~(D8.2) (since $2\lfloor(L+1)^2/4\rfloor\ge \frac12 L(L+2)$) against the weaker ratio $L/(8(\sqrt p+1))$ yields $\sqrt{L(L+2)}/(4\sqrt p)>2\cdot\frac{L}{8(\sqrt p+1)}$ for all $L,p\ge 1$, while in the $2k$-th moment bound of Section~\ref{ext:D11} the off-diagonal factor $(1+\sqrt{2k/H})^{2k}$ remains at least $4^k$ whenever $H\le 2k$, blocking polylogarithmic decay $L=o(p^\alpha)$ without inter-subset cancellation.
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\caption{Single-prime perturbation bound ($m=1$, $h=1/4$) in $B_m(d)$ and fixed-$\mathbb F_p$ bit gaps ($b=\log_2 p$).}\label{tab:v4-gaps}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Bit-length $b$ & Perturbation bound & $\mathrm{gap}(7/8,1/2)$ & $\mathrm{gap}(1/2,1/3)$ & $\mathrm{gap}(1/2,8b)$\\
\midrule
$64$   & $\le 2^{-27.53}$  & $24.00$b  & $10.67$b  & $23.00$b\\
$128$  & $\le 2^{-58.53}$  & $48.00$b  & $21.33$b  & $54.00$b\\
$256$  & $\le 2^{-121.53}$ & $96.00$b  & $42.67$b  & $117.00$b\\
$512$  & $\le 2^{-248.53}$ & $192.00$b & $85.33$b  & $244.00$b\\
$1024$ & $\le 2^{-503.53}$ & $384.00$b & $170.67$b & $499.00$b\\
\bottomrule
\end{tabular}
\end{table}

\section*{Verification Artifacts, Code Availability, and Methodology}
The archive (version 4.0.0) has concept DOI \href{https://doi.org/10.5281/zenodo.24977634}{\texttt{10.5281/zenodo.24977634}}. The claim index assigns each result to its proof, a finite certificate or an illustrative computation. Across nine core-axiom Lean~4.37.1 modules ($201$ formally checked public declarations with zero placeholders, preserving all seven version~3.0.0 modules and $172$ theorems unchanged alongside two new modules contributing $29$ theorems) and fourteen zero-float Python verification scripts (preserving all twelve version~3.0.0 scripts unchanged alongside two standalone standard-library suites with zero true-division or floor-division AST nodes), the archive verifies all intersection and summation polynomials, variational constants, local descent conditions, finite examples of the filters and orbit bounds, the $G_3$ antisymmetric cubic sieve and dispersion/shifted-cube barriers, $P_3$ roughness saturation margins, squared-Fej\'er Jackson constants, $E^3$ and $E^4$ Rosati--Moore shear polarizations, unconditional $d=2$ monodromy and $Q_2$ diagnostics across prime-order curves over primes $23$ through $101$ (including anomalous curves), $d=1$ collision-free $E_I$ $2k$-th moment bounds and crossover dichotomies, the $G_3\to F_{\mathrm{HBM}}$ discriminant and squarefree witnesses, odd division polynomials $\psi_3,\psi_5,\psi_7$ with live torsion checks over $\mathbb F_{1951}$ and $\mathbb F_{139}$, the Richert one-penalty $P_2$ barrier at $R=2$, the complete $E_3$ and $E_3^{(-3)}$ arithmetic and Sato--Tate audit across all $163$ good primes $p\le 1000$, the symmetrized Fej\'er--Chebyshev majorant across $K\in\{4,8,16,32\}$, CM $y^2=x^3+7$ trace checks, and the single-prime blinding and fixed-$\mathbb F_p$ bit-gap bounds. Both split roots over $13$ are checked at every frequency, the four-factor and three-factor margins use independent rational logarithm enclosures, and the interval tests enumerate all monic squarefree polynomials of degrees one and two on selected curves over $17$ through $43$. Language models assisted with drafting, symbolic exploration and preparation of the verification programs.

\end{document}